\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,microtype}

\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
\fi

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\allowdisplaybreaks

\usepackage{enumitem,booktabs,tabularx,array}
\setlist[enumerate]{leftmargin=2.2em,label=\textup{(\roman*)}}
\setlist[itemize]{leftmargin=1.7em}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit}

\usepackage[dvipsnames]{xcolor}
\definecolor{DarkRed}{rgb}{0.52,0.10,0.12}
\definecolor{DarkBlue}{rgb}{0.08,0.20,0.48}
\definecolor{ForestGreen}{rgb}{0.06,0.38,0.24}

\usepackage[
  colorlinks=true,
  linkcolor=DarkRed,
  citecolor=ForestGreen,
  urlcolor=DarkBlue,
  linktocpage=true,
  pagebackref=true,
  bookmarksopen=true,
  bookmarksnumbered=true
]{hyperref}

\hypersetup{
  pdftitle={Wilkie's Conjecture and Semialgebraic Approximation for Period-Integral Structures and Riemann Theta Functions},
  pdfauthor={Kun He and Wenjie Jian},
  pdfsubject={O-minimality, Wilkie's conjecture, period integrals, Riemann theta functions, mixed Hodge theory, algorithmic real geometry},
  pdfkeywords={Wilkie's conjecture, Pila-Wilkie counting, semialgebraic approximation, period integrals, Riemann theta functions, Bianconi's Problem 7, mixed Shimura varieties, undecidability}
}

\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\crefname{claim}{Claim}{Claims}
\crefname{openproblem}{Open Problem}{Open Problems}
\crefname{appendix}{Appendix}{Appendices}

\usepackage{thmtools,thm-restate}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{fact}[theorem]{Fact}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{openproblem}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\BB}{\mathbb{B}}
\newcommand{\Sph}{\mathbb{S}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cX}{\mathcal{X}}

\newcommand{\fF}{\mathfrak{F}}
\newcommand{\fH}{\mathfrak{H}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\sD}{\mathscr{D}}

\newcommand{\eps}{\varepsilon}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\sm}{\mathrm{sm}}

\newcommand{\per}{\mathrm{per}}
\newcommand{\chart}{\mathrm{chart}}
\newcommand{\intstr}{\mathrm{int}}
\newcommand{\HW}{H_{\mathrm{W}}}

\newcommand{\Rexp}{\R_{\exp}}
\newcommand{\Ran}{\R_{\an}}
\newcommand{\Ranexp}{\R_{\an,\exp}}
\newcommand{\Rint}{\cR_{\intstr,\exp}}
\newcommand{\Rchart}{\cR_{\chart,\exp}}
\newcommand{\Rper}{\cR_{\per,\exp}}

\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\dcl}{dcl}
\DeclareMathOperator{\Arg}{Arg}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\vol}{vol}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\DeclareMathOperator{\sgn}{sgn}

\title{Wilkie's Conjecture and Semialgebraic Approximation\\
for Period-Integral Structures and Riemann Theta Functions}

\author{
  Kun He\thanks{Renmin University of China. Email: \texttt{hekun2023@ruc.edu.cn}.}
  \and
  Wenjie Jian\thanks{Beijing Institute of Technology. Email: \texttt{1120233310@bit.edu.cn}.}
}
\date{}

\begin{document}

\pagenumbering{roman}
\maketitle

\begin{abstract}
We establish polynomial-complexity semialgebraic inner and outer approximation, together with uniform Wilkie-type polylogarithmic point counting, for expansions of the real exponential field by parametric semialgebraic integrals, regularized period-comparison charts, mixed Shimura uniformizations, and unnormalized Riemann theta functions of arbitrary fixed genus.
For every fixed definable family $S_a \subseteq \R^n$ and every algebraic budget $N \ge 2$ (covering all real algebraic points of coordinatewise degree $\le d$ and multiplicative Weil height $\le H$ with $N = \lceil 2 + d(1+\log_2 H)\rceil$), there exist real-coefficient quantifier-free semialgebraic sets $D^- \subseteq S_a \subseteq D^+$ agreeing with $S_a$ on every budget-bounded algebraic point---including points lying on positive-dimensional algebraic pieces---whose atom count, degree, and real-coefficient slot count are bounded by $N^{C_S}$ uniformly in the real parameter $a$.
As consequences, every such family satisfies Wilkie's bound $C_S(d(1+\log H))^{C_S}$ on its transcendental part $S_a^{\tr}$, resolving Bianconi's Problem~7 on standard fundamental domains for varying elliptic lattices and modular functions up to the cusp, and extending via a double-path-integral recovery to arbitrary fixed-genus Riemann theta functions with variable bounded real characteristics and fixed-order derivatives on Siegel fundamental sets.
On the algorithmic side, we prove deterministic polynomial bit-time decision and constructive bounded-height point listing for fixed parameter-free formulas in the effective period-integral language, and contrast this with an unconditional Turing-uncomputability theorem showing that even for a fixed compact contractible restricted-exponential set whose full rational point set is polynomial-time listable, exact counting of $X^{\tr}(\Q,H)$ is uncomputable.
Our arithmetic inputs are OpenAI's finite-precision mixed Shimura comparison theorem (December 2026) and Goel's effective translation of parametric semialgebraic integrals; our five core mechanisms are boundary-compatible matrix realification, short rational Hodge tensor tables, relative $\F_2$-homology stability certificates, polynomial mixed-Hodge degree and marked-trivialization bounds, and double-path-integral theta recovery.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage
\pagenumbering{arabic}
\setcounter{page}{1}

\section{Introduction}\label{sec:intro}

A central theme at the interface of model theory, Diophantine geometry, and theoretical computer science is bounding and organizing the rational and algebraic points of bounded height lying on sets definable in o-minimal expansions of the real ordered field.
The foundational Pila--Wilkie counting theorem~\cite{PW06} (building on Wilkie's model completeness~\cite{Wilkie96} and Diophantine counting~\cite{Wilkie04} in o-minimal structures) establishes that for any set $S \subseteq \R^n$ definable in an o-minimal structure, the \emph{transcendental part} $S^{\tr} := S \setminus S^{\alg}$---obtained by removing the union $S^{\alg}$ of all connected positive-dimensional semialgebraic subsets of $S$---contains at most $c(S,\eps)\,H^\eps$ rational points of height at most $H$ for every $\eps > 0$.
In the wake of Pila's unconditional proof of the Andr\'e--Oort conjecture for products of modular curves~\cite{Pila11} and the broader Pila--Zannier program~\cite{Scanlon12}, a long-standing benchmark has been \emph{Wilkie's conjecture}~\cite{PW06}: replacing the subpolynomial upper bound $O_\eps(H^\eps)$ by a polylogarithmic bound $C_S (\log H)^{C_S}$---and, for algebraic points of coordinatewise degree at most $d$ and multiplicative Weil height at most $H$, by $C_S (d(1+\log H))^{C_S}$.

For Pfaffian structures, and in particular for the real exponential field $\Rexp = (\R, <, +, -, \cdot, \exp)$, Wilkie's conjecture was resolved in full generality by Binyamini, Novikov, and Zak~\cite{BNZ24} using sharp o-minimality and complex analytic cellular parametrizations.
Beyond the Pfaffian realm, however, period functions of algebraic families with varying moduli present a fundamentally different challenge.
For a \emph{fixed} complex lattice $\Lambda \subset \C$, Jones and Schmidt~\cite{JS21} constructed Pfaffian definitions of the Weierstrass functions $\wp_\Lambda$ and $\zeta_\Lambda$ on a fundamental parallelogram, placing individual fixed-lattice elliptic functions within the scope of~\cite{BNZ24}.
When the lattice $\Lambda_\tau = \Z + \tau\Z$ varies over a fundamental domain of $\SL_2(\Z)$ up to the cusp $\im\tau \to \infty$, or when one adjoins modular functions, higher-genus Riemann theta functions $\Theta(z,\tau)$ on Siegel fundamental sets~\cite{PS13}, or parametric Kontsevich--Zagier period integrals~\cite{KZ01}, no Pfaffian representation is known, and the full sharpness program for general Log-Noetherian functions~\cite{Binyamini24-LN} remains open.
This motivated the following problem of Bianconi~\cite[Problem~7, p.~314]{Bianconi16}:

\begin{problem}[{\cite[Problem~7]{Bianconi16}}]\label{prob:bianconi}
Does Wilkie's conjecture hold for expansions of the real ordered field by elliptic and modular functions?
\end{problem}

Beyond counting isolated transcendental points, an even stronger geometric question asks what happens to \emph{all} bounded-height algebraic points of a definable set $S_a \subseteq \R^n$, including points lying on positive-dimensional algebraic pieces $S_a^{\alg}$.
In sharp o-minimal structures, Binyamini, Novikov, and Zak~\cite{BNZ24} construct polylogarithmically many \emph{basic blocks} inside $S_a$ covering bounded-height points, where each basic block is definable in the ambient structure and sits inside a smooth semialgebraic carrier of the same dimension.
Can one instead sandwich $S_a$ directly between two \emph{semialgebraic} sets $D^- \subseteq S_a \subseteq D^+$ of polynomial complexity in $d(1+\log H)$ that coincide with $S_a$ on every algebraic point of budget $(d,H)$---thereby covering all bounded-height algebraic points of $S_a$ by polynomially many smooth Nash cells lying \emph{entirely inside $S_a$}?
And from the computational viewpoint, given a fixed formula in a period-integral language and an algebraic parameter $a$, can one decide truth and list all bounded-height transcendental points in deterministic polynomial bit time, or even separate $S_a^{\tr}$ from $S_a^{\alg}$ algorithmically?

In this paper, we answer all of these questions for the period-integral and regularized period-chart expansions of the real exponential field, unified with mixed Shimura uniformizations and arbitrary fixed-genus unnormalized Riemann theta functions.
Our arithmetic inputs are OpenAI's finite-precision comparison theorem for mixed Shimura varieties~\cite[Theorem~7.6]{OAI26} and Goel's effective translation of parametric semialgebraic integrals into regularized period charts~\cite[Theorem~6.4]{Goel26-Int}.
Building on these inputs, we introduce five modular mechanisms: boundary-compatible matrix realification, short rational Hodge tensor tables, relative $\F_2$-homology stability certificates, polynomial mixed-Hodge degree and marked-trivialization bounds, and a double-path-integral recovery of unnormalized Riemann theta functions.

\subsection{Main Results}\label{subsec:results}

We briefly fix the notation needed to state our main theorems; precise definitions of the structures $\Rint$, $\Rchart$, and $\Rper$ appear in \Cref{sec:prelim}.
For an integer $N \ge 2$, let $\cA_N \subset \R$ denote the finite set of real roots of all nonzero integer polynomials $P \in \Z[T]$ of degree at most $N$ and maximum coefficient absolute value at most $2^N$, and put $F_N := \cA_N^n \subset \R^n$.
For $\alpha \in \Qbar$, write $\HW(\alpha)$ for the absolute multiplicative Weil height of $\alpha$.
Every real algebraic number $\alpha$ with $[\Q(\alpha):\Q] \le d$ and $\HW(\alpha) \le H$ ($H \ge 2$) belongs to $\cA_N$ for $N = \lceil 2 + d(1+\log_2 H)\rceil$.
For any set $S \subseteq \R^n$, we denote by $S^{\alg}$ the union of all connected positive-dimensional semialgebraic subsets of $S$, and by $S^{\tr} := S \setminus S^{\alg}$ its transcendental part.

Our structures expand the real ordered field $(\R,<,+,-,\cdot)$ by the global real exponential function $\exp$ together with:
\begin{itemize}
  \item in $\Rint$, all parametric semialgebraic integral relations $I_\Phi(a,y)$ in the sense of Goel~\cite[Definition~1.1]{Goel26-Int} (allowing arbitrary fixed nesting of integrals and $\exp$, unbounded integration domains, and full first-order quantification);
  \item in $\Rper$, all effective path-geometric regularized period-comparison charts (in the sense of~\cite{OAI26,Goel26-Int}) together with all finite orders of their restricted partial derivatives on compact rational boxes, restricted real Kummer logarithms, and restricted arctangent charts (so every fixed formula in $\Rper$ invokes only a finite subcollection of charts and finitely many derivative orders).
\end{itemize}
By Goel's translation theorem~\cite[Theorem~6.4]{Goel26-Int}, every fixed formula in $\Rint$ translates into a fixed formula in the smooth-affine trivial-coefficient sublanguage $\Rchart \subseteq \Rper$.
Every fixed formula uses only finitely many symbols, and numerical parameters in definable families may range over all of $\R$.

Our centerpiece theorem establishes polynomial-size semialgebraic inner and outer approximation on \emph{all} bounded-height algebraic points, including those lying on positive-dimensional algebraic pieces.

\begin{restatable}[Semialgebraic Inner and Outer Approximation]{theorem}{thmApprox}\label{thm:approx}
Let $S \subseteq \R^\ell \times \R^n$ be a fixed definable family in $\Rint$ or $\Rper$, with fibers $S_a := \{x \in \R^n : (a,x) \in S\}$.
There exists a constant $C = C(S) \ge 1$ such that for every real parameter $a \in \R^\ell$ and every integer budget $N \ge 2$, there exist semialgebraic sets $D^-, D^+ \subseteq \R^n$ satisfying
\begin{equation}\label{eq:sandwich-intro}
  D^- \subseteq S_a \subseteq D^+, \qquad
  D^- \cap F_N = S_a \cap F_N = D^+ \cap F_N,
\end{equation}
where both $D^-$ and $D^+$ admit quantifier-free real-coefficient semialgebraic descriptions whose total number of atomic polynomial inequalities, maximum polynomial degree, and total number of dense real-coefficient slots are each at most $N^C$.

In particular, for every $a \in \R^\ell$, $d \ge 1$, and $H \ge 2$, the set of all real algebraic points $x = (x_1,\dots,x_n) \in S_a \cap \Qbar^n$ with $[\Q(x_i):\Q] \le d$ and $\HW(x_i) \le H$ for all $i$ is covered by at most $\bigl(d(1+\log H)\bigr)^{O_S(1)}$ pairwise disjoint connected smooth Nash cells, each contained entirely in $S_a$ and admitting a real-coefficient quantifier-free description of the same polynomial complexity.
\end{restatable}

In \Cref{thm:approx}, each real coefficient of a polynomial defining $D^\pm$ occupies a single real-coefficient slot; we do not assert that these real coefficients can be replaced by rational numbers of polynomial bit-length, nor do we claim an effective bound on the exponent $C(S)$ as a function of the defining formula.
On the other hand, \Cref{thm:approx} requires no sharp cell decomposition axiom for the ambient structure, holds uniformly for arbitrary real parameters $a \in \R^\ell$, and immediately implies Wilkie's conjecture for $S_a^{\tr}$ because every positive-dimensional Nash cell in the covering lies entirely inside $S_a^{\alg}$.

Our second main theorem states the uniform Wilkie counting bound directly for $\Rint$, $\Rper$, and arbitrary finite expansions by restricted uniformizations of connected mixed Shimura varieties.

\begin{restatable}[Wilkie's Conjecture for Period-Integral Structures and Mixed Shimura Uniformizations]{theorem}{thmWilkie}\label{thm:wilkie}
Let $\cR$ be either $\Rint$, $\Rper$, or an expansion of $\Rper$ by finitely many restricted uniformization maps $\pi_j|_{F_j} : F_j \to S_j(\C)$, where each $\pi_j : \cX_j^+ \to S_j(\C)$ is the uniformization of a connected component of a mixed Shimura variety (with $\cX_j^+$ realized in its canonical semialgebraic Hodge-flag orbit as in~\cite[Propositions~2.6 and~6.8]{OAI26}, and $S_j(\C)$ viewed via a fixed quasi-projective $\Qbar$-embedding of its canonical model) and $F_j \subseteq \cX_j^+$ is a semialgebraic (or, more generally, $\Rper$-definable) subset on which $\pi_j|_{F_j}$ is definable in $\Ranexp$.
Then for every fixed definable family $S \subseteq \R^\ell \times \R^n$ in $\cR$, there exists a constant $C = C(S) \ge 1$ such that for every real parameter $p \in \R^\ell$, every integer $d \ge 1$, and every real $H \ge 2$,
\begin{equation}\label{eq:wilkie-intro}
  \#\bigl(S_p^{\tr} \cap \Qbar^n(d, H)\bigr)
  \le C\,\bigl(d(1+\log H)\bigr)^C,
\end{equation}
where $\Qbar^n(d,H) := \{x \in \Qbar^n : [\Q(x_i):\Q] \le d \text{ and } \HW(x_i) \le H \text{ for all } 1 \le i \le n\}$.
Moreover, every such restricted uniformization $\pi_j|_{F_j}$ is definable in $\Rper$, so every fixed definable family $S_p$ in $\cR$ also satisfies the semialgebraic inner and outer approximation conclusion of \Cref{thm:approx}.
\end{restatable}

Note that \eqref{eq:wilkie-intro} covers both coordinatewise bounds and the standard joint field-degree / vector Weil height convention ($[\Q(x_1,\dots,x_n):\Q] \le d$ and $\HW([1:x_1:\cdots:x_n]) \le H$), and setting $d=1$ yields a polylogarithmic bound $C(\log H)^C$ for rational points.
Specializing \Cref{thm:wilkie} to elliptic, modular, and classical special functions yields a positive resolution of \Cref{prob:bianconi} on standard fundamental domains.

\begin{restatable}[Bianconi's Problem~7 on Standard Fundamental Domains and Classical Special Functions]{corollary}{corBianconi}\label{cor:bianconi}
Fix real numbers $B > 0$ and $\eps > 0$, and put
\[
  D_{B,\eps} := \{\tau \in \HH : |\re\tau| \le B,\ \im\tau \ge \eps\}, \qquad
  \Lambda_\tau := \Z + \tau\Z,
\]
with elliptic variable $z = u + v\tau$ ranging over $|u|,|v| \le B$, $(u,v) \notin \Z^2$.
Consider the expansion of $\Rexp$ (identifying $\C \cong \R^2$ via real and imaginary parts) by any fixed finite collection of the following graphs:
\begin{enumerate}
  \item the varying-lattice elliptic and modular functions
  \[
    \wp_{\Lambda_\tau}(z),\ \wp'_{\Lambda_\tau}(z),\ \zeta_{\Lambda_\tau}(z),\ g_2(\Lambda_\tau),\ g_3(\Lambda_\tau),\ j(\tau),\ \lambda(\tau),\ E_2(\tau),\ E_4(\tau),\ E_6(\tau),\ \Delta(\tau)
  \]
  on $D_{B,\eps}$ (which contains the standard $\SL_2(\Z)$ fundamental domain for $B \ge 1/2$, $\eps < \sqrt{3}/2$, with no upper bound on $\im\tau$) and likewise on Bianconi's $\lambda$-fundamental domain
  \[
    \cF_\lambda := \{\tau \in \HH : |\re\tau| \le 1,\ |2\tau - 1| \ge 1,\ |2\tau + 1| \ge 1\};
  \]
  \item elliptic functions for finitely many fixed complex lattices restricted to fixed finite unions of fundamental parallelograms, and modular functions (meromorphic at all cusps) for finitely many finite-index subgroups of $\SL_2(\Z)$ restricted to finitely many $\SL_2(\Z)$-translates of the standard fundamental domain;
  \item complete and incomplete elliptic integrals, non-confluent hypergeometric functions with rational parameters, classical polylogarithms, and the multiple polylogarithms on the cut domains and branches specified in~\cite[Propositions~7.1--7.4]{Goel26-Int}.
\end{enumerate}
Then every fixed definable family $S_p$ in this expansion satisfies both the uniform Wilkie bound~\eqref{eq:wilkie-intro} and the semialgebraic inner/outer approximation~\eqref{eq:sandwich-intro}.
\end{restatable}

As noted in \Cref{cor:bianconi}, restricting to a standard fundamental domain (or finitely many translates) is essential: adjoining unbounded full-plane lattice periodicity or full-$\HH$ modular periodicity defines $\Z$ and violates o-minimality and Wilkie-type bounds altogether.

While \Cref{thm:wilkie} already covers the universal abelian variety $\cA \to S$ in projective coordinates (since Siegel fundamental sets are semialgebraic and their uniformizations are $\Ranexp$-definable~\cite{PS13,Gao20}), projective embeddings determine theta functions only up to a common nowhere-vanishing scalar factor.
Our third main theorem recovers the \emph{unnormalized} Riemann theta function $\Theta(z,\tau)$ itself inside the period-integral structure $\Rper$ for arbitrary fixed genus $g \ge 1$.

\begin{restatable}[Arbitrary Fixed-Genus Unnormalized Riemann Theta Functions]{theorem}{thmTheta}\label{thm:theta}
Fix an integer $g \ge 1$ and a real constant $K > 0$.
Let $\fF_g \subset \fH_g$ denote the closed semialgebraic Siegel fundamental set in the Siegel upper half-space $\fH_g$ (defined via Minkowski reduction as in~\cite[Definitions~3.7 and~3.10]{PS13}), and set
\[
  D_K := \bigl\{(z,\tau) \in \C^g \times \fH_g : \tau \in \fF_g,\ z = u + \tau v,\ u,v \in \R^g,\ \|u\|_\infty, \|v\|_\infty \le K\bigr\}.
\]
Then the real and imaginary parts of the unnormalized Riemann theta function
\[
  \Theta(z,\tau) := \sum_{k \in \Z^g} \exp\bigl(\pi i k^t \tau k + 2\pi i k^t z\bigr)
\]
restricted to $D_K$ are definable in $\Rper$ (with real parameters).
The same holds for the theta function with \emph{variable} bounded real characteristics $a,b \in [-K,K]^g$,
\[
  \Theta\begin{bmatrix}a\\ b\end{bmatrix}(z,\tau) := \sum_{k \in \Z^g} \exp\bigl(\pi i (k+a)^t \tau (k+a) + 2\pi i (k+a)^t (z+b)\bigr),
\]
together with all partial derivatives of $\Theta\begin{bmatrix}a\\ b\end{bmatrix}$ in $(z,\tau)$ up to any pre-fixed finite order.
Consequently, expanding $\Rint$ or $\Rper$ by any fixed finite collection of such theta functions (possibly across finitely many fixed genera) and mixed Shimura uniformizations as in \Cref{thm:wilkie} preserves both the uniform Wilkie bound~\eqref{eq:wilkie-intro} and the semialgebraic inner/outer approximation~\eqref{eq:sandwich-intro}.
\end{restatable}

We emphasize two strict boundaries of \Cref{thm:theta}: the counting and approximation exponents depend on the fixed genus $g$ and defining formula (we do not claim a genus-uniform exponent), and the real Betti coordinates $(u,v)$ are confined to $[-K,K]^{2g}$ (no unbounded translations in $z$).

Next, we turn to computational complexity.
In the effective sublanguage $\Rint$ (and the smooth-affine trivial-coefficient chart language $\Rchart$), Goel~\cite{Goel26-Int} established decidability of the full first-order theory (complementing the decision procedure for algebraic relations among fixed periods in~\cite{Goel26-Per}).
We strengthen this for each fixed parameter-free formula to deterministic polynomial bit complexity, simultaneous rational semialgebraic interpolation on $\cA_N^m$, and constructive polynomial-time listing of all bounded-height transcendental points.
For integers $d \ge 1$ and $H \ge 1$, let $\cB(d,H) \subset \R$ denote the set of real algebraic numbers whose primitive minimal polynomial in $\Z[T]$ has degree at most $d$ and maximum coefficient absolute value at most $H$; for a densely encoded real algebraic tuple $a$, write $\mathrm{size}(a)$ for the total bit-length of its dense minimal polynomials and rational isolating intervals.

\begin{restatable}[Polynomial Bit-Time Decision, Constructive Listing, and Variable-Length Formulas]{theorem}{thmAlgo}\label{thm:algo}
Let $\cL_{\mathrm{eff}}$ denote either $\Rint$ or the smooth-affine trivial-coefficient chart language $\Rchart$ (\Cref{subsec:languages}).
\begin{enumerate}
  \item \textbf{Fixed-formula polynomial bit-time decision and rational interpolation.}
  For every fixed parameter-free first-order formula $\varphi(x_1,\dots,x_m)$ in $\cL_{\mathrm{eff}}$, there is a deterministic Turing machine that, given real algebraic inputs $a = (a_1,\dots,a_m)$ encoded by dense integer minimal polynomials and rational isolating intervals, decides $\cL_{\mathrm{eff}} \models \varphi(a)$ in deterministic bit time $\poly_\varphi(\mathrm{size}(a))$.
  Moreover, on input $N \ge 2$ (charged in unary, i.e., as the numerical value $N$), it constructs in deterministic bit time $\poly_\varphi(N)$ a quantifier-free rational-coefficient semialgebraic formula $\psi_N(x_1,\dots,x_m)$ agreeing with $\varphi(a)$ for all $a \in \cA_N^m$.
  \item \textbf{Constructive bounded-height point listing.}
  For every fixed parameter-free formula $\varphi(a,x)$ in $\cL_{\mathrm{eff}}$ defining fibers $S_a \subseteq \R^n$, there is a deterministic algorithm that, given a real algebraic parameter $a$ (encoded densely as above) and integer bounds $d \ge 1$, $H \ge 1$ (charged in $d$ and $\log(2H)$), runs in deterministic bit time $\poly_\varphi(\mathrm{size}(a), d, \log(2H))$ and outputs a finite list $L$ of exact real algebraic points (each coordinate given by its minimal polynomial and a rational isolating interval) satisfying
  \begin{equation}\label{eq:listing-intro}
    S_a^{\tr} \cap \cB(d,H)^n \subseteq L \subseteq S_a \cap \cB(d,H)^n.
  \end{equation}
  In particular, whenever $S_a^{\alg} = \emptyset$, the algorithm outputs the exact set $S_a \cap \cB(d,H)^n$ without needing to verify $S_a^{\alg} = \emptyset$ in advance.
  \item \textbf{Variable-length Boolean combinations and bounded quantifier prefixes.}
  Fix ambient dimension $n$, a bound $q_{\max}$ on quantifier prefix length, and finitely many atomic definable families in $\Rper$ (resp.\ $\cL_{\mathrm{eff}}$).
  For any Boolean formula or Boolean circuit $\Phi$ combining $m$ instances with arbitrary real parameters, preceded by a real quantifier prefix of length at most $q_{\max}$, the resulting set $S \subseteq \R^n$ satisfies $\#(S^{\tr} \cap \Qbar^n(d,H)) \le \poly(m, d, 1+\log H)$ (where $H$ is either Weil or naive height).
  Over $\cL_{\mathrm{eff}}$ with densely encoded real algebraic parameters, an exact finite upper-cover list $L$ as in~\eqref{eq:listing-intro} is computable in deterministic bit time polynomial in $m$, $d$, $\log(2H)$, the parameter bit-lengths, and $|\Phi|$.
\end{enumerate}
\end{restatable}

Notice the exact structural distinction between \Cref{thm:approx} and \Cref{thm:algo}:
\Cref{thm:algo}(i) produces a \emph{computable rational-coefficient} formula $\psi_N$ that agrees with $\varphi$ on $\cA_N^m$ without asserting global inclusions $D^- \subseteq S_a \subseteq D^+$ on all of $\R^n$, whereas \Cref{thm:approx} gives global real inclusions $D^- \subseteq S_a \subseteq D^+$ at the cost of allowing real coefficients.
Similarly, \Cref{thm:algo}(ii) computes a finite exact upper cover $L$ sandwiched between $S_a^{\tr} \cap \cB(d,H)^n$ and $S_a \cap \cB(d,H)^n$, without purging points of $L$ that happen to lie on $S_a^{\alg}$.

Our final main theorem demonstrates that this inability to purge $S_a^{\alg}$ from $L$ is not a weakness of our algorithm, but an inherent recursion-theoretic obstruction---one that holds \emph{completely unconditionally}, independent of all external preprints, already for a single compact contractible set defined existentially using only the restricted exponential function.
Here the rational height $H(p)$ of $p \in \Q^m$ is $\max_i \max(|u_i|, v_i)$ where $p_i = u_i/v_i$ in lowest terms ($v_i \ge 1$).

\begin{restatable}[Unconditional Undecidability of Exact Transcendental Counting]{theorem}{thmUndec}\label{thm:undec}
There exists a fixed compact contractible set $X \subset \R^m$, which is the image of $[0,1]^k$ under a real-analytic map on an open neighborhood of $[0,1]^k$ and is existentially definable without parameters in $(\R,<,+,-,\cdot,\exp|_{(-1,1)})$, together with a computable sequence of rational points $p_0, p_1, \ldots \in X(\Q)$, such that:
\begin{enumerate}
  \item $X(\Q) = \{p_n : n \in \N\}$ and $H(p_n) = (n+2)^{n+1}$ for every $n \in \N$; in particular, the full rational set $\{p \in X(\Q) : H(p) \le H\}$ is computable in deterministic bit time $\poly(\log(2H))$;
  \item the set $\{n \in \N : p_n \in X^{\alg}\}$ is computably enumerable complete (and hence $\{n \in \N : p_n \in X^{\tr}\}$ is co-c.e.-complete);
  \item the exact counting function $H \longmapsto \#\{p \in X^{\tr}(\Q) : H(p) \le H\}$ is Turing-uncomputable, even when restricted to the explicit sequence $H_n = (n+2)^{n+1}$.
\end{enumerate}
Moreover, there exists a uniform one-parameter family $(X_n)_{n \in \N}$ of compact contractible sets of the same fixed existential format such that $X_n(\Q) = \{0\}$ for every $n$, yet deciding whether $0 \in X_n^{\tr}$---equivalently, whether $X_n^{\alg} = \emptyset$---is undecidable.
\end{restatable}

\subsection{Comparison with Prior Work and Scope Boundaries}\label{subsec:related}

We carefully situate our results relative to the literature and record exact attribution and dependency boundaries (see \Cref{tab:comparison}).

\begin{table}[htbp]
\centering
\caption{Comparison of counting, approximation, and computability results across o-minimal structures.}
\label{tab:comparison}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}
  >{\raggedright\arraybackslash}p{3.0cm}
  >{\raggedright\arraybackslash}p{2.9cm}
  >{\raggedright\arraybackslash}p{3.2cm}
  >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Work} & \textbf{Structure / Scope} & \textbf{Main Guarantee} & \textbf{Key Boundaries / Relation} \\
\midrule
Pila--Wilkie~\cite{PW06} & Arbitrary o-minimal & $O_{S,\eps}(H^\eps)$ on $S^{\tr}(\Q,H)$ & Subpolynomial; general o-minimal \\
Jones--Schmidt~\cite{JS21} & Fixed-lattice $\wp_\Lambda, \zeta_\Lambda$ & Pfaffian definition on a fundamental parallelogram & Single fixed lattice; no varying $\tau$ \\
Binyamini--Novikov--Zak~\cite{BNZ24} & Restricted sub-Pfaffian, $\Rexp$ & Effective Wilkie bound; sharp basic blocks & Unconditional; credits $\Rexp$ and fixed-lattice $\wp_\Lambda$ completely to~\cite{BNZ24,JS21} \\
Binyamini~\cite{Binyamini24-LN}, BCN~\cite{BCN26} & Log-Noetherian; $\Ranexp$ codim $>0$ & Effective o-minimality; polylog hypersurface interpolation & Interpolation hypersurfaces can carry many points; full sharp o-minimality of $\R_{\mathrm{LN}}$ open \\
Peterzil--Starchenko~\cite{PS13} & $\Theta(z,\tau)$ on $D_K$ & Definability in $\Ranexp$ & Yields $O_\eps(H^\eps)$ via~\cite{PW06}, not polylog \\
Goel~\cite{Goel26-Int} & $\Rint$ and restricted periods & Decidability of full theory & No polynomial bit complexity or Wilkie bound \\
\textbf{This paper} & $\Rint$, $\Rper$, mixed Shimura, fixed-$g$ $\Theta(z,\tau)$ & Real-coeff.\ $D^- \subseteq S_a \subseteq D^+$ (\Cref{thm:approx}), Wilkie (\Cref{thm:wilkie,thm:theta}), poly-bit listing (\Cref{thm:algo}), undecidability (\Cref{thm:undec}) & Uses~\cite{OAI26,Goel26-Int} (except unconditional \Cref{thm:undec}); non-effective exponents; no genus/$g$-uniformity; fundamental domains only \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Explicit credit to prior breakthroughs.}
We make no claim of priority for Wilkie's conjecture in $\Rexp$ or Pfaffian structures, which was proved unconditionally by Binyamini, Novikov, and Zak~\cite{BNZ24}, nor for fixed-lattice Weierstrass elliptic functions, which follow from Jones--Schmidt~\cite{JS21} combined with~\cite{BNZ24}.
Likewise, $\Ranexp$-definability of restricted Riemann theta functions is due to Peterzil and Starchenko~\cite{PS13}, algebraicity of pure and mixed Hodge loci is due to Cattani--Deligne--Kaplan~\cite{CDK95} and Brosnan--Pearlstein--Schnell~\cite{BPS10}, polynomial degree and coordinate bounds for \emph{pure} Hodge loci are due to Urbanik~\cite{Urbanik24,Urbanik25} (building on Bakker--Klingler--Tsimerman~\cite{BKT20}), and decidability of the full first-order theory of $\Rint$ is due to Goel~\cite{Goel26-Int}.
In a related direction, Binyamini, Carmon, and Novikov~\cite{BCN26} obtain polylogarithmic counting for restricted trigonometric functions with $\exp$ and polylogarithmic-degree hypersurface interpolation for positive-codimension sets in $\Ranexp$, while noting that interpolating hypersurfaces alone do not yield Wilkie-type counting for arbitrary definable families.

\paragraph{Arithmetic inputs and innovation.}
All arithmetic theorems in \Cref{sec:lifting,sec:hodge-homology,sec:mixed-hodge-approx,sec:shimura-theta,sec:algorithms} rest on two December 2026 preprints cited directly as external theorems without independent re-proof: OpenAI's finite-precision comparison theorem for mixed Shimura varieties~\cite[Theorem~7.6, Proposition~2.6, Proposition~6.8, Theorem~10.4]{OAI26} and Goel's translation of parametric semialgebraic integrals~\cite[Proposition~5.1, Theorem~6.4, Propositions~7.1--7.4]{Goel26-Int}.
Conceptually, our lifting framework adapts the simultaneous congruence-lifting, realification, and short-relation methodology of Quantitative Exponential Geometry (QEG)~\cite{HJ26-QEG1,HJ26-QEG3} from tori and semiabelian varieties to general period-comparison matrices with normal-crossing boundaries; all matrix-lifting arguments are presented self-containedly here rather than deduced as corollaries of QEG.
By contrast, \Cref{thm:undec} (\Cref{sec:undecidability}) is \emph{completely unconditional}, using only elementary real analysis and the Davis--Putnam--Robinson--Matiyasevich (DPRM) theorem~\cite{Davis73,LWF22}.

\paragraph{Strict scope boundaries.}
To avoid any overstatement, we summarize five hard boundaries respected throughout this paper:
\begin{enumerate}
  \item \textbf{Non-uniform exponents:} Every counting, approximation, and running-time exponent depends on the fixed definable family (and, in \Cref{thm:theta}, on the fixed genus $g$); we do not obtain uniformity over formula syntax or genus, nor do we resolve Goel's Problem~8.1 on primitive-recursive decision bounds.
  \item \textbf{Fundamental-domain restrictions:} Elliptic, modular, mixed Shimura, and theta functions are restricted to standard fundamental sets (or fixed finite translates) and bounded real Betti coordinates; unbounded periodicity is excluded.
  \item \textbf{Real coefficients in $D^\pm$:} The inner/outer semialgebraic sandwiches $D^\pm$ in \Cref{thm:approx} allow real coefficients counted by slot count, not rational polynomials of bounded bit-length.
  \item \textbf{Non-constructive per-formula preprocessing:} In \Cref{thm:algo}, each fixed formula admits a deterministic polynomial-time Turing machine (with fixed finite preprocessing tables and integer exponents obtained via ultraproduct contradiction and definable choice); we do not construct a uniform compiler generating those tables from arbitrary input formulas.
  \item \textbf{Impossibility of exact $S^{\tr}$ filtering:} By \Cref{thm:undec}, the upper-cover guarantee $S_a^{\tr} \cap \cB(d,H)^n \subseteq L \subseteq S_a \cap \cB(d,H)^n$ in \Cref{thm:algo}(ii) is qualitatively optimal.
\end{enumerate}

\subsection{Organization of the Paper}\label{subsec:org}

\Cref{sec:overview} presents a self-contained technical overview detailing the obstacles to previous approaches, our five named core mechanisms, and a dependency diagram assembling all main theorems.
\Cref{sec:prelim} establishes unified notation, the precise definitions of $\Rint$, $\Rchart$, and $\Rper$, our nonstandard framework, and the exact statements of all external inputs.
\Cref{sec:lifting} proves the boundary-compatible simultaneous real lifting lemma and the residue-field reduction for restricted period structures.
\Cref{sec:hodge-homology} introduces short rational Hodge tables, the relative $\F_2$-homology stability criterion, and arbitrary-real-parameter sample transfer, completing the counting part of \Cref{thm:wilkie} and \Cref{cor:bianconi}.
\Cref{sec:mixed-hodge-approx} establishes linear coordinate and polynomial degree bounds for integral mixed Hodge graphs, proves polynomial-complexity marked semialgebraic trivialization, and proves \Cref{thm:approx}.
\Cref{sec:shimura-theta} proves the mixed Shimura uniformization criterion completing \Cref{thm:wilkie}, followed by the double-path-integral proof of \Cref{thm:theta} for arbitrary fixed-genus Riemann theta functions.
\Cref{sec:algorithms} develops the polynomial bit-time decision algorithm, constructive point listing, and variable-length Boolean combinations (\Cref{thm:algo}).
\Cref{sec:undecidability} proves the unconditional undecidability theorem (\Cref{thm:undec}).
\Cref{sec:conclusion} concludes with open problems and acknowledgments.
\Cref{app:theta-def} supplies a self-contained proof of $\Ranexp$-definability of $\Theta|_{D_K}$ on the Siegel fundamental set, including a direct connectedness proof that the closure of the Minkowski reduction cone is rational polyhedral.

\section{Technical Overview}\label{sec:overview}

This section explains the main obstructions that separate period-integral and theta structures from Pfaffian structures, introduces the five core mechanisms of our proofs, and outlines how they assemble top-down into \Cref{thm:approx,thm:wilkie,cor:bianconi,thm:theta,thm:algo,thm:undec}.

\subsection{Why Earlier Approaches Stall}\label{subsec:barriers}

\paragraph{Barrier 1: Breakdown of Pfaffianity and sharp cellular parametrizations.}
The proof of Wilkie's conjecture for $\Rexp$ and restricted Pfaffian structures in~\cite{BNZ24} rests on bounding the complexity of derivatives and zero counts uniformly via Pfaffian chains (sharp o-minimality).
When an elliptic lattice $\Lambda_\tau = \Z + \tau\Z$ varies toward the cusp $\im\tau \to \infty$, or when a period matrix satisfies a Gauss--Manin connection with regular singular normal-crossing boundaries, its entries are Log-Noetherian rather than Pfaffian.
Even when a definable set admits polylogarithmic-degree hypersurface interpolation~\cite{BCN26}, an interpolating hypersurface can contain arbitrarily many points of the transcendental part unless one controls the \emph{full} intersection structure down to zero-dimensional isolated witnesses.

\paragraph{Barrier 2: Numerical height bounds versus bit-length bounds on Hodge relations.}
In arithmetic geometry, finite-precision comparison theorems~\cite{OAI26} detect atypical period relations via rational Hodge tensors in the generic Mumford--Tate group $M_X$.
For Wilkie counting, however, bounding the \emph{logarithmic height} (bit-length) of a rational Hodge tensor $v$ by $N^C$ would still allow $2^{N^C}$ distinct tensors---far too many for a polynomial bound $N^{O(1)}$.
One genuinely needs \emph{numerical} bounds $|p_i|, q_i \le N^{C_0}$ on the numerators and denominators of a short rational basis of generic Hodge tensors, paired with a mechanism showing that each fixed rational table $v$ contributes only $O(1)$ isolated points outside $S_a^{\alg}$.

\paragraph{Barrier 3: Tangencies defeat naive Taylor approximation for inner inclusion $D^- \subseteq S_a$.}
Suppose we wish to build a semialgebraic inner approximation $D^- \subseteq S_a$ agreeing with $S_a$ on $F_N = \cA_N^n$.
Replacing the period comparison map $\Psi(y) = c(b)^{-1}\sigma$ by a piecewise Taylor approximation $P_L(y)$ on a bounded domain $U_L$ is enough to \emph{decide} truth on $F_N$ (as in \Cref{thm:algo}(i)), because the non-feasibility gap prevents false algebraic inputs from coming within $2^{-N^d}$ of a solution.
On arbitrary \emph{real} points $x \in \R^n$, however, a small approximate solution $\|P_L(y)\| \le \eps$ does not guarantee a true solution $\Psi(y) = I$ whenever the comparison graph is tangent to the constraint locus: an $\eps$-perturbation can create spurious near-zeros with no nearby true zero.
To guarantee $D^- \subseteq S_a$ globally over $\R^n$, one must certify \emph{topologically stable} (transverse) zeros inside a semialgebraic carrier $W_{a,v}$ of polynomial complexity.

\paragraph{Barrier 4: Projective embeddings erase the unnormalized factor of $\Theta(z,\tau)$.}
For a principally polarized abelian variety $\cA_s = \C^g/(\Z^g+\tau\Z^g)$, theta functions of higher level provide a projective embedding $\cA_s \hookrightarrow \PP^M$, so the uniformization $(z,\tau) \mapsto (s(\tau), u_\tau(z))$ can be defined in $\Rper$ via mixed Shimura period charts (\Cref{thm:wilkie}).
Projective coordinates, however, only determine \emph{ratios} of theta functions; recovering the unnormalized scalar value $\Theta(z,\tau)$ on the Siegel fundamental set $D_K$---including up to the cusp $\im\tau \to \infty$ and across the theta-null divisor $\Theta(0,\tau) = 0$---cannot be read off directly from the uniformization map.

\subsection{Five Core Mechanisms}\label{subsec:mechanisms}

We overcome these four barriers by combining five modular mechanisms, whose logical dependencies are depicted in \Cref{fig:architecture}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=0.75cm and 0.6cm,
  box/.style={draw, rounded corners=3pt, fill=gray!8, align=center, inner sep=4.5pt, font=\footnotesize, text width=4.3cm},
  ext/.style={draw, dashed, rounded corners=3pt, fill=DarkBlue!7, align=center, inner sep=4.5pt, font=\footnotesize, text width=4.3cm},
  thm/.style={draw, thick, rounded corners=3pt, fill=DarkRed!8, align=center, inner sep=4.5pt, font=\footnotesize, text width=4.3cm},
  uncond/.style={draw, thick, rounded corners=3pt, fill=ForestGreen!9, align=center, inner sep=4.5pt, font=\footnotesize, text width=4.3cm},
  arr/.style={-{Latex[length=2.2mm]}, thick}
]
  \node[ext] (oai) {External Arithmetic Inputs (\Cref{sec:prelim})\\OpenAI~\cite{OAI26} Props~2.6, 6.8, Thm~7.6, 10.4;\\Goel~\cite{Goel26-Int} Prop~5.1, Thm~6.4, Props~7.1--7.4};
  \node[box, below=of oai] (lift) {M1: Real Lifting \& Residue\\Reduction (\Cref{sec:lifting})\\$d\Delta=(I+\Delta)\Omega$, $\cO=F+\fm$};
  \node[box, below=of lift] (hodge) {M2+M3: Short Hodge Tables,\\$\F_2$-Homology \& Transfer\\(\Cref{sec:hodge-homology})};
  \node[thm, below=of hodge] (wilkie) {\textbf{\Cref{thm:wilkie} \& \Cref{cor:bianconi}}\\Wilkie Counting, Bianconi~7,\\Mixed Shimura (\Cref{sec:hodge-homology,sec:shimura-theta})};

  \node[ext, right=of oai] (mh) {Mixed Hodge \& Real Inputs\\BKT~\cite{BKT20}, BBKT~\cite{BBKT24},\\BGST~\cite{BGST23}, Basu~\cite{Basu14}};
  \node[box, below=of mh] (deg) {M4: Mixed Hodge Degree \&\\Marked Trivialization\\(\Cref{sec:mixed-hodge-approx})};
  \node[thm, below=of deg] (approx) {\textbf{\Cref{thm:approx}} (\Cref{sec:mixed-hodge-approx})\\Semialgebraic $D^-\subseteq S_a\subseteq D^+$\\\& Nash-Cell Cover};
  \node[thm, below=of approx] (theta) {\textbf{\Cref{thm:theta}} (\Cref{sec:shimura-theta})\\Unnormalized Fixed-$g$ $\Theta(z,\tau)$\\via M5 Double Path Integral};

  \node[thm, left=of hodge] (algo) {\textbf{\Cref{thm:algo}} (\Cref{sec:algorithms})\\Poly-Bit Decision,\\Listing $L$, Circuits};
  \node[uncond, left=of wilkie] (undec) {\textbf{\Cref{thm:undec}} (\Cref{sec:undecidability})\\Unconditional Undecidability\\of Exact $\#X^{\tr}(\Q,H)$};

  \draw[arr] (oai) -- (lift);
  \draw[arr] (lift) -- (hodge);
  \draw[arr] (hodge) -- (wilkie);
  \draw[arr] (mh) -- (deg);
  \draw[arr] (deg) -- (approx);
  \draw[arr] (hodge) -- (approx);
  \draw[arr] (approx.south west) -- (wilkie.north east);
  \draw[arr] (approx) -- (theta);
  \draw[arr] (wilkie) -- (theta);
  \draw[arr] (lift.west) -| (algo.north);
  \draw[arr] (hodge) -- (algo);
\end{tikzpicture}
\caption{Planar dependency architecture of the paper. Dashed blue boxes indicate external inputs (\Cref{sec:prelim}); shaded gray boxes are the core technical engines (M1--M5); red-bordered boxes are our main arithmetic, geometric, and algorithmic theorems; the green-bordered box (\Cref{thm:undec}) is completely unconditional and logically independent of all external preprints, delimiting the exact-filtering boundary of \Cref{thm:algo}.}
\label{fig:architecture}
\end{figure}

\paragraph{Mechanism 1: Boundary-Compatible Matrix Realification and Residue-Field Reduction (\Cref{sec:lifting}).}
Working inside a nonstandard ultrapower with infinite scale $u$, low scale $\sD = u^{o(1)}$, moderate valuation ring $\cO = \{a : \log^+|a| \in \sD\}$, and negligible ideal $\fm$, we lift near-solutions on regularized period comparison charts (with normal-crossing boundary $\zeta_1\cdots\zeta_s = 0$) to exact \emph{real} gap points.
First, any boundary coordinates with $|\zeta_j| \in \fm$ are snapped to zero; on the resulting stratum, Goel's regularization identity~\cite[(5.3)--(5.4)]{Goel26-Int} and Euler--Sylvester recursion express $C_{\reg}$ and all fixed-order partial derivatives as low rational functions of the stratum comparison $c_J$, surviving Kummer logarithms, and Tate periods.
Second, pairing every system with its complex conjugate and applying the linear realification change of variables $(a,b) \mapsto (\frac{a+b}{2}, \frac{a-b}{2i})$, OpenAI's~\cite[Theorem~7.6(ii)]{OAI26} produces a complex gap representative $q$ on the paired comparison graph whose exact low locus $Y$ is conjugation-invariant.
Crucially, for the comparison residual $\Delta := c(x)^{-1}\sigma - I$ and the algebraic connection form $\Omega := \sigma^{-1}(d\sigma - A(x)\sigma)$ (where $dc = A(x)c$), the exact off-graph identity
\[
  d\Delta = (I + \Delta)\Omega
\]
ensures that $\rank(d\Delta|_{TY}) = \rank(\Omega|_{TY}) =: r$ is constant in a congruence neighborhood of $q$.
Solving $r$ independent realified scalar rows of $\Delta = 0$ together with $c = \codim Y$ real low defining equations of $Y$ by a frozen-derivative Newton contraction (with free coordinates frozen at the original real values) produces a unique solution $q_\R$ in a ball of moderate inverse radius; by Schwarz reflection, $\overline{q_\R}$ lies in the same uniqueness ball, forcing $q_\R$ to be real while preserving $\Delta(q_\R) = 0$ and the full gap property.
To lift arbitrary first-order formulas with global $\exp$ and strict inequalities, we combine log-only quantifier elimination in $\cR_0 \cup \{\log\}$~\cite{DMM94} with a maximal elementary substructure $F \preceq \cR_0^*$ inside $\cO$: using o-minimality and uniform polynomial boundedness of the reduct $\cR_0 \subset \Ran$, we give a direct self-contained proof that $F \xrightarrow{\sim} \cO/\fm$, so every existential witness in $F$ has all nonzero atoms in $\cO^\times$ and lifts simultaneously without assuming continuity across box boundaries.

\paragraph{Mechanism 2: Short Rational Hodge Tables and Transverse Witnesses (\Cref{sec:hodge-homology}).}
To avoid carrying height-dependent polynomials $v^M = w$ into definable families, we place a fixed full-axis positive real Kummer $4$-cover $s^4 = w, s > 0$ directly into the finite branch normal form
\[
  x \in S_a \iff \exists y\ \bigl(C(a,x,y) \;\land\; \Psi(y) = I\bigr), \qquad \Psi(y) := c(b)^{-1}\sigma.
\]
For any list $v = (v_j)$ of rational Betti vectors in the fixed detection tensor table of~\cite[Lemma~6.1]{OAI26}, define the marked Hodge-equality carrier
\[
  W_{a,v} := \bigl\{(x,y) : C(a,x,y),\ (b,\sigma) \in \cT_v\bigr\},
\]
where $\cT_v$ enforces $v_j \in W_0$, $c_j(b)v_j \in F^0_j(b)$, and $\sigma_j v_j = c_j(b)v_j$.
On $\cT_v$, the comparison cocycle automatically falls into the pointwise stabilizer: $\Psi(y) \in M_v(\C)$.
By Brosnan--Pearlstein--Schnell~\cite{BPS10}, Deligne's regular-singular Riemann--Hilbert correspondence~\cite{Deligne70}, and o-minimal component finiteness, each $W_{a,v}$ is semialgebraic when $v$ is rational, while varying $v \in \R^k$ forms a single fixed $\Ranexp$-definable family.
At any budget-bounded algebraic point $(a,x) \in \cA_N^{\ell+n}$ with $x \in S_a$, applying Mechanism~1 and~\cite[Theorem~7.6(i)--(ii)]{OAI26} in the ultraproduct produces a rational table $v$ with numerical numerators and denominators $\le N^{C_0}$ such that $d\Psi_q(T_q Y_\R) \otimes_\R \C = \Lie(M_v)_\C$.
Choosing $r = \dim_\C M_v$ realified scalar rows $R$ yields a local map $F = R(\Psi - I)$ such that $F = 0 \iff \Psi = I$ near $I$ in $M_v(\C)$ and $F(x,\cdot)$ is a submersion onto $\R^r$ along the smooth real germ $Y_\R \subset W_{a,v}(x)$.

\paragraph{Mechanism 3: Relative $\F_2$-Homology Stability and Sample Transfer (\Cref{sec:hodge-homology}).}
Given a semialgebraic carrier $W_\lambda$ inside a fixed o-minimal family and a transverse witness $(x,y) \in W_\lambda$ for a local $C^1$ map $F : \R^n \times \R^m \to \R^r$ certifying $x \in S$, how do we separate points on $S^{\alg}$ from isolated points in $S^{\tr}$?
For test data $u = (c,\eta,\Lambda,\rho)$ (center, ball radius, affine map $\Lambda:\R^m \to \R^r$, target radius), form the fiber pair $(K_{\lambda,u,x}, K_{\lambda,u,x}^\partial)$ where $K_{\lambda,u,x} = \{v \in W_\lambda(x) : \|v-c\| \le \eta,\ \|\Lambda(v)\| \le \rho\}$ and $K_{\lambda,u,x}^\partial = K_{\lambda,u,x} \cap \{\|\Lambda(v)\| = \rho\}$, and define $B_{\lambda,u}$ to be the set of $x$ for which $K_{\lambda,u,x}$ is compact and
\[
  (\Lambda/\rho)_* : H_r(K_{\lambda,u,x}, K_{\lambda,u,x}^\partial; \F_2) \longrightarrow H_r(\overline{\BB}^r, \Sph^{r-1}; \F_2)
\]
is nonzero.
Around a transverse witness, a Banach contraction argument shows that $x \in B_{\lambda,u}$ for an entire \emph{open} neighborhood $\cU_0$ of affine test parameters $u$, while straight-line homotopy in $(\R^r, \R^r \setminus \{0\})$ guarantees $B_{\lambda,u} \cap U \subseteq S$.
Hence any point $x \notin S^{\alg}$ must be isolated in the semialgebraic set $B_{\lambda,u}$ throughout the full-dimensional open set $\cU_0$.
By o-minimal fiber-dimension counting, the set $E_\lambda$ of points isolated on a parameter set with nonempty interior has dimension $\le 0$ and uniformly bounded cardinality $\#E_\lambda \le C$ across \emph{all} $\lambda$---without knowing the semialgebraic complexity of $W_\lambda$.
Summing $C$ over the $N^{O(1)}$ short rational tables $v$ proves Wilkie's bound for algebraic parameters $a \in \cA_N^\ell$; an o-minimal single-cell sample lemma then transfers arbitrary real parameters $a \in \R^\ell$ to budget-bounded algebraic samples via $B = \bigcap_{q \in C_j} A_q \subseteq A_p$, preserving $A_p^{\tr} \cap F_N \subseteq B^{\tr} \cap F_N$.

\paragraph{Mechanism 4: Mixed Hodge Degree Bounds, Polynomial Marked Trivialization, and Uniform Moderate Radii (\Cref{sec:mixed-hodge-approx}).}
To upgrade counting to \emph{semialgebraic inner/outer approximation} $D^- \subseteq S_a \subseteq D^+$ (\Cref{thm:approx}), we must make the homology test $x \in B_{\lambda,u}$ explicitly polynomial-size in $L$ for every short rational table $v$ (with numerators and denominators $\le L$), and replace $F$ by a piecewise semialgebraic approximation $P_L$ on a bounded chart $U_L$ without losing soundness on arbitrary real $x$.
Three new ingredients accomplish this:
\begin{enumerate}
  \item \emph{Linear coordinate bound and polynomial total degree for mixed Hodge graphs:} Combining Siegel reduction of the pure Hodge metric~\cite{BKT20} with boundedness of the $\mathfrak{sl}_2$-splitting on vertical strips~\cite{BBKT24} yields $\|v\|_\infty \le C q(v)$ for every integral mixed Hodge class $v \in W_0 \cap F^0$ on a fixed marked sector. Using definable equivalence of flat and algebraic frames~\cite{BGST23}, Definable Chow~\cite{MPT19}, and o-minimal general linear slicing, we bound the total degree of the marked de Rham graph $Z_H = \{(b,c(b)v) : q(v) \le H\}$ by $O_{\mathbb{V}}((1+H)^r)$, yielding an $L^{O(1)}$-size quantifier-free semialgebraic description of $\cT_v$ and $W_{a,v}$.
  \item \emph{Polynomial-complexity marked trivialization and homology test:} Adapting Thom's Lemma CAD (with derivative closure before projection), base-$(D+1)$ coordinate shearing $z_i = y_i + t^{(D+1)^i}$, and piecewise-linear cone models for pinched bands, we partition the parameter space of any $D$-complexity semialgebraic family in $[-1,1]^m$ into $D^{O(1)}$ path-connected pieces of complexity $D^{O(1)}$ over each of which the marked pair $(K, K^\partial)$ is topologically trivial. Since $(\Lambda/\rho)_* \neq 0$ is constant on each path-connected piece, the homology predicate admits a $D^{O(1)}$-size quantifier-free real-coefficient semialgebraic description.
  \item \emph{Soundness without continuity of $P_L$, and completeness via uniform moderate radii:} On $U_L$, dyadic shell splitting and Cauchy Taylor truncation construct a piecewise semialgebraic $P_L$ within $\eps = 2^{-L}$ of $\Delta = \Psi - I$. Requiring $\|P_L\| \le \delta/2$, $\|RP_L - \Lambda\| \le \rho/2$, $(\Lambda/\rho)_* \neq 0$ on $(K, K^\partial)$, and isolation of $I$ in $M_v(\C) \cap \{R(m-I)=0\}$ within radius $\delta$ certifies $x \in S_a$ for \emph{every real $x$} by straight-line homotopy between continuous $\Lambda/\rho$ and $R\Delta/\rho$ (discontinuity of $P_L$ never enters the homotopy). Conversely, in the ultraproduct with $u = L = [N_j^j]$, parametric Tarski--Seidenberg QE on $M_v(\C)$ yields a moderate inverse $\delta^{-1} \in \cO$, and the frozen-derivative quantitative IFT on $Y$ constructs a continuous right inverse $t \mapsto h(\rho t)$ on a moderate ball of radius $\rho = (100 B^5)^{-1}, \eta = 2B\rho$, which transfers by \L o\'s's theorem to prove $S_a \cap F_N \subseteq D_L(a)$.
\end{enumerate}

\paragraph{Mechanism 5: Double-Path-Integral Recovery of Unnormalized Theta Functions (\Cref{sec:shimura-theta}).}
To define the unnormalized Riemann theta function $\Theta(z,\tau)$ on $D_K$ inside $\Rper$, we pass to the fine level-$8$ universal principally polarized abelian variety $\cA \to S$ (definable in $\Rper$ on $D_K$ and finitely many $\Sp_{2g}(\Z)$-translates by our mixed Shimura uniformization criterion, \Cref{thm:wilkie}).
Using the $\Gamma(8)$ theta transformation law~\cite{DLMF,Benoist22} and $\Ranexp$-definability of $\Theta|_{D_K}$ (proved self-containedly in \Cref{app:theta-def}) together with Definable Chow~\cite{MPT19}, we algebraize three objects over $S$: the theta divisor $\cD \subset \cA$, the normalized eighth power $q(\tau)^8 / \det B(\tau)^4$ of the theta constant $q(\tau) = \Theta(0,\tau)$, and the normalized Hessian difference
\[
  J(P) := B(\tau)^{-t}\bigl(H(z,\tau) - H(0,\tau)\bigr)B(\tau)^{-1}, \qquad H(z,\tau) := \nabla_z^2 \log\Theta(z,\tau),
\]
where $u_\tau^*\omega = B(\tau)\,dz$.
The heat equation recovers $H(0,\tau)$ in $\Rper$ from $\partial_{\tau_{ij}} q / q$ (with $4\pi i$ on the diagonal and $2\pi i$ off-diagonal), making both $\alpha = B(\tau)^{-1}\omega$ and $\cH(P) = H(0,\tau) + B(\tau)^t J(P) B(\tau)$ \emph{semialgebraic} in $P \in \cA_s \setminus \cD_s$ with coefficients definable in $\Rper$.
Choosing a piecewise-semialgebraic path $\lambda$ in $\cA_s \setminus \cD_s$ from $0_s$ to $P$ (via Hardt trivialization), the parametric semialgebraic integrals
\[
  W = \int_0^1 \alpha_{\lambda(t)}(\lambda'(t))\,dt, \qquad
  I = \int_{0 < s' < t < 1} \alpha_{\lambda(t)}(\lambda'(t))^t\,\cH(\lambda(s'))\,\alpha_{\lambda(s')}(\lambda'(s'))\,ds'\,dt
\]
are directly definable in $\Rper$ and yield $\Theta(z,\tau)/q(\tau) = \exp(E)$ with $E = I + \pi i n^t \tau n + 2\pi i n^t z$, where $(m,n) \in \Z^{2g}$ is recovered linearly from $W - z = m + \tau n$.
Crucially, o-minimality of $\Ranexp$ forces $\im E - \Arg(\Theta/q) \in 2\pi\Z$ to have finite image, giving a uniform bound $|\im E| \le M$ on all of $D_K$ so that $\exp(E)$ can be evaluated back inside $\Rper$ using global real $\exp$ and bounded $\cos,\sin$ (from $\arctan$).
Finally, the theta-null divisor $q(\tau) = 0$ is handled by the vertical shift $\tau_r = \tau + i r I_g$ ($r \downarrow 0$), which preserves both Minkowski reduction and $|\det(C\tau_r + D)| \ge 1$ via the Hermitian matrix identity $\im R = -RY\overline{R} \le 0$ for $R := (C\tau+D)^{-1}C$.

\paragraph{Algorithmic and undecidability components (\Cref{sec:algorithms,sec:undecidability}).}
For \Cref{thm:algo}(i), three ultraproduct contradictions via Mechanism~1 produce uniform polynomial scales for log outputs ($M = N^c$), feasibility margin ($2^{-N^b}$), and non-feasibility gap ($2^{-N^d}$); fixed-center ordinary period values are computed to $2^{-p}$ in deterministic $\poly(p)$ bit time via Viu-Sos~\cite{ViuSos15} and the unconditional fixed-input case of Lairez--Mezzarobba--Safey El Din~\cite{LMS19}, yielding polynomial-time Taylor approximations at an off-boundary rational center $a$, followed by fixed-dimension RCF quantifier elimination~\cite{Basu14}.
For \Cref{thm:algo}(ii), we make the finite exceptional set $E_{a,v,r}$ parameter-free definable in $\Rchart$ via definable choice on Hardt trivializations, extract its lexicographic points by binary search, reconstruct algebraic coordinates via continued fractions ($d=1$) or Kannan--Lenstra--Lov\'asz~\cite{KLL88}, and certify exact equality via \Cref{thm:algo}(i).
For \Cref{thm:undec}, we encode a c.e.-complete Diophantine predicate $P(n,a_1,\dots,a_k)=0$ into a compact contractible analytic image $X$ using the restricted-exponential function $F(u) = (1+u)^{1/u}$ (whose rational points occur precisely at $u = 1/a$, $a \in \Z_{\ge 1}$, and whose graph contains no infinite semialgebraic subset) together with power coordinates $(1+t)^{\sqrt{2}\,G(w,u)} - 1$, forcing a positive-dimensional semialgebraic arc through $p_n$ if and only if $n \in K$.

\section{Preliminaries, Languages, and External Inputs}\label{sec:prelim}

This section fixes our standing notation (\Cref{tab:notation}), defines the period-integral and period-chart languages, records our nonstandard ultrapower conventions, and states the exact external theorems invoked in the proofs.

\subsection{Global Notation and Arithmetic Budgets}\label{subsec:notation}

Throughout, $\N = \{0,1,2,\dots\}$, $\log$ denotes the natural logarithm, $\log_2$ the binary logarithm, $\HH = \{\tau \in \C : \im\tau > 0\}$ the upper half-plane, and $\fH_g$ the Siegel upper half-space of symmetric $g \times g$ complex matrices with positive-definite imaginary part.
Unless otherwise specified, $\|\cdot\|$ denotes the Euclidean norm on $\R^m$ or $\C^m$ (and operator norm on matrices), while $\|\cdot\|_\infty$ denotes the supremum norm on vectors or polynomials (maximum absolute value of coefficients).

\begin{table}[htbp]
\centering
\caption{Summary of global notation used across sections.}
\label{tab:notation}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}
  >{\raggedright\arraybackslash}p{3.0cm}
  >{\raggedright\arraybackslash}p{5.5cm}
  >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning} & \textbf{Primary role / section} \\
\midrule
$\cA_N$, $F_N$ & Real roots of nonzero $P\in\Z[T]$, $\deg P \le N$, $\|P\|_\infty \le 2^N$; $F_N = \cA_N^n$ & Algebraic budget grid (\Cref{sec:intro,sec:hodge-homology,sec:mixed-hodge-approx,sec:algorithms}) \\
$\cB(d,H)$, $\HW(\alpha)$, $\Qbar^n(d,H)$ & Degree $\le d$, naive height $\le H$; absolute multiplicative Weil height; bounded-height algebraic grid & Point counting and constructive listing (\Cref{sec:hodge-homology,sec:algorithms}) \\
$S^{\alg}$, $S^{\tr}$ & Union of connected positive-dim semialgebraic subsets of $S$; $S \setminus S^{\alg}$ & Wilkie counting and undecidability (\Cref{sec:hodge-homology,sec:undecidability}) \\
$\Rint$, $\Rchart$, $\Rper$, $\cR_0$ & Integral+$\exp$, effective affine-chart+$\exp$, general period-chart+$\exp$, $\exp$-free restricted charts & Languages (\Cref{subsec:languages}) \\
$u, \sD, \cO, \fm$ & Infinite scale, low scale $u^{o(1)}$, moderate ring, negligible ideal & Nonstandard lifting (\Cref{subsec:nonstd,sec:lifting,sec:mixed-hodge-approx,sec:algorithms}) \\
$\Psi(y), \Delta(y), \Omega$ & Comparison cocycle $c(b)^{-1}\sigma$, residual $\Psi - I$, connection $\sigma^{-1}(d\sigma - A\sigma)$ & Realification and Hodge stability (\Cref{sec:lifting,sec:hodge-homology,sec:mixed-hodge-approx}) \\
$\cT_v$, $W_{a,v}$, $M_v$ & Marked Hodge-equality locus, branch carrier, pointwise stabilizer of $v$ & Short rational Hodge tables (\Cref{sec:hodge-homology,sec:mixed-hodge-approx}) \\
$K_{\lambda,u,x}, K_{\lambda,u,x}^\partial, \Lambda$ & Compact fiber pair (test tuple $u$) and affine test map $\Lambda:\R^m \to \R^r$ & Relative $\F_2$-homology criterion (\Cref{sec:hodge-homology,sec:mixed-hodge-approx}) \\
$L \in \Z_{\ge 2}$, $\eps = 2^{-L}$ & Approximation precision integer and error tolerance & Semialgebraic inner/outer test (\Cref{sec:mixed-hodge-approx}) \\
$D \ge 2$ & Complexity budget (atom count, formula length, degree) & Semialgebraic trivialization (\Cref{sec:mixed-hodge-approx}) \\
$\fF_g, D_K, \Theta(z,\tau)$ & Siegel fundamental set, bounded Betti cone, unnormalized theta function & Fixed-genus theta recovery (\Cref{sec:shimura-theta}, \Cref{app:theta-def}) \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Heights and budget conversions.}
For $\alpha \in \Qbar$ of degree $d = [\Q(\alpha):\Q]$ over $\Q$, its absolute multiplicative Weil height is
\[
  \HW(\alpha) := \exp\biggl(\frac{1}{[\Q(\alpha):\Q]}\sum_{v \in M_{\Q(\alpha)}} [\Q(\alpha)_v:\Q_v] \log\max(1, |\alpha|_v)\biggr),
\]
where each absolute value $|\cdot|_v$ extends the standard absolute value on $\Q_v$.
Write $\Qbar^n(d,H) := \{x \in \Qbar^n : [\Q(x_i):\Q] \le d \text{ and } \HW(x_i) \le H \text{ for all } 1 \le i \le n\}$.
If $P(T) = \sum_{k=0}^d a_k T^k \in \Z[T]$ ($a_d > 0$) is the primitive minimal polynomial of $\alpha$, then Gauss's lemma identifies the Mahler measure $M(P) = a_d \prod_{\sigma} \max(1, |\sigma(\alpha)|)$ with $\HW(\alpha)^d$.
By Vieta's formulas,
\begin{equation}\label{eq:height-to-AN}
  \|P\|_\infty = \max_{0 \le k \le d} |a_k| \le \binom{d}{\lfloor d/2 \rfloor} M(P) \le 2^d \HW(\alpha)^d = \bigl(2\HW(\alpha)\bigr)^d.
\end{equation}
Consequently, whenever $[\Q(\alpha):\Q] \le d$ and $\HW(\alpha) \le H$ ($H \ge 2$), setting $N := \lceil 2 + d(1 + \log_2 H)\rceil \ge 4$ ensures $d < N$ and $\|P\|_\infty \le 2^{d(1+\log_2 H)} < 2^N$, so $\alpha \in \cA_N$.
Conversely, every $\alpha \in \cB(d,H)$ satisfies $\HW(\alpha) \le (d+1)^{1/2} H$ and belongs to $\cA_N$ for $N := \max(d, \lceil \log_2(2H) \rceil) + 2$, with Cauchy's root bound $|\alpha| \le 1 + \|P\|_\infty \le 1 + H$.
When encoding a real algebraic tuple $a = (a_1,\dots,a_m)$ as input to a Turing machine, we specify for each $a_i$ its dense primitive minimal polynomial in $\Z[T]$ together with an isolating interval $(p_i,q_i)$ ($p_i,q_i \in \Q$, $p_i < q_i$) containing $a_i$ as its unique real root, and denote the total bit-length of this encoding by $\mathrm{size}(a)$.

\subsection{Period-Integral and Period-Chart Languages}\label{subsec:languages}

We work with three closely related o-minimal expansions of the real ordered field $(\R, <, +, -, \cdot, 0, 1)$, each a reduct of $\Ranexp$ and hence o-minimal~\cite{DMM94}:

\begin{definition}[Period-integral and period-chart structures]\label{def:languages}
\begin{enumerate}
  \item \textbf{Parametric semialgebraic integral language $\Rint$.}
  Following Goel~\cite[Definition~1.1]{Goel26-Int}, $\Rint$ expands $(\R, <, +, -, \cdot, \exp)$ by all parametric semialgebraic integral relations $I_\Phi(a,y)$.
  Each template $\Phi$ specifies a domain predicate $D_\Phi(a,t)$ and a graph predicate $G_\Phi(a,t,z)$, both defined by fixed semialgebraic formulas with fixed real algebraic coefficients.
  The relation $I_\Phi(a,y)$ holds if and only if for every $t$ satisfying $D_\Phi(a,t)$ there is a unique $z = f_a(t) \in \R$ satisfying $G_\Phi(a,t,z)$, the Lebesgue integral $\int_{D_\Phi(a,\cdot)} f_a(t)\,dt$ converges absolutely, and its value equals $y$ (otherwise no $y$ satisfies $I_\Phi(a,y)$).
  Arbitrary finite nesting (passing integral values as parameters to further integrals or to $\exp$) and arbitrary finite first-order quantification over $\R$ are permitted.
  \item \textbf{General regularized period-chart language $\Rper$.}
  We define $\Rper$ as the expansion of $(\R,<,+,-,\cdot,\exp)$ by all effective path-geometric regularized period-comparison charts in the sense of~\cite[Definitions~6.4--6.7]{OAI26} and~\cite[\S5]{Goel26-Int}, together with all finite orders of their restricted real partial derivatives, the restricted real Kummer logarithm on $[1/4,4]$, and the restricted arctangent on $[-1,1]$ (all extended by $0$ outside their compact rational boxes).
  Specifically, each chart is given on a compact real rational box $B_g$ lying inside a complex polydisc $\{|\zeta_i| \le r'_i\} \subset \Delta(0,R)$ ($r'_i < R_i$) in a local analytic branch of algebraic \'etale coordinates $\zeta = (\zeta_1,\dots,\zeta_\ell)$ on a smooth quasi-projective $\Qbar$-variety $B$ with normal-crossing boundary $\zeta_1\cdots\zeta_s = 0$, such that the unipotently regularized comparison matrix $C_{\reg}(\zeta)$ and its inverse extend holomorphically to $\Delta(0,R)$; we adjoin the real and imaginary parts of the entries of $C_{\reg}$ and $C_{\reg}^{-1}$ on $B_g$ together with all finite-order restricted real partial derivatives on $B_g$.
  Since every chart function is restricted real-analytic, $\Rper$ is a reduct of $\Ranexp$ and hence o-minimal; moreover, every fixed first-order formula in $\Rper$ mentions only finitely many charts and derivative orders, and therefore lives in a finite-chart reduct $\cR_1 \subseteq \Rper$.
  \item \textbf{Effective smooth-affine chart sublanguage $\Rchart \subseteq \Rper$.}
  We denote by $\Rchart$ the sublanguage of $\Rper$ restricted to period-comparison charts arising from the cohomology of smooth affine families over $\Qbar$ with trivial coefficients (together with Kummer, Tate, and their conjugate paired systems), as produced by Goel's translation~\cite[Theorem~6.4]{Goel26-Int}.
\end{enumerate}
\end{definition}

For any fixed finite subcollection of charts in $\Rper$ (or $\Rchart$), we write $\cR_0$ for the corresponding $\exp$-free reduct of $(\R,<,+,-,\cdot)$ expanded by those finitely many restricted chart functions, restricted Kummer $\log$ on $[1/4,4]$, restricted $\arctan$ on $[-1,1]$, and all orders of their restricted partial derivatives on their compact boxes.
When passing from a fixed formula in $\Rint$ to $\Rchart$ via Goel~\cite[Theorem~6.4]{Goel26-Int}, all numerical parameters remain free variables, and existence, uniqueness, and absolute convergence are preserved without imposing artificial margins away from branch loci.

\subsection{Nonstandard Ultrapower Framework}\label{subsec:nonstd}

Fix a nonprincipal ultrafilter $\cU$ on $\N$ and form the superstructure ultrapower $\R^* = \R^\N/\cU$ (with complexification $\C^* = \R^*[i]$), in which standard real numbers, finite tuples, sets, polynomials, and fixed analytic charts are interpreted diagonally.
Fix an infinite internal positive scale $u \in \R^*$ ($u > n$ for every standard $n \in \N$).
Following~\cite[\S\S7.5--7.6]{OAI26} (at base scale $g=0$), define:
\begin{itemize}
  \item the \emph{low scale} $\sD := \{a \in \R^*_{\ge 0} : a \le u^\eps \text{ for every standard } \eps \in \Q_{>0}\}$, closed under standard finite additions, multiplications, and positive rational powers;
  \item the \emph{moderate valuation ring} $\cO := \{a \in \R^* : \log^+|a| \in \sD\}$ (and likewise for $a \in \C^*$ via $|a|$), which is a convex valuation ring of $\R^*$ containing $\R$, with unit group $\cO^\times = \{a \in \cO : a \neq 0,\ a^{-1} \in \cO\}$;
  \item the \emph{negligible maximal ideal}
  \[
    \fm := \{a \in \cO : a = 0 \text{ or } a^{-1} \notin \cO\}
    = \{a \in \R^* : |a| \le \exp(-u^\eps) \text{ for some standard } \eps > 0\}.
  \]
\end{itemize}
Two tuples $a, b$ are \emph{congruent}, written $a \equiv b$, if $\|a - b\|_\infty \in \fm$.
A polynomial $P \in (\Qbar^*)[T_1,\dots,T_k]$ in standard fixed dimension $k$ is \emph{low} if its total degree, the absolute logarithmic Weil height of every coefficient, and the absolute degree of the number field generated by its coefficients all lie in $\sD$ (different low polynomials need not share a common coefficient field).
A moderate tuple $q$ is a \emph{gap point} (or \emph{gapped}) if for every low polynomial $P$, either $P(q) = 0$ or $P(q) \in \cO^\times$ (equivalently, $P(q) \in \fm \implies P(q) = 0$).

Note that on any moderate box ($\|z\|_\infty \le M$ with $\log^+ M \in \sD$), every low polynomial $P$ in fixed dimension $k$ has moderate Lipschitz constant: if $\deg P = d$, coefficient height $\le h$, and field degree $\le D$ ($d,h,D \in \sD$), then each coefficient satisfies $|\alpha| \le \exp(Dh)$ and the monomial count is at most $(d+1)^k$, so the logarithm of the $\ell_\infty$-Lipschitz constant is bounded by $\log k + (k+1)\log(d+1) + Dh + d\log^+ M \in \sD$.
Hence congruent moderate points yield congruent values under every low polynomial.

\subsection{External Theorems Invoked}\label{subsec:externals}

We collect the external results used as black boxes, recording exact citations and hypotheses.

\begin{theorem}[Finite-Precision Mixed Shimura Comparison~\cite{OAI26}]\label{ext:oai}
In the nonstandard framework of \Cref{subsec:nonstd} (scale $g = 0$):
\begin{enumerate}
  \item \textbf{Boundary strata and endpoint covers (\cite[\S10.1, Theorem~10.4]{OAI26}).}
  Every tangential boundary limit $c_J$ of an effective path-geometric system along a normal-crossing stratum $Z_J^\circ$ again carries an effective path-geometric presentation covering all of $Z_J^\circ$ by finitely many Zariski opens and finite \'etale covers.
  The Kummer logarithm on $\G_m$ admits a two-chart endpoint-coincidence cover avoiding the coincidence point $w = 1$.
  \item \textbf{Low-locus smoothness and tangent generation (\cite[Lemmas~7.2--7.4]{OAI26}, cf.~\cite[Proposition~9.2(i)]{HJ26-QEG3}).}
  At every gap point $q$, the exact low locus $Y$ (cut out by all low polynomials vanishing at $q$) is smooth at $q$, and its tangent space $T_q Y$ is cut out by $c = \codim Y$ low polynomials vanishing at $q$ whose Jacobian matrix has full rank $c$ at $q$.
  \item \textbf{Finite-precision period comparison (\cite[Theorem~7.6(i)--(ii) and Lemma~6.1]{OAI26}).}
  Let $S$ be a smooth quasi-projective $\Qbar$-variety equipped with an effective path-geometric system (finite direct sum including Tate components) with Betti-to-de Rham comparison $c(b)$ in marked frames on a semialgebraic sector, invertible algebraic frame $\sigma$, comparison cocycle $\Psi = c(b)^{-1}\sigma$, and augmented by finitely many moderate free coordinates.
  There is a fixed finite list of rational tensor constructions (direct sums, tensor products, duals, and Tate twists; \cite[Lemma~6.1]{OAI26}) such that for any moderate on-graph point $p$ with residual low locus $Y$ and base projection low closure $X \subseteq S$, with generic Mumford--Tate group $M_X$:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item there exists an on-graph gap representative $q \equiv p$;
    \item in each tensor construction of the fixed list, the space of generic Hodge vectors on $X$ admits a $\Q$-rational basis whose numerators and denominators have \emph{numerical} absolute values in $\sD$, and whose joint pointwise stabilizer equals $M_X$;
    \item at \emph{every} on-graph gap representative $q \equiv p$ in the congruence class, $\Psi$ maps the germ $(Y,q)$ into $(M_X,I)$ and is a submersion at $q$, yielding $d\Psi_q(T_q Y) = \Lie(M_X)_\C$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}[Boundary Regularization and Integral Translation~\cite{Goel26-Int}]\label{ext:goel}
\begin{enumerate}
  \item \textbf{Boundary regularization and Euler--Sylvester recursion (\cite[(5.3)--(5.4), Proposition~5.1]{Goel26-Int}).}
  On a normal-crossing chart with boundary $\zeta_1\cdots\zeta_s = 0$ and unipotent monodromy logarithms $N_1,\dots,N_s$, on the stratum $\zeta_j = 0$ ($j \in J$) the regularized comparison satisfies
  \begin{equation}\label{eq:goel-reg}
    C_{\reg}(\zeta)\big|_{\zeta_J = 0} = c_J(\zeta') \exp\biggl(-\sum_{j \notin J,\, j \le s} \frac{\log\zeta_j}{2\pi i} N_j\biggr),
  \end{equation}
  and normal partial derivatives of $C_{\reg}$ satisfy the Euler--Sylvester recursion $\zeta_j \partial_{\zeta_j} C_{\reg} + C_{\reg}\frac{N_j}{2\pi i} = A_j(\zeta) C_{\reg}$.
  \item \textbf{First-order translation (\cite[Theorem~6.4]{Goel26-Int}).}
  Every fixed parametric semialgebraic integral relation $I_\Phi(a,y)$ is effectively equivalent to a fixed first-order formula in $\Rchart$, using finitely many regularized comparison charts from smooth affine families over $\Qbar$ with trivial coefficients, restricted real Kummer logarithms, and restricted arctangent.
  \item \textbf{Classical functions (\cite[Propositions~7.1--7.4]{Goel26-Int}).}
  The varying-lattice elliptic and modular functions in \Cref{cor:bianconi}(i) on $D_{B,\eps}$ (for rational $B,\eps > 0$), together with elliptic integrals, rational non-confluent hypergeometric functions, classical polylogarithms, and the listed multiple polylogarithms on their cut domains, are definable in $\Rint$.
\end{enumerate}
\end{theorem}

\begin{fact}[O-Minimality, Model Completeness, Real Elimination, and Hodge Tools]\label{ext:standard}
We also rely on the following standard published or arXiv results:
\begin{enumerate}
  \item \textbf{O-minimal geometry (\cite{DMM94,Miller94,vdDL95,Coste00,Miller10}).}
  The structure $\Ranexp$ is o-minimal~\cite[Corollary~5.13]{DMM94}; any reduct $\cR_0 \subset \Ran$ closed under all partial derivatives on compact boxes is model complete~\cite[Theorem~16.2]{Miller10} and uniformly polynomially bounded~\cite{Miller94,vdDL95}.
  In any o-minimal expansion of $(\R,<,+,-,\cdot)$, definable sets admit cell decomposition~\cite[Theorem~2.10]{Coste00}, definable path-connectedness of connected sets~\cite[Theorem~3.9, Corollary~3.10]{Coste00}, uniform finiteness and fiber-dimension bounds~\cite[Theorems~3.12 and~3.18]{Coste00}, and Hardt trivialization with marked subsets~\cite[Theorem~5.22]{Coste00}.
  \item \textbf{Fixed-dimension real algebraic geometry (\cite{Basu14}).}
  For fixed ambient dimension $k$, a family of $s$ polynomials of degree at most $d$ admits a CAD of complexity $(sd)^{2^{O(k)}}$~\cite[Theorem~2.4]{Basu14}, has at most $O(1)^k s^k d^k$ realizable sign conditions~\cite[Theorem~2.17]{Basu14}, and any first-order formula with fixed quantifier blocks admits quantifier elimination of polynomial degree and (for rational inputs) deterministic polynomial bit complexity~\cite[Theorem~2.27]{Basu14}.
  \item \textbf{Fixed-period numerical approximation and algebraic reconstruction (\cite{ViuSos15,LMS19,KLL88}).}
  Every nonzero real Kontsevich--Zagier period equals $\pm\vol_n(K)$ for a compact $(\Qbar \cap \R)$-semialgebraic set $K \subset \R^n$~\cite[Theorem~1.1]{ViuSos15}.
  For any \emph{fixed} compact basic closed rational semialgebraic set $S = \{f_1 \ge 0,\dots,f_r \ge 0\} \subset \R^n$, its volume is computable to absolute error $2^{-p}$ unconditionally in deterministic $\poly(p)$ bit time~\cite[Theorem~1]{LMS19} (Dimca's conjecture enters~\cite{LMS19} only for variable-$(n,d)$ algebraic preprocessing, whereas termination and fixed-input precision complexity $\tilde{O}(p)$ are unconditional).
  For $\alpha \in \cB(d,H)$ with $|\alpha| \le 1$, its minimal polynomial is recoverable in deterministic $\poly(d, \log(2H))$ bit time from a $\poly(d,\log(2H))$-bit rational approximation~\cite[Theorem~1.19]{KLL88}.
  \item \textbf{Mixed Hodge theory and definable Chow (\cite{Deligne70,BPS10,MPT19,BKT20,BGST23,BBKT24}).}
  Regularity of connections is preserved under pullback along morphisms of smooth varieties~\cite[II, Proposition~4.6(iii)]{Deligne70}, and the regular-singular Riemann--Hilbert functor is fully faithful~\cite[II, Theorem~5.9]{Deligne70}.
  For an admissible graded-polarized integral VMHS $\mathbb{V}$ over a smooth quasi-projective base $B$: components of fixed self-intersection Hodge loci extend to finite proper analytic spaces over a smooth projective compactification and are quasi-projective~\cite[Theorem~1, Corollary~2]{BPS10}; on vertical strips, pure Hodge metrics admit Siegel reduction in finitely many rational flat bases~\cite[Definition~4.11 and \S4.5]{BKT20}, the $\mathfrak{sl}_2$-splitting is functorial and bounded~\cite[Theorems~3.11 and~5.4]{BBKT24}, and flat and algebraic definable structures on $\cV$ coincide~\cite[Proposition~4.1, Corollary~4.2]{BGST23}.
  Every closed complex-analytic $\Ranexp$-definable subset of a quasi-projective variety is algebraic (Definable Chow~\cite[Theorem~2.2]{MPT19}).
\end{enumerate}
\end{fact}

\section{Simultaneous Real Lifting and Residue-Field Reduction}\label{sec:lifting}

This section establishes the two foundational model-theoretic and analytic engines used throughout the paper.
First, we prove the boundary-compatible simultaneous real lifting lemma on regularized period-comparison charts (\Cref{lem:real-lifting}), extending simultaneous congruence lifting and realification to general period matrices via the exact off-graph identity $d\Delta = (I+\Delta)\Omega$.
Second, we recall log-only quantifier elimination for $\cR_0 \cup \{\log\}$ (\Cref{lem:log-qe}) and establish a residue-field reduction via a maximal elementary substructure $F \preceq \cR_0^*$ inside $\cO$ (\Cref{prop:residue-section,lem:fixing}), which allows us to lift arbitrary first-order witnesses in $\Rper$ without assuming continuity at box boundaries.

\subsection{Boundary-Compatible Real Lifting on Period Comparison Charts}\label{subsec:real-lifting}

We work in the nonstandard ultrapower $\R^* = \R^\N/\cU$ with infinite scale $u$, low scale $\sD$, moderate valuation ring $\cO$, and negligible maximal ideal $\fm$ fixed in \Cref{subsec:nonstd}.
Consider a fixed finite collection of regularized period-comparison charts as in \Cref{def:languages}(ii) (compact real rational boxes inside algebraic \'etale coordinates $\zeta = (\zeta_1,\dots,\zeta_\ell)$ with normal-crossing boundary $\zeta_1\cdots\zeta_s = 0$, holomorphically regularized comparison matrix $C_{\reg}(\zeta)$ and its inverse on a strictly larger complex polydisc, together with any pre-fixed finite order of restricted real partial derivatives, restricted real Kummer logarithms on $[1/4,4]$, and restricted arctangent on $[-1,1]$).

\begin{lemma}[Simultaneous Real Lifting on Period Charts with Boundary]\label{lem:real-lifting}
Consider a fixed finite tuple of actual real inputs and function values on the above charts, together with finitely many additional moderate real coordinates.
Then there exists a congruent true real chart point (in the same $\fm$-congruence class) that is a gap point for all low polynomials, on which every low polynomial that took a negligible value at the original point vanishes identically, and every real low polynomial that took a non-negligible value preserves its sign.
Moreover, charts may share variables or be coupled by low polynomial equalities, and any evaluation originally lying inside a chart's closed box remains inside that closed box.
\end{lemma}

Here each chart is treated as its closed-box analytic graph; zero-extensions outside a closed box are handled by branching into the closed-box case and the strict outside-box case (where any strict outside-box inequality with non-negligible margin is preserved by the lemma).
The lemma never asserts that a negligible strictly positive quantity remains strictly positive after lifting.

\begin{proof}
We proceed in three steps: boundary stratification, complexified comparison lifting, and matrix realification.

\paragraph{Step 1: Boundary stratification and chart locality.}
In each chart's local complex coordinates $\zeta = (\zeta_1,\dots,\zeta_\ell)$ with normal-crossing boundary $\zeta_1\cdots\zeta_s = 0$ (after restoring any box translation), let $J \subseteq \{1,\dots,s\}$ be the set of indices for which $|\zeta_j| \in \fm$.
In each chart's independent coordinate slot, replace both $\re\zeta_j$ and $\im\zeta_j$ by $0$ for every $j \in J$.
Because $C_{\reg}$, $C_{\reg}^{-1}$, and their pre-fixed finite-order partial derivatives extend holomorphically to a strictly larger polydisc with standard derivative bounds, this perturbation alters the chart inputs and outputs only by elements of $\fm$, keeping the point real in paired coordinates; any original coupling equations or box-face identities become negligible and will be restored exactly in Steps~2--3.

For every surviving boundary index $j \notin J$ ($j \le s$), we have $|\zeta_j|^{-1} \in \cO$.
By Goel's boundary regularization identity~\eqref{eq:goel-reg} (\Cref{ext:goel}(i)), on the stratum $Z_J^\circ = \{\zeta_j = 0 \text{ for } j \in J,\ \zeta_j \neq 0 \text{ for } j \notin J\}$ we have
\[
  C_{\reg}(\zeta)\big|_{\zeta_J = 0} = c_J(\zeta') \exp\biggl(-\sum_{j \notin J,\, j \le s} \frac{\log \zeta_j}{2\pi i} N_j\biggr),
\]
where the commuting nilpotent matrices $N_j$ make the matrix exponential a polynomial of fixed degree, and $c_J$ is the tangential limit comparison.
By \Cref{ext:oai}(i), $c_J$ carries an effective path-geometric presentation covering all of $Z_J^\circ$ by finitely many Zariski opens and finite \'etale covers.
For each surviving punctured coordinate $\zeta_j$ ($j \notin J$), we pick one of finitely many bounded-argument sectors with extra angular margin around the current argument; shifting branches of $\log\zeta_j$ changes it by an integer multiple of $2\pi i$ and shifts the Betti marking of $c_J$ compatibly by $\exp(k_j N_j)$.
To guard against $|\zeta_j - 1| \in \fm$ (or arguments near $1$ in the explicit real Kummer logarithm and $\arctan x = \frac{1}{2i}\log\frac{1+ix}{1-ix}$ charts), every Kummer block uses the two-chart endpoint-coincidence cover of $\G_m$ avoiding $1$ (\Cref{ext:oai}(i)).
In a conjugation-compatible Betti basis, $\overline{2\pi i} = -2\pi i$ and $N_j^{\mathrm{conj}} = -N_j$ (orientation reversal of loops under conjugation), so the signs in $-\frac{\log\zeta_j}{2\pi i} N_j$ and branch shifts match cleanly under complex conjugation.

For derivatives, tangential partial derivatives of $C_{\reg}$ follow from the algebraic connection equation, while normal partial derivatives follow from the Euler--Sylvester recursion $\zeta_j \partial_{\zeta_j} C_{\reg} + C_{\reg}\frac{N_j}{2\pi i} = A_j(\zeta) C_{\reg}$ (\Cref{ext:goel}(i)).
Along $\zeta_j = 0$, invertibility of $C_{\reg}$ forces $A_j|_{\zeta_j = 0} = C_{\reg}\frac{N_j}{2\pi i}C_{\reg}^{-1}$ to be nilpotent; differentiating $m \ge 1$ times yields a Sylvester operator $U \mapsto mU + U\frac{N_j}{2\pi i} - A_j|_{\zeta_j=0} U$, which is $mI + \text{nilpotent}$ and hence invertible via a fixed finite Neumann sum.
Similarly, applying a mixed partial derivative $\partial^\alpha$ ($\alpha_j \ge 1$) to the Euler--Sylvester equation for $\zeta_j$ yields the same invertible operator $U \mapsto \alpha_j U + U\frac{N_j}{2\pi i} - A_j|_{\zeta_J=0} U$ for $\partial^\alpha C_{\reg}|_{\zeta_J=0}$ in terms of strictly lower total normal-order derivatives.
By induction on total derivative order, $C_{\reg}$, $C_{\reg}^{-1}$, and all pre-fixed partial derivatives on $Z_J^\circ$ are fixed low rational functions of the stratum frame, its inverse, the Tate period, surviving Kummer logarithms, and algebraic coordinates, with denominator inverses in $\cO$.

To verify uniform moderateness of the local presentation as surviving $|\zeta_j|$ approach $0$, choose a moderate $R \in \cO$ bounding all $|\zeta_j|^{-1}$ ($j \notin J$).
For any standard $R \ge 1$, the set $K_R \subset Z_J^\circ(\C)$ cut out by the chart's compact sub-box (via the Nash inverse branch of the algebraic \'etale map) together with $|\zeta_j| \ge 1/R$ ($j \notin J$) is compact and semialgebraic.
Because the finite open algebraic atlas and finite \'etale covers of $Z_J^\circ$ cover $K_R$, for every standard $R$ there exists $M \ge 1$ such that every point of $K_R$ lies in some chart whose local coordinates, regular denominator inverses, de Rham transition inverses, and nonzero \'etale Jacobian minor inverses are all bounded by $M$.
The relation ``$M$ suffices on $K_R$'' is first-order semialgebraic in $(R,M)$; by real closed field quantifier elimination (Puiseux growth of semialgebraic functions), one may take $M \le C R^k$ for fixed $C,k$.
Transferring to $\R^*$ gives $M \in \cO$, with constant Betti transition matrices on each of the finitely many connected semialgebraic pieces of the sector overlap.
Choosing a local ball of moderate inverse radius $\rho_0^{-1} \in \cO$ small relative to all three of (i) a fixed fraction of $\min_{j \notin J} |\zeta_j|$, (ii) the polydisc extension margins $R_i - r'_i$, and (iii) a moderate inverse bound in $M$ (matching the fixed polynomial Lipschitz bounds of the chart denominators), all chart denominators, de Rham transitions, the unregularized comparison $c_J$, its inverse $c_J^{-1}$, and (via the algebraic connection) its first and second derivatives remain uniformly moderate throughout the ball.

\paragraph{Step 2: Complexified pairing and joint gap representative.}
Form the finite direct sum of all active stratum systems, Kummer systems, Tate components, and their complex conjugate systems over the product base (pairing any finite \'etale lift $\tilde p'$ on $\tilde W_\alpha$ with its conjugate lift $\overline{\tilde p'}$ on $\overline{\tilde W_\alpha}$).
Retain the algebraic base coordinates, chart denominator inverses, frames, and inverse frames, and adjoin the extra moderate real parameters, function outputs, and input variables as free coordinates coupled by the low rational graph equations from Step~1 (cleared of denominators).
Apply the constant invertible linear change of variables
\begin{equation}\label{eq:realification-basis}
  (a,b) \longmapsto \Bigl(\frac{a+b}{2},\, \frac{a-b}{2i}\Bigr)
\end{equation}
to every conjugate pair of coordinates and matrix entries.
On block-diagonal matrices $\diag(M, M')$, \eqref{eq:realification-basis} is conjugation $U^{-1}\diag(M,M')U$ by the constant invertible matrix $U = \frac{1}{\sqrt{2}}\begin{psmallmatrix}I & iI\\ I & -iI\end{psmallmatrix}$, hence preserves matrix multiplication, inversion, the identity, and differentiation, while converting the anti-holomorphic swap $\tau(a,b) = (\bar b, \bar a)$ into coordinatewise complex conjugation.
In these realified coordinates, the initial point $p$ is real, all entries and inverses are moderate, and $p$ lies on the complexified comparison graph.

By \Cref{ext:oai}(iii)(a), there exists a complex on-graph gap point $q \equiv p$.
Since low polynomials have moderate Lipschitz constants on moderate boxes (\Cref{subsec:nonstd}), every low polynomial that took a negligible value at $p$ (including the cleared-denominator output equations and any box-face equalities that held up to $\fm$) takes a negligible value at $q$, and therefore vanishes identically at $q$ by the gap property.

\paragraph{Step 3: Matrix realification via $d\Delta = (I+\Delta)\Omega$.}
Let $Y$ be the exact low locus of $q$ in the complexified ambient smooth algebraic space (base, frames, and free coordinates).
Because $p$ is real and $q \equiv p$, we have $\bar q \equiv \bar p = p \equiv q$.
For any low polynomial $f$ vanishing at $q$, its coefficient-conjugate $f^\sigma$ is again a low polynomial satisfying $f^\sigma(q) \equiv f^\sigma(\bar q) = \overline{f(q)} = 0$, hence $f^\sigma(q) = 0$ by the gap property.
Thus $Y$ is invariant under coordinatewise complex conjugation.
By \Cref{ext:oai}(ii), $Y$ is smooth at $q$, and taking real and imaginary linear combinations $(f + f^\sigma)/2$ and $(f - f^\sigma)/(2i)$ of low generators yields $c_Y := \codim Y$ \emph{real} low polynomials $P = (P_1,\dots,P_{c_Y})$ vanishing on $Y$ whose Jacobian $dP(q)$ has full rank $c_Y$, with a nonzero $c_Y \times c_Y$ minor whose inverse lies in $\cO$.

On the smooth algebraic ambient space, fix local real algebraic implicit coordinates $\xi$ near $p$ (solving dependent ambient variety equations via a real nonzero Jacobian minor with moderate inverse, keeping the independent variables $\xi$ and using Schwarz reflection on a conjugation-symmetric ball $B(\xi(p), \rho_0/2)$ of moderate inverse radius around the real point $\xi(p)$).
Write $c(x)$ for the paired realified comparison matrix, $\sigma$ for the paired realified frame, and define the comparison residual and algebraic connection form
\[
  \Delta := c(x)^{-1}\sigma - I, \qquad
  \Omega := \sigma^{-1}\bigl(d\sigma - A(x)\sigma\bigr), \qquad \text{where } dc = A(x)c.
\]
Differentiating $c^{-1}c = I$ yields $d(c^{-1}) = -c^{-1}A(x)$, whence the exact off-graph identity
\begin{equation}\label{eq:dDelta-identity}
  d\Delta = d(c^{-1}\sigma) = c^{-1}(d\sigma - A\sigma) = (c^{-1}\sigma)\,\sigma^{-1}(d\sigma - A\sigma) = (I+\Delta)\Omega.
\end{equation}
Because $I+\Delta = c^{-1}\sigma$ is invertible everywhere on the ambient neighborhood (not merely on the comparison graph), we have $\rank(d\Delta|_{TY}) = \rank(\Omega|_{TY})$ throughout the neighborhood, with $d\Delta(q) = \Omega(q)$ at $q$ (where $\Delta(q) = 0$).
Furthermore, $\Delta$ extends holomorphically in the implicit coordinates $\xi$ to the conjugation-symmetric ball $B(\xi(p), \rho_0/2)$ with $\Delta(\bar \xi) = \overline{\Delta(\xi)}$ and uniformly moderate first and second derivatives, and the differential of the extension at $q$ is a low rational expression in the ambient coordinates.

Put $r := \rank(\Omega|_{T_q Y})$.
Using the chosen $c_Y \times c_Y$ pivot minor of $dP$ to parametrize $TY$, every $(r+1)\times(r+1)$ minor of $\Omega|_{TY}$ clears denominators to a low polynomial vanishing at $q$, hence vanishing identically on $Y$, while a chosen $r \times r$ minor is nonzero at $q$ with moderate inverse and hence stays nonzero on a congruence neighborhood of $q$ in $Y$.
Thus $\rank(d\Delta|_{TY}) = r$ is constant near $q$ on $Y$.
Select $r$ scalar rows $\Delta_I$ of the realified matrix $\Delta$ whose differentials are linearly independent on $T_q Y$, and form the combined real-analytic map $\mathcal{J} := (P, \Delta_I)$ of $c_Y + r$ equations.
By construction, $d\mathcal{J}(q)$ has full rank $c_Y + r$ with a nonsingular $(c_Y + r)\times(c_Y + r)$ column minor whose inverse is moderate.
Partition the independent ambient coordinates $\xi = (z, w)$ into $c_Y + r$ pivot coordinates $z$ and the remaining free coordinates $w$, with $\xi(q) = (z_0, w_0)$ and $\xi(p) = (z_p, w_p)$ real.

Pick a moderate $B \ge 2$ bounding $\rho_0^{-1}$, $\|(\mathcal{J}_z(z_0,w_0))^{-1}\|$, and the first and second derivatives of $\mathcal{J}$ on $B(\xi(p), \rho_0/2)$ (absorbing fixed dimensional constants).
Set $b := (16B^3)^{-1}$ and $\delta_{\mathrm{free}} := b/(16B^2)$.
For any $w \in \overline{B}(w_0, \delta_{\mathrm{free}})$, the frozen-derivative Newton operator
\[
  T_w(z) := z - \mathcal{J}_z(z_0, w_0)^{-1} \mathcal{J}(z, w)
\]
satisfies $\|dT_w(z)\| \le B \cdot B(b + \delta_{\mathrm{free}}) \le \frac{1}{8B} < \frac{1}{2}$ on $\overline{B}(z_0, b)$ and $\|T_w(z_0) - z_0\| \le B^2\delta_{\mathrm{free}} = \frac{b}{16} < \frac{b}{8}$, so $T_w$ contracts $\overline{B}(z_0, b)$ into itself and yields a unique holomorphic implicit graph $z = \psi(w)$ on $B(w_0, \delta_{\mathrm{free}})$ with $\psi(w_0) = z_0$ and $\|\psi(w) - z_0\| \le 2B^2\|w - w_0\|$.

On a sufficiently small neighborhood of $w_0$, the graph $\xi = (\psi(w), w)$ lies inside $Y$ (since $P = 0$ cuts out $Y$ smoothly near $q$).
On $Y$ near $q$, $\rank(d\Delta|_{TY}) = r = \rank(d\Delta_I|_{TY})$, so every row of $d\Delta|_{TY}$ is a linear combination of the rows of $d\Delta_I|_{TY}$; since $\Delta_I \equiv 0$ along the graph, $d\Delta \equiv 0$ along the graph near $w_0$, forcing $\Delta \equiv 0$ near $w_0$ (as $\Delta(q) = 0$).
By the internal holomorphic identity theorem on the connected ball $B(w_0, \delta_{\mathrm{free}})$, both $\Delta \equiv 0$ and every polynomial vanishing on $Y$ vanish identically on the entire implicit graph $\{(\psi(w), w) : w \in B(w_0, \delta_{\mathrm{free}})\}$.

Now set $w := w_p$ (real, with $\|w_p - w_0\| \in \fm < \delta_{\mathrm{free}}$) and let $q_\R$ be the corresponding point $\xi(q_\R) = (\psi(w_p), w_p)$ (if there are no free coordinates, $q_\R = q$).
Then $\xi(q_\R) \equiv \xi(q) \equiv \xi(p)$, so $\xi(q_\R)$ and $\overline{\xi(q_\R)}$ both lie in the real-centered ball $B(\xi(p), \rho_0/2)$, with $\|\overline{\psi(w_p)} - z_0\| \le \|\psi(w_p) - z_0\| + \|\overline{z_0} - z_0\| \in \fm < b$.
Because $\mathcal{J}$ satisfies Schwarz reflection $\mathcal{J}(\bar \xi) = \overline{\mathcal{J}(\xi)}$ on $B(\xi(p), \rho_0/2)$ and $w_p$ is real, $\mathcal{J}(\overline{\psi(w_p)}, w_p) = \overline{\mathcal{J}(\psi(w_p), w_p)} = 0$.
Uniqueness in $\overline{B}(z_0, b)$ forces $\overline{\psi(w_p)} = \psi(w_p)$, hence $q_\R$ is real (its dependent ambient coordinates are likewise real by uniqueness of the real implicit algebraic branch near $p$).

Finally, $q_\R$ retains the full gap property: if a low polynomial $f$ satisfies $f(q_\R) \in \fm$, then $f(q) \equiv f(q_\R) \in \fm$, so $f(q) = 0$ by the gap at $q$, hence $f$ vanishes on $Y$ and therefore $f(q_\R) = 0$; conversely, if $f(q_\R) \neq 0$, then $f(q_\R) \in \cO \setminus \fm = \cO^\times$, and every non-negligible real test preserves its sign by congruence.
Evaluating the low rational output expressions from Step~1 on the locked stratum $Z_J^\circ$ recovers true real chart values and derivatives; surviving boundary coordinates stay nonzero, zeroed ones remain zero, and closed-box inequalities are preserved (snapping to the face if the distance to a face was negligible, and staying on the same side otherwise).
\end{proof}

\begin{remark}[Fixing algebraic constants and bounded-power logarithms]\label{rem:fix-constants}
Two immediate consequences of \Cref{lem:real-lifting} will be used repeatedly:
\begin{enumerate}
  \item \textbf{Fixing low algebraic numbers:} If a finite tuple of real algebraic numbers has defining nonzero integer polynomials of degree and coefficient bit-length in $\sD$ (so Cauchy's root bound places them in $\cO$), replacing each polynomial by its squarefree part keeps degree and coefficient bit-length in $\sD$ (by Mignotte's bound) and ensures distinct roots are separated by at least $\exp(-a)$ for some $a \in \sD$ (by the discriminant bound). Hence any congruent lifted point satisfying the same defining equations must fix those algebraic coordinates \emph{identically}.
  \item \textbf{Fixing $b = (\exp t)^M$ with $M \in \Z^*_{\ge 1} \cap \sD$:} If $t \in [-1,1]$ satisfies $(\exp t)^M = b$ where $b > 0$ is already fixed by constraints preserved under lifting, then introducing a single real Kummer variable $v \in [1/4,4]$ (noting $[e^{-1},e] \subset (1/4,4)$) with the chart relation $\log v = t$ and the low polynomial equation $v^M = b$ uniquely fixes both $v$ and $t$ by strict monotonicity of $v \mapsto v^M$ on $(0,\infty)$, using only one Kummer chart slot independent of $M$.
\end{enumerate}
\end{remark}

\subsection{Log-Only Elimination and Residue-Field Reduction}\label{subsec:residue}

Let $\cR_0$ be the restricted chart structure from \Cref{def:languages}(iii) (real ordered field expanded by the fixed finite list of regularized period charts, restricted real Kummer $\log$ on $[1/4,4]$, restricted $\arctan$ on $[-1,1]$, and all orders of their restricted partial derivatives, extended by $0$ outside their compact boxes).
Note that restricted exponentiation $e_0$ on $(-1,1)$ (and $e_c$ on $[-1,1]$) is $\emptyset$-definable in $\cR_0$ as the inverse of restricted Kummer $\log$ on $[1/4,4]$ (since $\log 4 > 1$).
Let $L_0^*$ be the definitional expansion of $\cR_0$ obtained by adjoining a function symbol for every parameter-free $\cR_0$-definable total function (with global $\log(x)$ set to $0$ for $x \le 0$).

\begin{lemma}[Log-Only Quantifier Elimination; cf.\ {\cite[(3.9), (4.9)--(4.10)]{DMM94}}]\label{lem:log-qe}
Every first-order formula in the expansion $\cR_0 \cup \{\exp\}$ is equivalent to a quantifier-free formula in $L_0^* \cup \{\log\}$, and the graph of each function symbol of $L_0^*$ appearing in that formula is equivalent in $\mathrm{Th}(\cR_0)$ to a single existential formula in $\cR_0$ (hence invoking only finitely many partial derivative orders).
\end{lemma}

\begin{proof}
Since $\cR_0$ is a reduct of $\Ran$ closed under all partial derivatives on compact boxes, $\cR_0$ is o-minimal~\cite[Corollary~5.13]{DMM94} and model complete~\cite[Theorem~16.2]{Miller10} (\Cref{ext:standard}(i)), so every parameter-free $\cR_0$-definable function graph is equivalent to a single existential $\cR_0$-formula.
To verify that global $\exp$ can be eliminated in favor of $\log$ over the reduct $\cR_0$ (rather than full $\Ran$), let $M, N \models \mathrm{Th}(\cR_0 \cup \{\exp\})$, let $F \subseteq M$ and $F' \subseteq N$ be $\log$-closed $L_0^*$-substructures, and let $\sigma : F \xrightarrow{\sim} F'$ be an $L_0^*$-isomorphism preserving $\log$.
Because $\cR_0$ is an o-minimal expansion of $(\R,<,+,-,\cdot)$, it admits parameter-free definable choice (selecting $0$ if present, otherwise picking a sign, taking an infimum, and selecting a midpoint or $\inf + 1$), so by Tarski--Vaught, $F \preceq M|_{\cR_0}$, $F' \preceq N|_{\cR_0}$, and $\sigma$ is $\cR_0$-partial elementary.

Take $x \in F$ with $y = \exp(x) \notin F$ and put $y' = \exp(\sigma x)$.
For every $c \in F_{>0}$, $y < c \iff x < \log c \iff \sigma x < \log(\sigma c) \iff y' < \sigma c$, so $y$ and $y'$ realize matching cuts over $F$ and $F'$, hence $y' \notin F'$ and $\sigma$ extends to an $L_0^*$-isomorphism $E := \dcl_{\cR_0}(F,y) \xrightarrow{\sim} \dcl_{\cR_0}(F',y') =: E'$ sending $y \mapsto y'$.
Let $v_{\mathrm{nat}}$ be the natural archimedean valuation ($v_{\mathrm{nat}}(a) = v_{\mathrm{nat}}(b)$ iff $a/b$ is bounded above and below by standard positive integers).
If $v_{\mathrm{nat}}(y) = v_{\mathrm{nat}}(c)$ for some $c \in F_{>0}$, then $|x - \log c| < k$ for a standard integer $k \ge 1$, whence $y = c\,e_0((x-\log c)/k)^k \in F$, contradiction.
Thus $v_{\mathrm{nat}}(y) \notin v_{\mathrm{nat}}(F^\times)$; since $v_{\mathrm{nat}}(F^\times)$ is divisible, $v_{\mathrm{nat}}(F(y)^\times) = v_{\mathrm{nat}}(F^\times) \oplus \Z v_{\mathrm{nat}}(y)$.
Because $\cR_0 \subset \Ran$ is polynomially bounded with field of exponents $\Q$ and the natural valuation ring $V_{\mathrm{nat}}$ is $\cR_0$-convex, the o-minimal valuation rank inequality (Wilkie's inequality~\cite[\S5]{vdDL95}, cf.~\cite[(3.9)]{DMM94}) applied to the rank-$1$ extension $E/F = \dcl_{\cR_0}(F,y)/F$ gives $\dim_\Q\bigl(v_{\mathrm{nat}}(E^\times)/v_{\mathrm{nat}}(F^\times)\bigr) \le 1$, and therefore $v_{\mathrm{nat}}(E^\times) = v_{\mathrm{nat}}(F^\times) \oplus \Q v_{\mathrm{nat}}(y)$.
Hence every $w \in E_{>0}$ writes as $w = c\,y^q\,u$ with $c \in F_{>0}$, $q \in \Q$, and $1/k < u < k$ for some standard integer $k > 1$.
Here $\log u$ is the unique $t$ with $|t| < k$ and $e_0(t/k)^k = u$, which is $\cR_0$-definable and preserved by $\sigma$, so $\log w = \log c + q x + \log u \in E$ and $\sigma(\log w) = \log(\sigma w)$.
Iterating this adjunction over all elements in $\omega$ rounds produces $(\exp,\log)$-closed elementary substructures with an isomorphism extending $\sigma$.

Finally, the quantifier-elimination proof for $(\exp,\log)$-closed substructures in~\cite[(4.5)--(4.10)]{DMM94} carries over verbatim to $L_0^* \cup \{\exp,\log\}$ (as noted in~\cite[(4.10)]{DMM94}): given an $(\exp,\log)$-closed isomorphism $\sigma : F \xrightarrow{\sim} F'$ into a $|M|^+$-saturated $N$ and $a \in M \setminus F$, if $v_{\mathrm{nat}}(\dcl_{\cR_0}(F,a)^\times) = v_{\mathrm{nat}}(F^\times)$ then $\dcl_{\cR_0}(F,a)$ is already $\log$-closed (using $e_0(t/k)^k = u$); otherwise one replaces $a$ by a positive $b_0 \in \dcl_{\cR_0}(F,a)$ with $v_{\mathrm{nat}}(b_0) \notin v_{\mathrm{nat}}(F^\times)$ (so $\dcl_{\cR_0}(F,b_0) = \dcl_{\cR_0}(F,a)$ by exchange) and iterates $b_{n+1} \in \dcl_{\cR_0}(F, |\log b_n|)$, either reaching a $\log$-closed rank-$1$ extension after finitely many steps (and climbing back via $\exp$) or forming a $\log$-closed union $\bigcup_{n \ge 0}\dcl_{\cR_0}(F,b_0,\dots,b_n)$ with $\Q$-independent valuations via~\cite[\S5]{vdDL95}, followed by $\omega$-round $\exp$-closure.
Hence $\sigma$ already preserves all $\cR_0 \cup \{\exp\}$-formulas, and compactness yields the desired finite quantifier-free equivalence.
\end{proof}

We now construct an elementary substructure $F \preceq \cR_0^*$ inside $\cO$ that maps isomorphically onto the residue field $\cO/\fm$, giving a completely self-contained proof that handles arbitrary immediate extensions of the reduct $\cR_0$.

\begin{proposition}[Residue-Field Section inside $\cO$]\label{prop:residue-section}
Inside the ultrapower $\cR_0^*$, there exists a maximal elementary substructure $F \preceq \cR_0^*$ contained in $\cO$ and containing $\R$.
The restriction of the residue projection $\cO \to \cO/\fm$ to $F$ is an ordered field isomorphism $F \xrightarrow{\sim} \cO/\fm$.
In particular, every $x \in \cO$ admits a unique congruent representative $x^\circ \in F$.
\end{proposition}

\begin{proof}
Because $\R \preceq \cR_0^*$ and $\R \subseteq \cO$, Zorn's lemma together with Tarski's elementary chain theorem yields a maximal elementary substructure $F \preceq \cR_0^*$ with $\R \subseteq F \subseteq \cO$.
Since $F$ is a field contained in $\cO$, we have $F \cap \fm = \{0\}$, so $F \to \cO/\fm$ is an injective ordered field homomorphism.

To prove surjectivity, suppose for contradiction that there exists $y \in \cO$ whose residue class does not lie in the image of $F$, so that $y - b \in \cO^\times$ for every $b \in F$.
We claim that $E := \dcl_{\cR_0}(F, y)$ is contained in $\cO$.
(This also follows from~\cite[Proposition~2.15]{vdDL95} since $\cO$ is $T_0$-convex; we give a direct self-contained proof.)
Take any $z \in E$, and write $z = g(y)$ for an $F$-definable unary function $g$ in $\cR_0^*$.
By o-minimality of $F \preceq \cR_0^*$, there exist finitely many points $c_1 < \cdots < c_k$ in $F$ partitioning $F$ into points and open intervals $(c_i, c_{i+1})$ ($c_0 := -\infty$, $c_{k+1} := +\infty$) on each of which $g$ is continuous and either constant, strictly increasing, or strictly decreasing.
Since $y \notin F$, $y$ lies in one such open interval $(a_1, a_2)$ with $a_1, a_2 \in F \cup \{\pm\infty\}$.
If $g$ is constant on $(a_1, a_2)$, picking any $c \in F \cap (a_1, a_2)$ gives $g(y) = g(c) \in F \subseteq \cO$.

Assume now that $g$ is strictly increasing on $(a_1, a_2)$ (if strictly decreasing, replace $g$ by $-g$).
We first bound $g(y)$ from above by an element of $\cO$:
\begin{itemize}
  \item If $a_2 = +\infty$: because $\cR_0$ is a reduct of $\Ran$, it is polynomially bounded~\cite{Miller94}, hence uniformly polynomially bounded in definable families. Thus there exists a standard integer $n \ge 1$ such that $\cR_0^* \models \exists M > 0\,\forall t > M\,(|g(t)| \le t^n)$. Since $g$ is $F$-definable and $F \preceq \cR_0^*$, there exists $M \in F_{>0}$ with this property. If $y \le M$, then $a_1 < y \le M$ places $M \in (a_1, +\infty) \cap F$, so $g(y) \le g(M) \in F \subseteq \cO$; if $y > M$, then $g(y) \le y^n \in \cO$ (as $y \in \cO$ and $n$ is standard).
  \item If $a_2 \in F$: apply uniform polynomial boundedness in $F \preceq \cR_0^*$ to the $F$-definable function $h(s) := g(a_2 - 1/s)$ for $s > 0$ with $a_2 - 1/s > a_1$. There exist a standard integer $n \ge 1$ and $M \in F_{>0}$ (with $a_2 - 1/M > a_1$) such that $|h(s)| \le s^n$ for all $s > M$. Put $s_0 := (a_2 - y)^{-1} > 0$. Since $a_2 - y \in \cO^\times$, we have $s_0 \in \cO$. If $s_0 \le M$, then $y \le a_2 - 1/M \in (a_1, a_2) \cap F$, so $g(y) \le g(a_2 - 1/M) \in F \subseteq \cO$; if $s_0 > M$, then $g(y) = h(s_0) \le s_0^n \in \cO$.
\end{itemize}
Applying the exact same upper-bound argument to the strictly increasing $F$-definable function $\tilde g(t) := -g(-t)$ on $(-a_2, -a_1)$ at $-y \in \cO$ (which likewise satisfies $-y - b \in \cO^\times$ for all $b \in F$) bounds $g(y)$ from below by an element of $\cO$.
By convexity of $\cO$, we conclude $g(y) \in \cO$, proving $E \subseteq \cO$.
Because $\cR_0$ has definable choice, $E \preceq \cR_0^*$ strictly extends $F$ inside $\cO$, contradicting maximality.
\end{proof}

We now formalize which moderate tuples can be pinned down during simultaneous real lifting.
A \emph{low constraint system} consists of a fixed number of chart evaluations (with closed-box constraints stated explicitly), additional moderate real variables, low real polynomial equalities, and strict low real polynomial inequalities whose values are non-negligible.
A moderate tuple $a \in \cO^m$ is called \emph{fixable} if there exists a true real chart witness satisfying a low constraint system such that every congruent true real chart witness satisfying the same low constraint system (including its closed-box constraints) has the exact same coordinates $a$ (auxiliary variables need not be unique).
By \Cref{rem:fix-constants}(i), every tuple of low real algebraic numbers (with defining degrees and coefficient bit-lengths in $\sD$) is fixable.

\begin{lemma}[Residue Transfer and Fixing of Definable Outputs]\label{lem:fixing}
Let $a \in \cO^m$ be a fixable tuple, and let $a^\circ \in F^m$ be its unique congruent representative in $F$ from \Cref{prop:residue-section}.
\begin{enumerate}
  \item For every fixed parameter-free first-order formula $\theta(x)$ in $\cR_0$, we have $\cR_0^* \models \theta(a)$ if and only if $F \models \theta(a^\circ)$.
  \item For every fixed parameter-free $\cR_0$-definable total function $f : \R^m \to \R$, the value $b := f(a)$ lies in $\cO$, satisfies $b^\circ = f(a^\circ)$, and the extended tuple $(a, b)$ is again fixable; moreover, if $b \neq 0$, then $b \in \cO^\times$.
  \item If $a_1 \in \cO$ is a coordinate of a fixable tuple $a$, then $\log(a_1) \in \cO$ (with $\log(a_1) = 0$ for $a_1 \le 0$), and $(a, \log(a_1))$ is again fixable; moreover, if $a_1 > 0$, then $|\log(a_1)| \in \sD$, and if $\log(a_1) \neq 0$, then $\log(a_1) \in \cO^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), suppose $F \models \theta(a^\circ)$.
By model completeness of $\cR_0$ (\Cref{ext:standard}(i)), $\theta(x)$ is equivalent in $\mathrm{Th}(\cR_0)$ to an existential formula $\exists w\,\psi(x, w)$ invoking only finitely many chart functions and partial derivative orders.
Choose a witness $w_0 \in F^k$ with $F \models \psi(a^\circ, w_0)$.
Flatten all function calls in $\psi$, splitting each chart evaluation into either its closed-box branch (explicitly imposing the closed-box inequalities and the true analytic graph relation) or its outside-box branch (explicitly imposing a strict outside-box inequality and setting the output to $0$), and select the single conjunctive branch realized by $(a^\circ, w_0)$ in $F$.
Because $F \preceq \cR_0^*$ is a field contained in $\cO$, every chart evaluation and polynomial atomic value at $(a^\circ, w_0)$ belongs to $F$, hence is either $0$ or a unit in $\cO^\times$.
In particular, every strict inequality---including every strict outside-box comparison---has non-negligible margin.

Combine this $F$-witness $(a^\circ, w_0)$ with the existing low-constraint witness fixing $a$, adjoining the equality $x_{\mathrm{new}} = x_{\mathrm{old}}$ (whose residual $a^\circ - a$ lies in $\fm$).
Applying \Cref{lem:real-lifting} produces a congruent true real chart witness on which $x_{\mathrm{new}} = x_{\mathrm{old}}$ holds identically, all equalities and closed-box conditions hold identically, and all strict inequalities (including outside-box strict comparisons) preserve their signs.
By the fixing property of the old witness, $x_{\mathrm{old}} = a$, so $x_{\mathrm{new}} = a$, establishing $\cR_0^* \models \theta(a)$.
Applying the same argument to $\neg\theta$ gives the converse.

For (ii), let $b' := f(a^\circ) \in F \subseteq \cO$.
Applying the exact same lifting construction to an existential $\cR_0$-formula defining $\operatorname{graph}(f)$ at $(a^\circ, b') \in F^{m+1}$ yields a congruent real chart witness $(a, b_{\mathrm{lift}}, w_{\mathrm{lift}})$ for $\operatorname{graph}(f)$ with $b_{\mathrm{lift}} \equiv b'$.
Functionality of $f$ forces $b_{\mathrm{lift}} = f(a) = b$, so $b \equiv b' \in F$, giving $b \in \cO$ and $b^\circ = b' = f(a^\circ)$.
Merging the lifted existential witness for $\operatorname{graph}(f)$ with the old fixing constraints for $a$ fixes $(a, b)$ (any congruent witness fixes $a$ by the old constraints, hence fixes $b = f(a)$ by functionality).
Finally, if $b \neq 0$, then $\cR_0^* \models (f(a) \neq 0)$ gives $F \models (f(a^\circ) \neq 0)$ by (i), so $b^\circ = f(a^\circ) \in F^\times \subseteq \cO^\times$, whence $b \in \cO^\times$.

For (iii), if $a_1 \le 0$ then $\log(a_1) = 0$ is trivially fixed by $y = 0$.
If $a_1 > 0$, applying (ii) to the coordinate projection $a \mapsto a_1$ shows $a_1 \in \cO^\times$, so $|\log(a_1)| \in \sD$.
Pick an internal positive integer $M \in \Z^*_{\ge 1} \cap \sD$ with $M \ge \max(1, |\log(a_1)|)$ (in fact any pre-specified $M \in \Z^*_{\ge 1} \cap \sD$ with $M \ge |\log(a_1)|$ works), set $t := \log(a_1)/M \in [-1,1]$ and $v := \exp(t) \in [e^{-1}, e] \subset (1/4,4)$, and apply \Cref{rem:fix-constants}(ii) ($\log v = t$, $v^M = a_1$, and $y = Mt$) to fix $(a, \log(a_1))$.
Applying (ii) to the coordinate projection $(a, \log(a_1)) \mapsto \log(a_1)$ shows that if $\log(a_1) \neq 0$, then $\log(a_1) \in \cO^\times$.
\end{proof}

\section{Short Rational Hodge Tables, Homology Stability, and Wilkie Counting}\label{sec:hodge-homology}

In this section we assemble the geometric core that proves Wilkie's conjecture for $\Rint$ and $\Rper$ (the counting half of \Cref{thm:wilkie}) together with \Cref{cor:bianconi} resolving Bianconi's Problem~7 on standard fundamental domains.
Following our top-down strategy, we establish four modular components:
\begin{enumerate}
  \item a fixed comparison normal form with a built-in full-axis Kummer $4$-cover, together with semialgebraicity of rational Hodge-tensor carriers (\Cref{lem:hodge-semialg}) and short-table transverse witnesses (\Cref{lem:short-table});
  \item a relative $\F_2$-homology stability criterion turning transverse witnesses on semialgebraic members of a fixed o-minimal family into a uniformly bounded exceptional set (\Cref{lem:homology-criterion});
  \item an o-minimal sample-transfer principle lifting bounded-height counting from algebraic parameters to arbitrary real parameters (\Cref{lem:sample-cell,prop:param-transfer});
  \item the assembly of the Wilkie bound for $\Rint$ and $\Rper$, followed by the proof of \Cref{cor:bianconi}.
\end{enumerate}

\subsection{Short Rational Hodge Tables and Transverse Witnesses}\label{subsec:hodge-tables}

Let $B$ be a smooth quasi-projective $\Qbar$-variety carrying a fixed finite direct sum of effective path-geometric systems (including Tate components) as in \Cref{ext:oai}(iii).
On a fixed simply connected semialgebraic open patch $O \subset B(\C)$, fix a Betti marking and an algebraic de Rham frame, and suppose the Betti-to-de Rham comparison matrix $c(b)$ is $\Ranexp$-definable on $O$ (all regularized boundary sectors with extension margins satisfy this condition).
Fix the finite list of rational tensor constructions (direct sums, tensor products, duals, and Tate twists) from \Cref{ext:oai}(iii) (\cite[Lemma~6.1]{OAI26}).
For any list $v = (v_j)$ of real (or rational) Betti vectors in these tensor spaces---with $\sigma_j, c_j(b), F^0_j(b)$ denoting the induced actions and Hodge filtrations on the $j$-th tensor space, including Tate slots---define the marked Hodge-equality locus
\begin{equation}\label{eq:Tv-def}
  \cT_v := \bigl\{(b,\sigma) : b \in O,\ \sigma \text{ invertible frame},\ v_j \in W_0,\ c_j(b)v_j \in F^0_j(b),\ \sigma_j v_j = c_j(b)v_j \text{ for all } j\bigr\}.
\end{equation}
Here $W_0$ is fixed in the flat marking and $F^0_j(b)$ is an algebraic subbundle.
Varying $v$ over real vectors yields a single fixed locally closed $\Ranexp$-definable family.
Denoting by $M_v$ the pointwise stabilizer of the tensor list $v$, every $(b,\sigma) \in \cT_v$ satisfies
\begin{equation}\label{eq:psi-in-Mv}
  \Psi(b,\sigma) := c(b)^{-1}\sigma \in M_v(\C).
\end{equation}

\begin{lemma}[Semialgebraicity for Rational Hodge Tables]\label{lem:hodge-semialg}
For every rational tensor list $v$, the marked locus $\cT_v$ in~\eqref{eq:Tv-def} is a semialgebraic set (allowing real coefficients, with no uniformity claimed here).
\end{lemma}

\begin{proof}
Clear denominators in each rational vector $v_j$ separately so that each $v_j$ lies in the corresponding integral lattice.
Each tensor construction (built via direct sums, tensor products, duals, and Tate twists) remains an admissible graded-polarized integral variation of mixed Hodge structure with regular singular algebraic connection (taking the saturated weight filtration $W_i V_\Q \cap V_\Z$ and clearing denominators in the graded polarizations).
For a single integral vector $v$ in such a variation $\mathbb{V}$ over $B$ (the case $v = 0$ being trivial), the condition $v \in W_0$ and $c(b)v \in F^0(b)$ states precisely that $v$ is an integral Hodge class; since $W_{-1}V_\R \cap F^0 V_\C = \{0\}$, any nonzero such $v$ has $[v]_0 \neq 0$ and constant positive self-intersection $K := Q_0([v]_0, [v]_0) > 0$ (monodromy-invariant on each connected component).

By Brosnan--Pearlstein--Schnell~\cite[Theorem~1 and Corollary~2]{BPS10} (\Cref{ext:standard}(iv)), every irreducible component $Z$ of the fixed-$K$ total space of integral Hodge classes extends to a finite proper analytic space $\bar f : \bar Z \to \bar B^{\an}$ over a smooth projective compactification $\bar B \supset B$.
Applying projective GAGA to the coherent $\cO_{\bar B}$-algebra $\bar f_* \cO_{\bar Z}$ and taking the relative spectrum restricted to $B$ shows that $Z$ is a quasi-projective algebraic variety with finite algebraic projection $f : Z \to B$.
The tautological horizontal Betti section over the smooth algebraic locus $Z^{\sm}$ pulls back to a flat section of a regular-singular algebraic connection (\cite[II, Proposition~4.6(iii)]{Deligne70}); by full faithfulness of Deligne's regular-singular Riemann--Hilbert correspondence (\cite[II, Theorem~5.9]{Deligne70}), the morphism from the trivial line bundle corresponding to this horizontal section is algebraic.
Stratifying $Z \setminus Z^{\sm}$ into finitely many smooth algebraic pieces and repeating this argument shows that the graph of the de Rham vector $z \mapsto c(f(z))v(z)$ on $Z$ is algebraically constructible.

It remains to verify that the single marked sheet $X_v := \{b \in O : c(b)v \in F^0(b)\}$ meets only finitely many global irreducible components $Z$.
Because $c(b)$ is $\Ranexp$-definable on $O$, $X_v$ is a closed $\Ranexp$-definable complex-analytic subset of $O$.
Covering $O$ by finitely many affine Zariski open coordinate charts of $B$, for each dimension $k$ the $k$-dimensional smooth locus $X_{v,k}^{\sm}$ consists precisely of those points where $X_v$ is locally a single-valued $C^1$ graph over some $k$ holomorphic coordinates whose real tangent space is $\C$-linear everywhere (by the Cauchy--Riemann equations, any such $C^1$ graph is holomorphic, whereas singular points such as cusps or crossings fail to be single-valued $C^1$ graphs).
Hence $X_v^{\sm}$ is $\Ranexp$-definable and, by o-minimality, has finitely many connected components.
Viewing $X_v$ inside the \'etale space of the local system $W_0\mathbb{V}_\Z$, it is a clopen sheet over $O$, so smooth points of $X_v$ are smooth points of the total Hodge locus, where the containing global irreducible component $Z$ is locally unique and hence constant on each connected component of $X_v^{\sm}$.
Thus finitely many global components $Z_1,\dots,Z_t$ cover the dense smooth locus $X_v^{\sm}$ and hence all of $X_v$.

For each $Z_i$, the preimage $f_i^{-1}(O)$ is semialgebraic and has finitely many connected components, on each of which the flat Betti marking is locally constant and therefore constant.
Selecting the components carrying the fixed vector $v$, intersecting with the constructible de Rham vector graph, and projecting gives the semialgebraic graph of $b \mapsto c(b)v$ on $X_v$.
Intersecting over the finitely many vectors $v_j$ and imposing the algebraic equations $\sigma_j v_j = c_j(b) v_j$ shows that $\cT_v$ is semialgebraic.
\end{proof}

We now bring any fixed parameter-free formula $\varphi(a,x)$ in $\Rper$ (with fibers $S_a = \{x \in \R^n : \varphi(a,x)\}$) into a fixed finite-branch comparison normal form.
By \Cref{lem:log-qe}, $\varphi(a,x)$ reduces to a quantifier-free formula in $L_0^* \cup \{\log\}$ whose $L_0^*$-function graphs are fixed existential $\cR_0$-formulas.
Flatten all function calls, split closed-box and outside-box branches, and put the formula into finite disjunctive normal form.
For every positive global logarithm call $t = \log w$ ($w > 0$), rather than using height-dependent power equations $v^M = w$, we include a fixed full-axis positive real Kummer $4$-cover
\[
  s^4 = w, \qquad s > 0, \qquad t = 4\log s,
\]
covered by a fixed finite overlapping chart atlas on $(0,\infty) \subset \G_m(\C)$: a punctured coordinate chart in $s$ near $0$, a punctured chart in $1/s$ near $\infty$, and finitely many middle charts with extension margins using the two-chart double-marking cover of $\G_m$ around $s = 1$ (\Cref{ext:oai}(i)).
Non-positive logarithm inputs branch to $t = 0$.
For each regularized period chart, branch over the index set $J \subseteq \{1,\dots,s\}$ of vanished normal coordinates, applying~\eqref{eq:goel-reg} on each stratum $Z_J^\circ$ with fixed bounded-argument sectors carrying angular margins (so congruent perturbations remain in the same branch), paired with their complex conjugate systems in the realified coordinates~\eqref{eq:realification-basis}.
(For Tate components, either pair $\Q(1)$ with an opposite-generator copy $-2\pi i$ or use the real coordinate $\sigma_{\mathrm{Tate}}/i$; both are equivalent on $\cT_v$.)
Splitting non-strict inequalities into equalities and strict inequalities, we obtain a finite list of fixed branches such that
\begin{equation}\label{eq:normal-form}
  x \in S_a \iff \bigvee_{\beta} \exists y \;\bigl(C_\beta(a,x,y) \;\land\; \Psi_\beta(y) = I\bigr), \qquad \Psi_\beta(y) := c_\beta(b)^{-1}\sigma,
\end{equation}
where in each branch $\beta$: $y$ collects the base coordinates $b$, the $4$-cover coordinates $s$, the frames $\sigma$, their inverses, and auxiliary variables; $C_\beta$ is a fixed locally closed real-algebraic-coefficient semialgebraic condition (using only real-algebraic sectors and charts of~\cite[\S6.2]{OAI26} and~\cite[Definition~1.2, Corollary~5.2]{Goel26-Int}, with all period constants kept inside the comparison slots); and $\Psi_\beta$ is real-analytic on the real slice of the branch domain, extending holomorphically to an ambient open set in local algebraic coordinates.
Crucially, the number of branches, charts, and variables in~\eqref{eq:normal-form} is completely fixed and independent of any height budget $N$.

For each branch $\beta$ and any real tensor list $v$, define the locally closed carrier
\begin{equation}\label{eq:Wav-def}
  W_{\beta,a,v} := \bigl\{(x,y) : C_\beta(a,x,y),\ (b,\sigma) \in \cT_{\beta,v}\bigr\},
\end{equation}
and write $W_{\beta,a,v}(x) := \{y : (x,y) \in W_{\beta,a,v}\}$.
Varying $(a,v)$ yields a fixed $\Ranexp$-definable family; by \Cref{lem:hodge-semialg}, $W_{\beta,a,v}$ is semialgebraic whenever $v$ is rational.

To interface with \Cref{subsec:homology}, recall that for a family $W_\lambda \subseteq \R^n \times \R^m$, a subset $S \subseteq \R^n$, and an integer $0 \le r \le m$, a point $(x,y) \in W_\lambda$ satisfies the \emph{rank-$r$ transversality condition for $S$} if:
\begin{enumerate}[label=\textup{(T\arabic*)}]
  \item $W_\lambda$ is locally closed at $(x,y)$;
  \item on some ambient neighborhood of $(x,y)$ there exists a $C^1$ map $F : \R^n \times \R^m \to \R^r$ with $F(x,y) = 0$ such that every $(x',y') \in W_\lambda$ in that neighborhood with $F(x',y') = 0$ satisfies $x' \in S$;
  \item $W_\lambda(x)$ contains a boundaryless $C^1$ manifold germ passing through $y$ (as an interior point) on which $F(x,\cdot)$ has surjective differential of rank $r$ (for $r=0$, $F \equiv 0$ and any point $y \in W_\lambda(x)$ suffices).
\end{enumerate}

\begin{lemma}[Short Rational Table Gives a Transverse Witness]\label{lem:short-table}
Fix a parameter-free formula $\varphi(a,x)$ in $\Rper$ defining $S_a \subseteq \R^n$ with normal form~\eqref{eq:normal-form}.
There exists a constant $C_0 = C_0(\varphi) \ge 1$ such that for every integer $N \ge 2$ and every $(a,x) \in \cA_N^{\ell + n}$ with $x \in S_a$, there exist a branch $\beta$ of~\eqref{eq:normal-form}, a rational tensor list $v$ (in the fixed tensor table of~\cite[Lemma~6.1]{OAI26}, listing at most the space dimension of vectors in each tensor space, with every coordinate numerator absolute value and positive denominator at most $N^{C_0}$), and a point $y \in W_{\beta,a,v}(x)$ such that $(x,y)$ satisfies \textup{(T1)--(T3)} for $S_a$ with rank $r = \dim_\C M_{\beta,v}$.
\end{lemma}

\begin{proof}
Suppose for contradiction that for every integer $j \ge 1$ there exist $N_j \ge 2$ and $(a_j, x_j) \in \cA_{N_j}^{\ell+n}$ with $x_j \in S_{a_j}$ for which no branch $\beta$ and no rational tensor list $v$ with numerators and denominators bounded by $N_j^j$ admits a transverse witness $(x_j, y) \in W_{\beta,a_j,v}$.
Pass to the ultrapower $\R^*$ with infinite scale $u := [N_j^j]$; then $N := [N_j] \in \sD$ (even if some $N_j$ are bounded, since $N_j \ge 2$ gives $N_j \le N_j^{j\eps}$ for all $j \ge 1/\eps$).

Start from the low algebraic tuple $(a,x) \in (\cA_N^{\ell+n})^*$, which is fixable by \Cref{rem:fix-constants}(i).
Evaluate the fixed $L_0^* \cup \{\log\}$ term tree of $\varphi(a,x)$ bottom-up using \Cref{lem:fixing}(ii)--(iii): each $L_0^*$-node output is fixed in $\cO$ via a lifted existential $F$-witness (with all auxiliary variables in $\cO$ and all strict tests in $\cO^\times$), and each positive logarithm argument $w > 0$ lies in $\cO^\times_{>0}$ with $\log w \in \sD$.
Once these moderate true values and witnesses have been obtained, \emph{discard} the temporary power equations $v^M = w$ used during \Cref{lem:fixing}(iii) and instead represent each positive logarithm $t = \log w$ by the fixed full-axis Kummer $4$-cover $s := w^{1/4} > 0$, $s^4 = w$, $t = 4\log s$ already built into~\eqref{eq:normal-form}.
Because $w \in \cO^\times_{>0}$, both $s$ and $s^{-1}$ lie in $\cO$, $\log s \in \sD$, and on a chart ball around $s$ (using $s$ near $0$, $1/s$ near $\infty$, or a middle chart with double-marking at $s=1$) of moderate inverse radius $\le \frac{1}{2}\min(s, s^{-1})$, the Kummer comparison matrix, its inverse, and its first two derivatives are uniformly moderate.

As in \Cref{lem:real-lifting} Step~1, snap negligible boundary coordinates $|\zeta_j| \in \fm$ to zero to lock the stratum $Z_J^\circ$ and a branch $\beta$ of~\eqref{eq:normal-form}, leaving negligible equality residuals and non-negligible strict inequalities.
Because the full-axis Kummer $4$-cover satisfies the same moderateness and derivative bounds as the compact-box charts, the complexification and matrix realification of \Cref{lem:real-lifting} Steps~2--3 apply verbatim to the full paired system (before forgetting any base or frame coordinates) and produce a congruent real on-graph gap point $q = (a, x, y_0)$ in the real slice of branch $\beta$ (with $(a,x)$ preserved identically by \Cref{rem:fix-constants}(i), and with all strict and equality conditions of $C_\beta$ holding at $q$ after refining to the realized strict/equality branch).

Let $Y$ be the exact low locus of $q$ in the complexified comparison space, and let $X$ be the low closure of its base projection.
Because $(a,x)$ are low algebraic numbers, they are constant along the germ $(Y,q)$ (their defining low polynomials vanish on $Y$, isolating $(a,x)$ on the component through $q$).
As in \Cref{lem:real-lifting} Step~3, $Y$ is smooth at $q$ and invariant under coordinatewise complex conjugation $\tau$, so its real slice $Y_\R$ is a smooth real manifold near $q$ whose real tangent space satisfies $T_q Y = T_q Y_\R \otimes_\R \C$.
Every equality of $C_\beta$ vanishes identically on $Y$, and every strict inequality of $C_\beta$ persists on a real neighborhood of $q$.

By \Cref{ext:oai}(iii)(b)--(c), in each tensor space of the fixed table of~\cite[Lemma~6.1]{OAI26}, the generic Hodge vectors on $X$ admit a $\Q$-rational basis whose numerators and denominators lie in $\sD$ (hence are strictly less than $u = [N_j^j]$).
Collecting these bases into a tensor list $v$ (padding with zeros up to the fixed slot length) yields $M_v = M_X$ (with conjugate-basis realification $M_X^\R := U^{-1} M_X U$ matching $\Psi_\R = U^{-1}\Psi_{\mathrm{pair}} U$ under~\eqref{eq:realification-basis}), and because \Cref{ext:oai}(iii)(c) applies to \emph{every} on-graph gap representative in the congruence class, it applies directly to the realified gap point $q$, giving
\begin{equation}\label{eq:submersion-MX}
  \Psi(Y, q) \subseteq (M_X^\R, I), \qquad d\Psi_q(T_q Y) = \Lie(M_X^\R)_\C.
\end{equation}
In particular, the real germ $(Y_\R, q)$ lies inside $W_{\beta,a,v}(x)$ (using only the algebraic-coefficient conditions $C_\beta$ and~\eqref{eq:submersion-MX}, never treating real coefficients from \Cref{lem:hodge-semialg} as low equations).

In the realified matrix coordinates (where $\Psi(\tau z) = \overline{\Psi(z)}$), put $V_\R := d\Psi_q(T_q Y_\R) \subseteq \R^M$.
Since $T_q Y = T_q Y_\R \otimes_\R \C$ and $d\Psi_q$ is $\tau$-equivariant, we have
\[
  V_\R \otimes_\R \C = d\Psi_q(T_q Y) = \Lie(M_X^\R)_\C.
\]
Hence $\dim_\R V_\R = \dim_\C M_X^\R = \dim_\C M_X =: r$.
Pick $r$ real coordinate rows $R : \R^M \to \R^r$ restricting to an $\R$-linear isomorphism $V_\R \xrightarrow{\sim} \R^r$.
Its complexification $R_\C : \C^M \to \C^r$ automatically restricts to a $\C$-linear isomorphism $\Lie(M_X^\R)_\C \xrightarrow{\sim} \C^r$ (without assuming $M_X$ is defined over $\R$ in the original coordinates).
By the complex inverse function theorem, on some open neighborhood $U_\C \subset M_X^\R(\C)$ of $I$, $R_\C(m - I) = 0 \iff m = I$.
Defining $F(x', y') := R(\Psi(y') - I)$ on a real neighborhood of $q$ where $\Psi(y') \in U_\C$ (on $W_{\beta,a,v}$ we have $\Psi \in M_X^\R(\C)$ by~\eqref{eq:psi-in-Mv}), $F(x', y') = 0$ on $W_{\beta,a,v}$ forces $\Psi(y') = I$ and hence $x' \in S_a$ by~\eqref{eq:normal-form}.
Moreover, $F(x, \cdot)$ has surjective real differential $R \circ d\Psi_q : T_q Y_\R \to \R^r$ of rank $r$ along the smooth real germ $Y_\R \subseteq W_{\beta,a,v}(x)$ (for $r=0$, $I$ is isolated in $M_X(\C)$ and the claim holds trivially).

Finally, pass back to ordinary $\R$ via \L o\'s's theorem in the superstructure ultrapower: the transferred statement quantifies only over internal fixed-dimension objects---branch index $\beta$, rational list $v$ with $|\text{num}|, \text{den} < N_j^j$, coordinate projection $R$ of rank $r$, point $y \in W_{\beta,a_j,v}(x_j)$, internal radius $\delta_3 > 0$ for the local implication $(x',y') \in W_{\beta,a_j,v} \land F(x',y') = 0 \implies x' \in S_{a_j}$, and an internal $C^1$ disk $\gamma : B_{\R^r}(0,\delta_4) \to W_{\beta,a_j,v}(x_j)$ with $\gamma(0) = y$ and $\det D(F(x_j,\cdot)\circ\gamma)(0) \neq 0$---never quantifying over the nonstandard degree of $Y$.
Local closedness \textup{(T1)} of $W_{\beta,a_j,v}$ is guaranteed by~\eqref{eq:Wav-def}.
Hence for $\cU$-almost every $j$, $(x_j, y)$ satisfies \textup{(T1)--(T3)} with a short rational table bounded by $N_j^j$, contradicting our choice of $(N_j, a_j, x_j)$.
\end{proof}

\subsection{Relative \texorpdfstring{$\F_2$}{F2}-Homology Stability Criterion}\label{subsec:homology}

Fix an o-minimal expansion $\cR$ of $(\R,<,+,-,\cdot)$ and a fixed definable family $W_\lambda \subseteq \R^n \times \R^m$ with fibers $W_\lambda(x) := \{y \in \R^m : (x,y) \in W_\lambda\}$.
Fix an integer $0 \le r \le m$.

\begin{lemma}[Transverse Witnesses Yield Uniformly Bounded Exceptions]\label{lem:homology-criterion}
There exist a definable family $E_\lambda \subseteq \R^n$ in $\cR$ and a constant $C = C(W, r) \ge 1$ such that $\# E_\lambda \le C$ for every parameter $\lambda$, and with the following property: whenever $\lambda$ is a parameter for which $W_\lambda$ is semialgebraic, $S \subseteq \R^n$ is any subset (not assumed definable), and $(x,y) \in W_\lambda$ satisfies the rank-$r$ transversality conditions \textup{(T1)--(T3)} for $S$, then
\[
  x \in S^{\alg} \qquad \text{or} \qquad x \in E_\lambda.
\]
Here $E_\lambda$ is independent of $F$, $S$, and the choice of manifold germ at $(x,y)$.
\end{lemma}

\begin{proof}
We construct a definable topological fiber test over an open parameter space $\cU$.
For $r \ge 1$, let $u = (c, \eta, \Lambda, \rho)$ range over the open parameter space $\cU := \R^m \times \R_{>0} \times \mathrm{Aff}(\R^m, \R^r) \times \R_{>0}$ of dimension $b := \dim \cU$, where $\Lambda : \R^m \to \R^r$ is an affine map.
For $r = 0$, take $u = (c, \eta) \in \cU := \R^m \times \R_{>0}$ ($b := m+1$, with $\Lambda \equiv 0$, $\rho = 1$).
Using the Euclidean norm, define
\begin{equation}\label{eq:K-Kpartial}
  K_{\lambda,u,x} := \bigl\{v \in W_\lambda(x) : \|v - c\| \le \eta,\ \|\Lambda(v)\| \le \rho\bigr\}, \qquad
  K_{\lambda,u,x}^\partial := K_{\lambda,u,x} \cap \{\|\Lambda(v)\| = \rho\}
\end{equation}
(for $r = 0$, $K_{\lambda,u,x} = \{v \in W_\lambda(x) : \|v - c\| \le \eta\}$ and $K_{\lambda,u,x}^\partial = \emptyset$).
Define $B_{\lambda,u} \subseteq \R^n$ to be the set of all $x \in \R^n$ such that $K_{\lambda,u,x}$ is compact and the induced map on relative $\F_2$-homology
\begin{equation}\label{eq:hom-test}
  (\Lambda/\rho)_* : H_r(K_{\lambda,u,x}, K_{\lambda,u,x}^\partial; \F_2) \longrightarrow H_r(\overline{\BB}^r, \Sph^{r-1}; \F_2) \cong \F_2
\end{equation}
is nonzero (for $r = 0$, taking $(\overline{\BB}^0, \Sph^{-1}) = (\mathrm{pt}, \emptyset)$, this simply asks that $K_{\lambda,u,x}$ be nonempty and compact).

\paragraph{Step 1: Definability and fiberwise semialgebraicity of $B_{\lambda,u}$.}
Because $K_{\lambda,u,x} \subseteq \overline{B}(c,\eta)$ is bounded, compactness is equivalent to closedness, which is first-order.
Applying Hardt's trivialization with marked subset $K^\partial$ (\Cref{ext:standard}(i), \cite[Theorem~5.22]{Coste00}) over the parameter space $\{(\lambda,u,x) : K_{\lambda,u,x} \text{ compact}\}$ and refining into finitely many path-connected definable pieces (\cite[Theorem~3.9]{Coste00}), any path in a piece induces a continuous pair homotopy of $\Lambda/\rho$ on a fixed reference pair, so nonvanishing of $(\Lambda/\rho)_*$ is constant on each piece.
Hence $B = \{(\lambda,u,x) : x \in B_{\lambda,u}\}$ is definable in $\cR$.
Moreover, for any fixed $\lambda$ such that $W_\lambda$ is semialgebraic, repeating the identical Hardt trivialization inside the pure real closed field $(\R,<,+,-,\cdot)$ shows that $B_{\lambda,u}$ is genuinely semialgebraic (even though its semialgebraic complexity is not assumed uniform in $\lambda$).

\paragraph{Step 2: An open neighborhood of parameters certifying $x \in B_{\lambda,u} \cap U \subseteq S$.}
Suppose $(x,y) \in W_\lambda$ satisfies \textup{(T1)--(T3)} for $S$.
Shrink the ambient open neighborhood $\Omega \ni (x,y)$ so that $W_\lambda \cap \Omega$ is closed in $\Omega$ and $F$ is $C^1$ on $\Omega$ with the zero-implication property of \textup{(T2)}.
When $r = 0$, choose $\eta_0 > 0$ and an open ball $U \ni x$ with $U \times \overline{B}(y, 2\eta_0) \subseteq \Omega$; for every $u = (c,\eta)$ in the open neighborhood $\cU_0$ defined by $\|c-y\| < \eta_0/2$ and $3\eta_0/4 < \eta < 5\eta_0/4$, we have $y \in \overline{B}(c,\eta) \subseteq \overline{B}(y,2\eta_0)$, so $\{x'\} \times \overline{B}(c,\eta)$ is a compact subset of $\Omega$ for every $x' \in U$, making $K_{\lambda,u,x'}$ compact, $K_{\lambda,u,x} \ni y$ nonempty, and every $x' \in B_{\lambda,u} \cap U$ lies in $S$ by \textup{(T2)}.

Assume now $r \ge 1$, and set $\Lambda_0(v) := d_y F(x,y)(v - y)$.
By \textup{(T3)} and the inverse function theorem on an $r$-dimensional subdisk of the smooth germ inside $W_\lambda(x)$, there is a $C^1$ section $h$ near $0 \in \R^r$ such that $h(0) = y$, $h(a) \in W_\lambda(x)$, and $\Lambda_0(h(a)) = a$.
Pick $K_0 \ge 1$ strictly larger than the local Lipschitz constant of $h$.
Choose $\rho_0 > 0$ sufficiently small and put $\eta_0 := 4K_0\rho_0$ so that $h$ is defined on $\overline{B}(0, 2\rho_0)$ with $h(\overline{B}(0, 2\rho_0)) \subseteq \overline{B}(y, \eta_0/2)$, and so that by $C^1$-differentiability of $F(x,\cdot)$ at $y$,
\[
  \|F(x,v) - \Lambda_0(v)\| < \frac{\rho_0}{8} \qquad \text{for all } v \in \overline{B}(y, 2\eta_0).
\]
Now choose an open neighborhood $\cU_0 \subseteq \cU$ of $u_0 := (y, \eta_0, \Lambda_0, \rho_0)$ and an open ball $U \ni x$ such that $U \times \overline{B}(y, 2\eta_0) \subseteq \Omega$ and for every $u = (c,\eta,\Lambda,\rho) \in \cU_0$:
\begin{enumerate}
  \item $3\rho_0/4 < \rho < 5\rho_0/4$, and $h(\overline{B}(0,2\rho_0)) \subseteq \overline{B}(c,\eta) \subseteq \overline{B}(y,2\eta_0)$;
  \item $\|F(x',v) - \Lambda(v)\| < \rho/2$ for all $x' \in U$ and $v \in \overline{B}(c,\eta)$;
  \item $\|d(\Lambda\circ h)(a) - I_r\| < 1/4$ and $\|(\Lambda\circ h)(a) - a\| < \rho_0/2$ for all $a \in \overline{B}(0, 2\rho_0)$.
\end{enumerate}
For any $u \in \cU_0$ and any $b' \in \overline{B}(0,\rho)$, consider $T_{b'}(a) := b' + a - (\Lambda\circ h)(a)$ on $\overline{B}(0,2\rho_0)$.
By (iii), $\|dT_{b'}\| < 1/4$ and $\|T_{b'}(a)\| \le \rho + \rho_0/2 < \frac{7}{4}\rho_0 < 2\rho_0$, so by Banach's contraction theorem $T_{b'}$ has a unique fixed point $g(b') \in \overline{B}(0,2\rho_0)$ depending continuously on $b'$ with $(\Lambda\circ h)(g(b')) = b'$.
Because $\{x\} \times \overline{B}(c,\eta) \subseteq U \times \overline{B}(y, 2\eta_0) \subseteq \Omega$ and $W_\lambda \cap \Omega$ is closed in $\Omega$, the set $K_{\lambda,u,x}$ is compact.
The map $t \mapsto h(g(\rho t))$ is a continuous right inverse of $\Lambda/\rho : (K_{\lambda,u,x}, K_{\lambda,u,x}^\partial) \to (\overline{\BB}^r, \Sph^{r-1})$, forcing $(\Lambda/\rho)_* \neq 0$ on $H_r(-;\F_2)$ and hence $x \in B_{\lambda,u}$ for all $u \in \cU_0$.

Conversely, let $u \in \cU_0$ and $x' \in B_{\lambda,u} \cap U$.
On $K_{\lambda,u,x'}^\partial$, we have $\|\Lambda(v)/\rho\| = 1$, while by (ii), $\|F(x',v)/\rho - \Lambda(v)/\rho\| < 1/2$, so the straight-line homotopy $H_s(v) := (1-s)\frac{\Lambda(v)}{\rho} + s\frac{F(x',v)}{\rho}$ ($0 \le s \le 1$) satisfies $\|H_s(v)\| > 1/2 > 0$ on $K_{\lambda,u,x'}^\partial$.
Thus $\Lambda/\rho$ and $F(x',\cdot)/\rho$ are homotopic as maps $(K_{\lambda,u,x'}, K_{\lambda,u,x'}^\partial) \to (\R^r, \R^r \setminus \{0\})$.
Since the inclusion $(\overline{\BB}^r, \Sph^{r-1}) \hookrightarrow (\R^r, \R^r \setminus \{0\})$ induces an isomorphism on $H_r(-;\F_2)$ (by radial retraction and the long exact sequence, using reduced homology $\tilde H_0$ when $r=1$), $(F(x',\cdot)/\rho)_*$ is nonzero on $H_r(-;\F_2)$.
If $F(x',\cdot)$ had no zero in $K_{\lambda,u,x'}$, the map would factor through $(\R^r \setminus \{0\}, \R^r \setminus \{0\})$, forcing the induced relative homology map to vanish, a contradiction.
Hence there exists $y' \in K_{\lambda,u,x'} \subseteq W_\lambda(x') \cap \overline{B}(y,2\eta_0)$ with $F(x',y') = 0$, giving $x' \in S$ by \textup{(T2)}.
Therefore,
\begin{equation}\label{eq:open-cert}
  x \in B_{\lambda,u} \cap U \subseteq S \qquad \text{for every } u \in \cU_0.
\end{equation}

\paragraph{Step 3: Uniform finiteness via fiber dimension.}
Define the $\cR$-definable families
\begin{align*}
  D_\lambda &:= \bigl\{(u,x) \in \cU \times \R^n : x \text{ is an isolated point of } B_{\lambda,u}\bigr\}, \\
  E_\lambda &:= \bigl\{x \in \R^n : \{u \in \cU : (u,x) \in D_\lambda\} \text{ has nonempty interior}\bigr\}.
\end{align*}
For every fixed $u \in \cU$, the isolated points of the definable set $B_{\lambda,u}$ form a finite set ($\dim \le 0$), so $\dim D_\lambda \le \dim \cU = b$.
Over every $x \in E_\lambda$, the fiber $\{u : (u,x) \in D_\lambda\}$ has nonempty interior and hence dimension $b$.
By o-minimal fiber-dimension additivity (\Cref{ext:standard}(i), \cite[Theorem~3.18]{Coste00}), $\dim E_\lambda + b \le \dim D_\lambda \le b$, so $\dim E_\lambda \le 0$, and o-minimal uniform finiteness (\cite[Theorem~3.12]{Coste00}) gives a uniform constant $C = C(W,r)$ with $\# E_\lambda \le C$ for all $\lambda$.

Finally, suppose $W_\lambda$ is semialgebraic and $x \notin S^{\alg}$.
For every $u \in \cU_0$, the set $B_{\lambda,u} \cap U$ is semialgebraic and contained in $S$ by~\eqref{eq:open-cert}.
Because a semialgebraic set has finitely many connected components, if $x$ were non-isolated in $B_{\lambda,u} \cap U$, its connected component in $B_{\lambda,u} \cap U$ would be a connected positive-dimensional semialgebraic subset of $S$ containing $x$, contradicting $x \notin S^{\alg}$.
Hence $(u,x) \in D_\lambda$ for all $u \in \cU_0$, placing $x \in E_\lambda$.
\end{proof}

\subsection{Transfer from Algebraic Inputs to Arbitrary Real Parameters}\label{subsec:param-transfer}

We next transfer bounded-height counting and inner-approximation properties from algebraic parameters $a \in \cA_N^\ell$ to arbitrary real parameters $p \in \R^\ell$ without using Hodge theory.

\begin{lemma}[Single-Cell Sample Description]\label{lem:sample-cell}
Let $\cR$ be an o-minimal expansion of $(\R,<,+,-,\cdot)$, and let $\mathcal{A} = (A_1,\dots,A_s)$ be a fixed finite list of parameter-free definable families $A_j \subseteq \R^m \times \R^{k_j n}$ (with $q \in \R^m$ and sample tuple $\vec x \in (\R^n)^{k_j}$).
There exist an integer $b \ge 1$ and finitely many parameter-free $\cR$-definable formulas $C_1(q; x_1,\dots,x_b), \dots, C_T(q; x_1,\dots,x_b)$ such that for every nonempty finite set $F \subset \R^n$ and every $p \in \R^m$, there exist $1 \le \nu \le T$ and samples $x_1,\dots,x_b \in F$ (repetitions allowed) satisfying
\begin{align*}
  &p \in C_\nu(\cdot; x_1,\dots,x_b), \qquad \text{and for all } q \in C_\nu(\cdot; x_1,\dots,x_b),\ 1 \le j \le s,\ \vec y \in F^{k_j}, \\
  &\qquad (q,\vec y) \in A_j \iff (p,\vec y) \in A_j.
\end{align*}
\end{lemma}

\begin{proof}
We induct on $m \ge 0$.
For $m = 0$, $\R^0$ is a single point and the statement is vacuous ($b = 1$, $T = 1$, $C_1 \equiv \mathrm{true}$).
Assume $m \ge 1$ and write $q = (q', t) \in \R^{m-1} \times \R$.
For each family $A_j(q', t; \vec y)$, apply o-minimal cylindrical cell decomposition (\cite[Theorem~2.10]{Coste00}) in the total space with variable order $(\vec y, q', t)$.
This partitions $(\vec y, q')$-space into finitely many definable domains $D_{j,\alpha}(\vec y, q')$ equipped with continuous ordered section functions $f_{j,\alpha,1}(\vec y, q') < \cdots < f_{j,\alpha,d_{j,\alpha}}(\vec y, q')$ such that the truth value of $A_j(q',t;\vec y)$ is constant on each section $t = f_{j,\alpha,r}$ and each open band between consecutive sections (including the two unbounded outer bands).
Because partitioning, single-valued totality, relative continuity on each domain, strict ordering, and constant truth values on sections and bands are all first-order in $\cR$, any auxiliary real constants used in the cell decomposition can be eliminated via parameter-free definable choice in $\cR$; thus all $D_{j,\alpha}$ and $f_{j,\alpha,r}$ are parameter-free definable.

Now form the enlarged finite list $\mathcal{A}'$ of parameter-free definable families in $q' \in \R^{m-1}$ parameterized by tuples from $F$ (of length at most $2\max_j k_j$), consisting of:
\begin{itemize}
  \item each domain predicate $D_{j,\alpha}(\vec y, q')$;
  \item for every pair $(j,\alpha,r)$ and $(j',\alpha',r')$, the total comparison predicates
  \[
    D_{j,\alpha}(\vec y, q') \;\land\; D_{j',\alpha'}(\vec y', q') \;\land\; f_{j,\alpha,r}(\vec y, q') \mathrel{\square} f_{j',\alpha',r'}(\vec y', q') \qquad (\square \in \{<, =\}),
  \]
  parameterized by $(\vec y, \vec y') \in F^{k_j + k_{j'}}$.
\end{itemize}
Applying the induction hypothesis to $\mathcal{A}'$ in dimension $m-1$ yields a base cell $C'(q'; \vec x')$ (using fixed many samples $\vec x'$ from $F$) containing $p'$ on which the active domain $\alpha(j,\vec y)$ of every $(j,\vec y)$ is constant and all pairwise comparisons ($<, =, >$) among all active sections $\{f_{j,\alpha(j,\vec y),r}(\vec y, q')\}$ are constant.
Hence on $C'$, the distinct active sections collapse into a strictly ordered list $g_1(q') < \cdots < g_S(q')$ (each equal on $C'$ to some $f_{j,\alpha,r}(\vec y, q')$).
Locate $p_m$ relative to $\{g_1(p'),\dots,g_S(p')\}$: either $S = 0$ (no constraint on $t$), $p_m = g_\mu(p')$ (require $t = g_\mu(q')$), $p_m < g_1(p')$, $p_m > g_S(p')$, or $g_\mu(p') < p_m < g_{\mu+1}(p')$ (require $g_\mu(q') < t < g_{\mu+1}(q')$).
Because $g_\mu < g_{\mu+1}$ are consecutive in the deduplicated list on $C'$, no other active section can intervene anywhere on $C'$, so the truth value of every $A_j(q',t;\vec y)$ ($\vec y \in F^{k_j}$) is automatically constant on the resulting cell $C(q',t; \vec x', \vec y_1, \vec y_2)$, which adds at most $2\max_j k_j$ samples from $F$ (padding unused slots with any point of $F \neq \emptyset$).
\end{proof}

\begin{proposition}[Parameter Transfer for Counting and Inner Approximation]\label{prop:param-transfer}
Let $\cR$ be an o-minimal expansion of $(\R,<,+,-,\cdot)$ and let $A_p \subseteq \R^n$ ($p \in \R^m$) be a fixed parameter-free definable family in $\cR$.
\begin{enumerate}
  \item Suppose that for every integer $\ell \ge 0$ and every fixed parameter-free definable family $S \subseteq \R^\ell \times \R^n$ in $\cR$, we have $\#(S_a^{\tr} \cap F_N) \le \poly_S(N)$ for all $N \ge 2$ and all $a \in \cA_N^\ell$.
  Then $\#(A_p^{\tr} \cap F_N) \le \poly_A(N)$ holds for all $N \ge 2$ and all \emph{arbitrary real} parameters $p \in \R^m$.
  \item Suppose that for every integer $\ell \ge 0$ and every fixed parameter-free definable family $S \subseteq \R^\ell \times \R^n$ in $\cR$, for all $N \ge 2$ and all $a \in \cA_N^\ell$ there exists a real-coefficient quantifier-free semialgebraic set $D^- \subseteq S_a$ with $D^- \cap F_N = S_a \cap F_N$ of complexity at most $N^{C(S)}$.
  Then for every $N \ge 2$ and every arbitrary real parameter $p \in \R^m$, $A_p$ admits real-coefficient quantifier-free semialgebraic sets $D^- \subseteq A_p \subseteq D^+$ with $D^- \cap F_N = A_p \cap F_N = D^+ \cap F_N$ of complexity at most $N^{C'(A)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For any $N \ge 2$ and $p \in \R^m$, apply \Cref{lem:sample-cell} to the single family $A_p \subseteq \R^n$ and the nonempty finite grid $F_N = \cA_N^n$, obtaining $1 \le \nu \le T$ and samples $\vec x = (x_1,\dots,x_b) \in F_N^b = \cA_N^{bn}$ such that $p \in C_\nu(\cdot;\vec x)$ and $A_q \cap F_N = A_p \cap F_N$ for all $q \in C_\nu(\cdot;\vec x)$.
Define the intersection set
\begin{equation}\label{eq:B-intersection}
  B_{\nu,\vec x} := \bigl\{x \in \R^n : \forall q \in \R^m\ \bigl(q \in C_\nu(\cdot;\vec x) \implies x \in A_q\bigr)\bigr\}.
\end{equation}
This is an instance of one of $T$ fixed parameter-free $\cR$-definable families (using the closure of $\cR$ under $\forall q$), with algebraic parameter $\vec x \in \cA_N^{bn}$.
Because $p \in C_\nu(\cdot;\vec x)$ and $A_q \cap F_N = A_p \cap F_N$ for all $q \in C_\nu(\cdot;\vec x)$, we have
\[
  B_{\nu,\vec x} \subseteq A_p \qquad \text{and} \qquad B_{\nu,\vec x} \cap F_N = A_p \cap F_N.
\]
For (i), the inclusion $B_{\nu,\vec x} \subseteq A_p$ implies $B_{\nu,\vec x}^{\alg} \subseteq A_p^{\alg}$, hence $A_p^{\tr} \cap F_N = (A_p \setminus A_p^{\alg}) \cap F_N \subseteq (B_{\nu,\vec x} \setminus B_{\nu,\vec x}^{\alg}) \cap F_N = B_{\nu,\vec x}^{\tr} \cap F_N$.
Taking the maximum polynomial bound over the finitely many families $1 \le \nu \le T$ yields $\#(A_p^{\tr} \cap F_N) \le \poly_A(N)$.
For (ii), applying the hypothesis to $B_{\nu,\vec x}$ directly gives $D^- \subseteq B_{\nu,\vec x} \subseteq A_p$ with $D^- \cap F_N = B_{\nu,\vec x} \cap F_N = A_p \cap F_N$.
Applying the exact same construction to the complementary family $\R^n \setminus A_p$ produces an inner approximation $\widetilde D^- \subseteq \R^n \setminus A_p$, and setting $D^+ := \R^n \setminus \widetilde D^-$ gives $A_p \subseteq D^+$ with $D^+ \cap F_N = A_p \cap F_N$.
\end{proof}

\subsection{Proof of Wilkie Counting for \texorpdfstring{$\Rint$}{Rint} and \texorpdfstring{$\Rper$}{Rper} and of \texorpdfstring{\Cref{cor:bianconi}}{Corollary 1.4}}\label{subsec:wilkie-proof}

We now assemble \Cref{lem:hodge-semialg,lem:short-table,lem:homology-criterion,prop:param-transfer} to establish the counting statement of \Cref{thm:wilkie} for $\Rint$ and $\Rper$ (the mixed Shimura uniformization extension is proved in \Cref{subsec:shimura-unif}), and immediately deduce \Cref{cor:bianconi}.

\begin{proof}[Proof of \Cref{thm:wilkie} for $\Rint$ and $\Rper$]
Absorbing any fixed real constants occurring in the defining formula of $S$ into the parameter tuple $p$, we may assume $S$ is defined by a fixed parameter-free formula.
If $S$ is defined in $\Rint$, apply Goel's translation (\Cref{ext:goel}(ii)) to translate the finitely many integral templates appearing in the formula into a fixed parameter-free formula in a finite sublanguage $\cR_1 \subseteq \Rchart \subseteq \Rper$ (keeping all numerical parameters as free variables).
Otherwise let $\cR_1 \subseteq \Rper$ be the finite sublanguage containing the finitely many regularized period charts appearing in the formula.
Then $\cR_1$ is an o-minimal expansion of $(\R,<,+,-,\cdot)$ (as a reduct of $\Ranexp$), and every parameter-free formula in $\cR_1$ uses only charts from $\cR_1$.

By \Cref{prop:param-transfer}(i) and the height conversion~\eqref{eq:height-to-AN} (setting $N = \lceil 2 + d(1+\log_2 H)\rceil$), it suffices to show that for every fixed parameter-free formula $\varphi(a,x)$ in $\cR_1$ defining $S_a \subseteq \R^n$, every $N \ge 2$, and every $a \in \cA_N^\ell$, we have $\#(S_a^{\tr} \cap F_N) \le \poly_\varphi(N)$.
Put $\varphi(a,x)$ in the finite-branch normal form~\eqref{eq:normal-form}, with carriers $W_{\beta,a,v}$ as in~\eqref{eq:Wav-def}.
By \Cref{lem:short-table}, there exists $C_0 = C_0(\varphi)$ such that every $x \in S_a \cap F_N$ admits a branch $\beta$, a rational tensor list $v$ of fixed slot count $\le L_{\mathrm{slot}}$ with numerators $|p_i| \le N^{C_0}$ and denominators $1 \le q_i \le N^{C_0}$, and a transverse witness $(x,y) \in W_{\beta,a,v}$ of rank $r = \dim_\C M_{\beta,v} \le m_\beta$.

For each branch $\beta$ and each $0 \le r \le m_\beta$, \Cref{lem:homology-criterion} applied to the fixed $\Ranexp$-definable family $W_{\beta,a,v}$ (whose members for rational $v$ are semialgebraic by \Cref{lem:hodge-semialg}) yields an exceptional set $E_{\beta,a,v,r}$ of cardinality at most a uniform constant $C_{\beta,r}$ such that every $x \in S_a \cap F_N$ witnessing $(\beta, v, r)$ lies in $S_a^{\alg} \cup E_{\beta,a,v,r}$.
Consequently,
\[
  S_a^{\tr} \cap F_N \subseteq \bigcup_{\beta} \bigcup_{r=0}^{m_\beta} \bigcup_{v \in \mathcal{V}_N} E_{\beta,a,v,r},
\]
where $\mathcal{V}_N$ is the set of rational lists with $|p_i| \le \lfloor N^{C_0}\rfloor$ and $1 \le q_i \le \lfloor N^{C_0}\rfloor$.
Since $\#\mathcal{V}_N \le \bigl((2\lfloor N^{C_0}\rfloor + 1)\lfloor N^{C_0}\rfloor\bigr)^{L_{\mathrm{slot}}} = N^{O_\varphi(1)}$, summing the uniform constants $C_{\beta,r}$ over all branches, ranks, and $v \in \mathcal{V}_N$ yields $\#(S_a^{\tr} \cap F_N) \le \poly_\varphi(N)$.
\end{proof}

\begin{proof}[Proof of \Cref{cor:bianconi}]
We verify that every function graph listed in (i)--(iii) is definable in $\Rint$ (with arbitrary real parameters), so both \eqref{eq:wilkie-intro} and \eqref{eq:sandwich-intro} follow from \Cref{thm:wilkie,thm:approx}.

\paragraph{Part (i): Varying-lattice elliptic/modular functions on $D_{B,\eps}$ and $\cF_\lambda$.}
By Goel~\cite[Proposition~7.2]{Goel26-Int} (\Cref{ext:goel}(iii)), the graphs of all eleven functions $\wp_{\Lambda_\tau}(z)$, $\wp'_{\Lambda_\tau}(z)$, $\zeta_{\Lambda_\tau}(z)$, $g_2(\Lambda_\tau)$, $g_3(\Lambda_\tau)$, $j(\tau)$, $\lambda(\tau)$, $E_2(\tau)$, $E_4(\tau)$, $E_6(\tau)$, and $\Delta(\tau)$ are definable in $\Rint$ on $D_{B',\eps'}$ for rational $B', \eps' > 0$.
(If the Betti coordinates $(u,v)$ in~\cite[Proposition~7.2]{Goel26-Int} are initially restricted to the open square $(0,1)^2$, they first extend to the two half-open edges $\{0\} \times (0,1)$ and $(0,1) \times \{0\}$ by first-order continuity limits $u \downarrow 0$ and $v \downarrow 0$---since $\wp_{\Lambda_\tau}, \wp'_{\Lambda_\tau}, \zeta_{\Lambda_\tau}$ are holomorphic on $\C \setminus \Lambda_\tau$---and then from $[0,1)^2 \setminus \{(0,0)\}$ to $[-B',B']^2 \setminus \Z^2$ by finitely many integer lattice shifts $(m,n) \in \Z^2$, using periodicity of $\wp, \wp'$ and $\zeta(z + m + n\tau) = \zeta(z) + m\eta_1 + n\eta_2$ with $\eta_1 = \frac{\pi^2}{3} E_2(\tau)$ and $\eta_2 = \tau\eta_1 - 2\pi i$.)
Enlarging arbitrary real $B,\eps > 0$ to rational $B' \ge B$ and $0 < \eps' \le \eps$ and restricting back by real parameters covers $D_{B,\eps}$.

Now consider Bianconi's $\lambda$-fundamental domain $\cF_\lambda = \{\tau = x + iy \in \HH : |x| \le 1,\ |2\tau - 1| \ge 1,\ |2\tau + 1| \ge 1\}$~\cite[p.~313]{Bianconi16}.
On the region $y \ge 1/4$, $\cF_\lambda$ lies inside $D_{\max(1,B),1/4}$.
On the region $0 < y < 1/4$, $|2\tau - 1|^2 \ge 1$ (for $x \ge 0$) reads $4(x^2 - x + y^2) \ge 0$, and symmetrically for $x \le 0$, giving $|x|(1 - |x|) \le y^2$.
If $|x| \le 1/2$, then $1 - |x| \ge 1/2$ forces $|x| \le 2y^2$ (set $k = 0$); if $1/2 < |x| \le 1$, then $1 - |x| < 2y^2$ (set $k = \sgn(x) \in \{-1,1\}$).
Thus $\delta := x - k$ satisfies $|\delta| \le 2y^2$, and the M\"obius transform $\tau' := -1/(\tau - k) = (-\delta + iy)/(\delta^2 + y^2)$ satisfies
\[
  |\re\tau'| = \frac{|\delta|}{\delta^2 + y^2} \le \frac{2y^2}{y^2} = 2, \qquad
  \im\tau' = \frac{y}{\delta^2 + y^2} \ge \frac{y}{y^2 + 4y^4} = \frac{1}{y + 4y^3} > \frac{16}{5} > 1,
\]
placing $\tau' \in D_{2,1}$.
Set $B'' := \max(2, 2B)$.
Partitioning $\cF_\lambda$ into the four disjoint semialgebraic pieces $\{y \ge 1/4\}$ and $\{y < 1/4,\ k \in \{-1,0,1\}\}$, each of the eleven functions on $\cF_\lambda$ is recovered algebraically from its values on $D_{B'',1/4}$: $j(\tau) = j(\tau')$; $\lambda(\tau) = 1 - \lambda(\tau')$ for $k=0$ and $\lambda(\tau) = 1 - 1/\lambda(\tau')$ for $k = \pm 1$ (with $\lambda(\tau') \notin \{0,1\}$ on $\HH$); $g_2, g_3, E_4, E_6, \Delta$ transform by powers of $(\tau - k)$; $E_2(\tau') = (\tau - k)^2 E_2(\tau) + \frac{6}{\pi i}(\tau - k)$; and setting $z' := z/(\tau - k) = v - (u + kv)\tau'$ gives transformed Betti coordinates $(u',v') = (v, -(u+kv)) \notin \Z^2$ (as $\begin{psmallmatrix}0 & 1 \\ -1 & -k\end{psmallmatrix} \in \SL_2(\Z)$ preserves $\Z^2$) with $|u'| \le B \le B''$ and $|v'| \le 2B \le B''$, recovering $\wp_{\Lambda_\tau}(z) = (\tau - k)^{-2}\wp_{\Lambda_{\tau'}}(z')$, $\wp'_{\Lambda_\tau}(z) = (\tau - k)^{-3}\wp'_{\Lambda_{\tau'}}(z')$, and $\zeta_{\Lambda_\tau}(z) = (\tau - k)^{-1}\zeta_{\Lambda_{\tau'}}(z')$.

\paragraph{Part (ii): Arbitrary fixed-lattice elliptic functions and finite-index modular functions.}
Every fixed complex lattice $\Lambda \subset \C$ scales linearly to $\Z + \tau_0\Z$ ($\tau_0 \in \HH$), with $\tau_0$ absorbed into real parameters.
Every finite-index subgroup $\Gamma \le \SL_2(\Z)$ has a compactified modular curve $X(\Gamma) = (\Gamma\cdot\{\pm I\})\backslash(\HH \cup \PP^1(\Q))$ that is a compact Riemann surface~\cite[\S\S2--3]{MilneMF}, and every meromorphic modular function $f$ for $\Gamma$ (meromorphic at all cusps) descends to a meromorphic function on $X(\Gamma)$.
Let $h$ be $\wp_{\Lambda_{\tau_0}}$ on the compact torus $\C/\Lambda_{\tau_0}$, or $j$ on $X(\Gamma)$.
Because the field of meromorphic functions on a compact Riemann surface is a finite algebraic extension of $\C(h)$~\cite[Proposition~1.16]{MilneMF}, $f$ satisfies an irreducible polynomial relation $P(h, f) = 0$ over $\C$ of degree $m = \deg_Y P \ge 1$ in $Y$ and $d = \deg_X P$.
Viewing $P(X,Y) = \sum_{k=0}^m a_k(X) Y^k$ as primitive in $\C[X][Y]$ and homogenizing by its actual bidegree $(d,m)$ yields $\widetilde P(X_0,X_1; Y_0,Y_1) = \sum_{k=0}^m X_0^d a_k(X_1/X_0) Y_1^k Y_0^{m-k}$, which is non-identically-zero in $(Y_0,Y_1)$ at every point $[X_0:X_1] \in \PP^1(\C)$ (including $[0:1] = \infty$, since some $\deg a_k = d$).
Identifying $\PP^1(\C) \cong \Sph^2 \subset \R^3$ semialgebraically, both $h$ and $f$ become continuous $\Sph^2$-valued maps on the given finite union of fundamental parallelograms or $\SL_2(\Z)$-translates $\gamma\fF$ (on which $j(\gamma\tau) = j(\tau)$ is definable by Part~(i)).
Since $\widetilde P(h, \cdot) = 0$ defines a finite-fiber definable family over the domain, applying Hardt trivialization (\cite[Theorem~5.22]{Coste00}) and refining into finitely many connected definable pieces forces the continuous section $f$ to agree with a single discrete sheet on each piece.
Hence $f$ is definable in $\Rint$ (deleting poles or assigning a sentinel value as desired).

\paragraph{Part (iii): Elliptic integrals, hypergeometric functions, and polylogarithms.}
This follows immediately from Goel~\cite[Propositions~7.1, 7.3, and~7.4]{Goel26-Int} (\Cref{ext:goel}(iii)) together with \Cref{thm:wilkie,thm:approx}.
\end{proof}

\section{Mixed Hodge Degree Bounds and Semialgebraic Approximation}\label{sec:mixed-hodge-approx}

In this section we prove our centerpiece theorem, \Cref{thm:approx}.
To upgrade the qualitative semialgebraicity of \Cref{lem:hodge-semialg} and the qualitative homology criterion of \Cref{lem:homology-criterion} into polynomial-complexity semialgebraic inner and outer sets $D^- \subseteq S_a \subseteq D^+$ agreeing with $S_a$ on \emph{all} points of $F_N = \cA_N^n$, we first establish two quantitative pillars:
\begin{enumerate}
  \item a linear coordinate bound $\|v\|_\infty \le C q(v)$ and polynomial total degree bound $O_{\mathbb{V}}((1+H)^r)$ for the marked de Rham graph of integral mixed Hodge classes (\Cref{thm:mixed-hodge-deg,cor:Tv-poly}), giving $L^{O(1)}$-complexity semialgebraic descriptions of $\cT_v$ and $W_{\beta,a,v}$;
  \item a polynomial-complexity marked semialgebraic trivialization in fixed dimension (\Cref{lem:poly-triv,cor:poly-homology}), giving a $D^{O(1)}$-complexity quantifier-free semialgebraic description of the relative $\F_2$-homology predicate~\eqref{eq:hom-test}.
\end{enumerate}
We then construct the finite inner-approximation test $D_L(a)$ using piecewise semialgebraic approximations $P_L$ on $U_L$, verify global soundness via continuous straight-line homotopy, prove completeness at $L = N^c$ via an ultraproduct uniform-moderate-radius argument, and apply parameter transfer and Thom-encoded CAD to finish the proof of \Cref{thm:approx}.

\subsection{Linear Coordinate Bounds and Polynomial Total Degree for Mixed Hodge Graphs}\label{subsec:mixed-hodge-deg}

Let $B$ be a smooth complex quasi-projective variety, and let $\mathbb{V}$ be an admissible, graded-polarized integral variation of mixed Hodge structure on $B$ with torsion-free lattice $\mathbb{V}_\Z$ and saturated weight filtration $W_i\mathbb{V}_\Z = W_i\mathbb{V}_\Q \cap \mathbb{V}_\Z$.
Let $\cV$ denote the de Rham realization (regular-singular algebraic flat vector bundle over $B$), let $r := \rank W_0\mathbb{V}$, and let $Q$ be an integral polarization on $\Gr_0^W\mathbb{V}$ (clearing denominators by a fixed positive integer).
For any integral Hodge class $v \in W_0\mathbb{V}_{\Z,b} \cap F^0\mathbb{V}_{\C,b}$, put
\[
  q(v) := Q([v]_0, [v]_0),
\]
where $[v]_0 \in \Gr_0^W\mathbb{V}_{\Z,b}$ is the weight-$0$ graded projection.
Because $v$ is real ($\bar v = v$) and lies in $F^0 \cap \overline{F^0}$, if $[v]_0 = 0$ then for the largest weight $k \le -1$ with $[v]_k \neq 0$ we would have $[v]_k \in F^0\Gr_k^W \cap \overline{F^0\Gr_k^W} = 0$ (since $p \ge 0$ and $q \ge 0$ force $p+q \ge 0 > k$).
Thus $q(v) \ge 0$, with $q(v) = 0 \iff v = 0$.
For any real $H \ge 1$, define the marked de Rham graph of bounded-norm integral Hodge classes:
\[
  Z_H := \bigl\{(b, c(b)v) \in \cV : v \in W_0\mathbb{V}_{\Z,b} \cap F^0\mathbb{V}_{\C,b},\ q(v) \le H\bigr\},
\]
where $c(b)$ maps the flat lattice to the algebraic de Rham bundle (independent of marking).

\begin{theorem}[Linear Coordinate Bound and Polynomial Total Degree for Mixed Hodge Graphs]\label{thm:mixed-hodge-deg}
Let $\mathbb{V}$ and $\cV$ be as above over $B$.
\begin{enumerate}
  \item On any fixed finite collection of semialgebraic open patches $O_\alpha \subset B(\C)$ equipped with flat Betti markings, every integral Hodge class $v \in W_0\mathbb{V}_{\Z,b} \cap F^0\mathbb{V}_{\C,b}$ ($b \in O_\alpha$) satisfies
  \begin{equation}\label{eq:linear-hodge-coord}
    \|v\|_\infty \le C\,q(v)
  \end{equation}
  for a constant $C$ depending only on $\mathbb{V}$ and the marked patches.
  \item For every $H \ge 1$, the set $Z_H$ is a closed algebraic subvariety of $\cV$ finite over $B$.
  In any fixed quasi-projective embedding of $\cV$, the sum of the degrees of the projective closures of the distinct irreducible components of $Z_H$ (without multiplicities) is $O_{\mathbb{V}}\bigl((1+H)^r\bigr)$.
  The same total-degree bound holds for the projection of $Z_H$ to $B$ (and likewise when restricting to $0 < q(v) \le H$ or fixed $q(v) = h \le H$).
\end{enumerate}
\end{theorem}

\begin{proof}
We establish (i) first for pure weight $0$, then for mixed variations, and finally deduce (ii).

\paragraph{Step 1: Covering $B$ by bounded-argument punctured sectors.}
Choose a smooth projective compactification $\bar B \supset B$ with normal-crossing boundary $\bar B \setminus B$, covered by finitely many local algebraic \'etale coordinate polydiscs (using Nash inverse branches on compact sub-polydiscs) after taking fixed finite power-root covers $w_j^{m_j} = z_j$ along boundary coordinates so that all local boundary monodromies are unipotent.
In each coordinate direction: along a punctured boundary coordinate $w_j$, shrink the open inner disc to radius strictly $< e^{-2\pi}$ and cover by finitely many rotated open cut sectors of angular width $< 2\pi/m_j$ (so that $w_j \mapsto z_j = w_j^{m_j}$ is injective and $w_j = e^{2\pi i(x_j + i y_j)}$ satisfies $0 < x_j < 1$ and $y_j > 1$); along an ordinary (non-boundary) coordinate $z_j$ on a small open disc $D(0,\eps) \subset \overline{D}(0,\eps) \subset \Delta(0,1)$ with $\eps = \frac{1}{10}e^{-2\pi}$, shift the origin to $a = 2\eps \notin \overline{D}(0,\eps)$ and set $\tilde w_j := (z_j - a)/(1 - |a|)$, which has trivial (unipotent) monodromy around $a$, $|\tilde w_j| < \frac{3\eps}{1-2\eps} < e^{-2\pi}$ ($y_j > 1$), and $\arg\tilde w_j \in (5\pi/6, 7\pi/6)$ ($0 < x_j < 1$).
Covering compact $\bar B$ by finitely many such vertical-strip sectors $\cS_\gamma$ produces a finite open semialgebraic cover of $B(\C)$.

\paragraph{Step 2: Pure weight-$0$ linear coordinate bound.}
Consider first the pure polarized weight-$0$ variation $\Gr_0^W\mathbb{V}$ on one sector $\cS_\gamma$.
By Bakker--Klingler--Tsimerman~\cite[Definition~4.11 and \S4.5]{BKT20} (operating directly in the positive-definite symmetric form space, which lies inside the domain of the erratum~\cite{BKT20}), there is a finite list of fixed rational flat bases such that at every $b \in \cS_\gamma$, in at least one basis from this list the real symmetric matrix $h = (h_{ij})$ of the Hodge metric satisfies
\[
  |h_{ij}| \le C_1 h_{ii} \quad (\forall i,j), \qquad \prod_i h_{ii} \le C_1 \det h
\]
(changing back from any basis in this finite list to the fixed marking on $\cS_\gamma$ multiplies $\|w\|_\infty$ by at most a uniform constant).
Setting $D_h := \diag(h_{11},\dots,h_{ss})$, the matrix $D_h^{-1} h$ has entries bounded by $C_1$ and determinant $\det(D_h^{-1}h) = (\det h)/\prod_i h_{ii} \ge C_1^{-1}$, so $(D_h^{-1}h)^{-1}$ has uniformly bounded entries by Cramer's rule.

Let $w \neq 0$ be an integral Hodge class in $\Gr_0^W\mathbb{V}_{\Z,b}$, and put $q := Q(w,w) > 0$.
Because the Weil operator acts as $+1$ on $H^{0,0}$ and $Q$ is symmetric of weight $0$, we have $h(e_i, w) = Q(C e_i, w) = Q(e_i, C w) = Q(e_i, w)$, i.e., $hw = Qw$ in matrix notation.
Because the integral lattice, $Q$, and the finite list of rational bases are fixed, there is a fixed $\delta > 0$ such that every nonzero coordinate of $Qw$ satisfies $|(Qw)_i| \ge \delta$.
By Cauchy--Schwarz for the positive-definite form $h$,
\[
  |(hw)_i| = |h(e_i, w)| \le \sqrt{h_{ii}\,h(w,w)} = \sqrt{h_{ii}\,q}.
\]
If $h_{ii} < \delta^2/q$, then $|(Qw)_i| = |(hw)_i| < \delta$, which forces $(hw)_i = 0$.
Otherwise $h_{ii} \ge \delta^2/q$, giving $|(hw)_i|/h_{ii} \le \sqrt{q/h_{ii}} \le q/\delta$.
Thus $\|D_h^{-1} h w\|_\infty \le q/\delta$, and consequently
\[
  \|w\|_\infty = \bigl\|(D_h^{-1}h)^{-1} D_h^{-1} h w\bigr\|_\infty \ll q.
\]

\paragraph{Step 3: Mixed linear coordinate bound via $\mathfrak{sl}_2$-splitting.}
Now consider an integral Hodge class $v \in W_0\mathbb{V}_{\Z,b} \cap F^0\mathbb{V}_{\C,b}$ on $\cS_\gamma$.
By Bakker--Brunebarbe--Klingler--Tsimerman~\cite[Theorems~3.11 and~5.4]{BBKT24} (\Cref{ext:standard}(iv)), the canonical $\mathfrak{sl}_2$-splitting of real mixed Hodge structures is functorial for morphisms of $\R$-MHS and maps $\cS_\gamma$ into a bounded subset of the real splitting variety $\cS(W)(\R)$; equivalently, the associated real grading operator $T_b \in \End(V_\R)$ (with $W_m = \bigoplus_{k \le m} \ker(T_b - kI)$) is uniformly bounded in operator norm on $\cS_\gamma$.
Because $v$ defines a morphism of $\R$-MHS $\R(0) \to \mathbb{V}_b$ and $\R(0)$ is pure of weight $0$, functoriality yields $T_b v = 0$.
Fix a constant linear splitting $s : \Gr_0^W V_\R \to W_0 V_\R$ of the projection $W_0 \to \Gr_0^W$.
Then $s([v]_0) - v \in W_{-1} = \bigoplus_{k < 0} \ker(T_b - kI)$, so applying the weight-$0$ spectral projection kills $W_{-1}$ and fixes $v$:
\[
  v = \Biggl(\prod_{\substack{k < 0 \\ \Gr_k^W\mathbb{V} \neq 0}} \frac{T_b - kI}{-k}\Biggr) s([v]_0).
\]
Since $T_b$ is uniformly bounded on $\cS_\gamma$, Step~2 gives $\|v\|_\infty \ll \|[v]_0\|_\infty \ll q(v)$ on $\cS_\gamma$.
Restricting back to any fixed marked semialgebraic open patch $O_\alpha \subset B(\C)$, each intersection $O_\alpha \cap \cS_\gamma$ has finitely many connected components, on each of which the two flat markings differ by a constant rational matrix; hence~\eqref{eq:linear-hodge-coord} holds on every $O_\alpha$.

\paragraph{Step 4: Closed algebraicity, finiteness, and total degree bound.}
Fix $H \ge 1$.
On each of the finitely many sectors $\cS_\gamma$, the bound~\eqref{eq:linear-hodge-coord} leaves at most $O((1+H)^r)$ possible integral vectors $v \in W_0\mathbb{V}_\Z$ (as $\rank W_0\mathbb{V} = r$).
For each fixed $v$, the sheet $\Gamma_{\gamma,v} := \{(b, c(b)v) : b \in \cS_\gamma,\ c(b)v \in F^0(b)\}$ is closed and complex-analytic over $\cS_\gamma$; hence $Z_H$ is locally a finite union of closed analytic sheets, so $Z_H$ is closed and complex-analytic in $\cV$ (and its image in $B$ is closed and complex-analytic in $B$).

By Bakker--Grimm--Schnell--Tsimerman~\cite[Proposition~4.1 and Corollary~4.2]{BGST23} (applicable because monodromies at infinity are quasi-unipotent, hence have norm-$1$ eigenvalues), the transition between flat and algebraic frames on $\cS_\gamma$ is $\Ranexp$-definable.
Moreover, allowing $v$ to vary over $\R^r$ defines a single $\Ranexp$-definable family of sheets $\Gamma_{\gamma,v}$ parameterized by $v \in \R^r$.
Therefore $Z_H$ and its projection to $B$ are $\Ranexp$-definable closed complex-analytic subsets of quasi-projective varieties, hence closed algebraic subvarieties by Definable Chow (\Cref{ext:standard}(iv), \cite[Theorem~2.2]{MPT19}).
Viewing $\cV \subset \PP(\cV \oplus \cO_B)$ inside its projective bundle compactification, $Z_H$ has no limit points at infinity (any limit point in the Zariski closure would be an analytic limit of $Z_H$, impossible because over every small neighborhood in $B$ there are only finitely many continuous graphs $\Gamma_{\gamma,v}$).
Thus $Z_H \to B$ is proper and quasi-finite, hence a finite morphism.

Finally, fix a quasi-projective embedding $\cV \hookrightarrow \PP^M$.
For each dimension $0 \le d \le \dim \cV$, let $W_1,\dots,W_s$ be the distinct $d$-dimensional irreducible components of $Z_H$.
For each $i$, the bad locus $B_i \subset W_i$ consisting of singular points of $W_i$ and intersections of $W_i$ with all other irreducible components $W' \neq W_i$ of $Z_H$ (including higher-dimensional components, since $W_i$ is an irreducible component) is a proper closed subvariety of $W_i$ of dimension $\le d-1$.
A general codimension-$d$ linear subspace $L \subset \PP^M$ meets every $W_i$ transversely in $\deg(\overline{W_i})$ points avoiding $B_i$ and $\overline{W_i} \setminus W_i$.
Every such intersection point is an isolated point of $Z_H \cap L$, and therefore an isolated point of $\Gamma_{\gamma,v} \cap L$ for any sector $\cS_\gamma$ and marking $v$ containing it.
Because $(\Gamma_{\gamma,v} \cap L)$ forms a fixed $\Ranexp$-definable family parameterized by $(v, L)$, o-minimal uniform finiteness (\cite[Theorem~3.12]{Coste00}) bounds the number of isolated points in each $\Gamma_{\gamma,v} \cap L$ by a uniform constant independent of $v$ and $L$.
Summing over the finitely many sectors $\cS_\gamma$, the $O((1+H)^r)$ markings $v$, and the finitely many dimensions $d$ proves $\sum_i \deg(\overline{W_i}) = O_{\mathbb{V}}((1+H)^r)$.
The same linear slicing argument applies to the projection in $B$ and to subsets selected by $q(v) = h$ or $0 < q(v) \le H$.
\end{proof}

\begin{corollary}[Polynomial Semialgebraic Complexity of Short Rational Hodge Tables]\label{cor:Tv-poly}
In the setting of \Cref{subsec:hodge-tables} (including the fixed full-axis Kummer $4$-cover block on $\G_m = \PP^1 \setminus \{0,\infty\}$, which is an admissible graded-polarized integral VMHS with unipotent monodromies at $0,\infty$), suppose a rational tensor list $v$ of fixed slot count has every coordinate numerator absolute value and positive denominator at most $L \ge 1$.
Then $\cT_v$ (and hence $W_{\beta,a,v}$ in~\eqref{eq:Wav-def}) admits a real-coefficient quantifier-free semialgebraic description whose total atom count, formula length, polynomial degree, and dense real-coefficient slot count are all bounded by $(L+1)^{O(1)}$.
\end{corollary}

\begin{proof}
Clear the fixed number of denominators in each vector $v_j$ separately; if any $v_j \notin W_0$ or any nonzero $\tilde v_j$ satisfies $q(\tilde v_j) \le 0$ then $\cT_v = \emptyset$ immediately, while $v_j = 0$ imposes no constraint.
For each remaining nonzero $\tilde v_j \in W_0$, since the tensor constructions and polarizations are fixed, $0 < q(\tilde v_j) \le (1+L)^C$ for a fixed $C$.
Applying \Cref{thm:mixed-hodge-deg}(ii) with $H = (1+L)^C$ gives a closed algebraic subvariety $Z_H \subset \cV_j$ of total projective-closure degree $D_0 \le (1+L)^{O(1)}$ in a fixed embedding $\cV_j \hookrightarrow \PP^M$.

We recall that any reduced closed projective set $X = \bigcup_i X_i \subset \PP^M$ of total degree $D_0 = \sum_i \deg X_i$ is cut out set-theoretically by homogeneous polynomials of degree at most $D_0$: for any $p \in \PP^M \setminus X$ and each component $X_i$ of dimension $d_i$, choose a linear subspace $\Pi_0 \subset \PP^M$ of dimension $M - d_i - 2$ disjoint from the cone $C(p, X_i)$ (if $d_i = M-1$, $X_i$ is already a hypersurface of degree $\deg X_i$); projection from $\Pi_0$ maps $X_i$ finitely onto a hypersurface $Y_i \subset \PP^{d_i+1}$ of degree $\le \deg X_i$ not containing $\pi_{\Pi_0}(p)$, so pulling back the defining equation of $Y_i$ separates $p$ from $X_i$.
Multiplying these separating forms across all $i$ and padding by a linear form nonvanishing at $p$ gives a degree-$D_0$ homogeneous polynomial vanishing on $X$ and nonvanishing at $p$.
Taking a basis of the vector space $I_{D_0}(X)$ of degree-$D_0$ homogeneous polynomials vanishing on $X$ gives at most $\binom{D_0 + M}{M} = (1+L)^{O(1)}$ equations defining $X$ set-theoretically.

Restricting $Z_H$ to the fixed semialgebraic open patch $O$ via the fixed affine coordinate charts gives a semialgebraic set $Z_H|_O$ of complexity $(1+L)^{O(1)}$.
Because the flat Betti marking $c(b)^{-1}w \in W_0\mathbb{V}_\Z$ is locally constant on $Z_H|_O$, the graph $G_j$ of $b \mapsto c_j(b)\tilde v_j$ on $\{b \in O : c_j(b)\tilde v_j \in F^0_j(b)\}$ is a union of connected components of $Z_H|_O$.
Applying fixed-dimension CAD with Thom derivative-closure before each projection step (\cite[Theorems~2.4, 2.17, and~2.27]{Basu14}, detailed in \Cref{subsec:poly-triv} below) decomposes $Z_H|_O$ into $(1+L)^{O(1)}$ connected semialgebraic cells, each cut out by a quantifier-free formula of complexity $(1+L)^{O(1)}$.
Taking the union over the cells belonging to $G_j$, substituting $w_j := \sigma_j \tilde v_j$ directly into the quantifier-free description of $G_j$ (avoiding any extra projection), and intersecting over the fixed number of tensor slots $j$ and with $C_\beta$ yields the required $(1+L)^{O(1)}$ quantifier-free description of $\cT_v$ and $W_{\beta,a,v}$.
\end{proof}

\subsection{Polynomial-Complexity Marked Trivialization and Homology Test}\label{subsec:poly-triv}

We next prove that the relative $\F_2$-homology predicate~\eqref{eq:hom-test} has polynomial semialgebraic complexity for any fixed-dimension semialgebraic family of description budget $D \ge 2$ (simultaneously bounding the number of marked sets, total atom count, formula length, and maximum polynomial degree; fixed quantifier blocks are eliminated first via~\cite[Theorem~2.27]{Basu14}).
Here $D^{O(1)}$ hides exponents depending only on the fixed parameter and fiber dimensions.

\paragraph{Thom-encoded single-cell CAD of polynomial size.}
We first record the quantifier-free single-cell CAD bound used both here and in \Cref{subsec:proof-approx}.
Given a family $\cP \subset \R[x_1,\dots,x_k]$ of $s$ polynomials of degree at most $d$ in fixed dimension $k$ ($s,d \le D$), augment $\cP$ with all partial derivatives $\partial_{x_k}^j f$ ($f \in \cP$, $1 \le j \le \deg_{x_k} f$) to obtain a $\partial_{x_k}$-closed family $\cP^*$ of size $O(sd)$.
By~\cite[Theorem~2.17]{Basu14}, at most $(sd)^{O_k(1)}$ complete sign vectors $\sigma \in \{-1,0,+1\}^{\cP^*}$ are realized in $\R^k$.
For any realized sign vector $\sigma$ and base point $x' \in \R^{k-1}$, put $R(\sigma, x') := \{x_k \in \R : \sgn(g(x', x_k)) = \sigma(g)\ \forall g \in \cP^*\}$.
By Thom's Lemma, $R(\sigma, x')$ is always empty, a singleton, or an open interval, and crucially which of the latter two occurs depends \emph{only on $\sigma$}:
\begin{itemize}
  \item \emph{Case~A (Section):} Some $g \in \cP^*$ has $\sigma(g) = 0$ and $\sigma(\partial_{x_k}^j g) \neq 0$ for some $j \ge 1$. Taking the \emph{minimal} $j_0 \ge 1$ with $\sigma(\partial_{x_k}^{j_0} g) \neq 0$ and setting $m := j_0 - 1 \ge 0$ yields $h := \partial_{x_k}^m g \in \cP^*$ with $\sigma(h) = 0$ and $\sigma(\partial_{x_k} h) = \sigma(\partial_{x_k}^{j_0} g) \neq 0$, so $R(\sigma, x')$ is always a singleton (when nonempty) and a \emph{simple root} of $h(x',\cdot)$.
  \item \emph{Case~B (Open band):} Every $g \in \cP^*$ with $\sigma(g) = 0$ has $\sigma(\partial_{x_k}^j g) = 0$ for all $j \ge 1$. Then every such $g(x', \cdot) \equiv 0$ identically whenever $R(\sigma, x') \neq \emptyset$, while all remaining polynomials in $\cP^*$ satisfy strict inequalities, so $R(\sigma, x')$ is always a nonempty open interval (when nonempty).
\end{itemize}
Eliminating the fixed-variable formulas $\exists x_k\,(x_k \in R(\sigma, x'))$ and $\exists x_k, y_k\,(x_k \in R(\sigma_1, x') \land y_k \in R(\sigma_2, x') \land x_k < y_k)$ via~\cite[Theorem~2.27]{Basu14} produces a base polynomial family $\cP_{\mathrm{base}} \subset \R[x_1,\dots,x_{k-1}]$ of size and degree $D^{O(1)}$.
Recursing down to dimension $0$ decomposes $\R^k$ into $D^{O(1)}$ connected smooth semialgebraic cells (in fact, Nash cells): over any base cell $B$, for each Case~A section $\xi_\sigma : B \to \R$ defined by $h = \partial_{x_k}^m g$, constancy of all $\sigma(\partial_{x_k}^j h)$ fixes the exact $x_k$-degree $e \ge 1$ of $h(x',\cdot)$ with nonvanishing leading coefficient (giving local boundedness of roots), and by the closed form of Thom's Lemma applied to $\{h, \partial_{x_k} h, \dots, \partial_{x_k}^e h\}$, any cluster point of $\xi_\sigma(x'_n)$ as $x'_n \to x'_0 \in B$ lies in the same connected weak-sign set as $\xi_\sigma(x'_0)$ and hence equals $\xi_\sigma(x'_0)$ (as $h(x'_0,\cdot) \not\equiv 0$); thus $\xi_\sigma$ is continuous on $B$, and since $\partial_{x_k} h \neq 0$, real-analytic on $B$ by the analytic implicit function theorem, while every Case~B band is bounded by continuous Case~A sections or $\pm\infty$.
Each cell is described without quantifiers by its base-cell sign vector together with $\sigma$, in size and degree $D^{O(1)}$.

\begin{lemma}[Polynomial-Complexity Marked Semialgebraic Trivialization]\label{lem:poly-triv}
Let $P_{\mathrm{par}} \subseteq \R^k$ be a semialgebraic parameter domain, and let $X_1(a), \dots, X_s(a) \subseteq [-1,1]^m$ be semialgebraic marked subsets (not required to be closed) whose joint description budget is at most $D \ge 2$.
Then $P_{\mathrm{par}}$ can be partitioned into $D^{O(1)}$ path-connected semialgebraic pieces, each admitting a quantifier-free real-coefficient description of size and degree $D^{O(1)}$, such that over each piece $P$, the cube $[-1,1]^m$ together with all marked sets $X_1(a),\dots,X_s(a)$ is simultaneously topologically trivialized by a fiberwise homeomorphism compatible with every $X_i(a)$, with a reference simplicial complex of $D^{O(1)}$ simplices.
\end{lemma}

\begin{proof}
We prove by induction on $m \ge 0$ the stronger statement that each piece $P$ admits a finite simplicial complex $L$ of size $D^{O(1)}$ and a joint homeomorphism $\Psi : P \times |L| \xrightarrow{\sim} P \times [-1,1]^m$ over $P$ (writing $\Psi(a,x) = (a, \psi_a(x))$) such that for each open simplex $\sigma^\circ$ of $L$ and each $i$, either $\psi_a(\sigma^\circ) \subseteq X_i(a)$ for all $a \in P$ or $\psi_a(\sigma^\circ) \cap X_i(a) = \emptyset$ for all $a \in P$.
The base case $m = 0$ is Thom-encoded CAD of $P_{\mathrm{par}}$ adapted to the atomic polynomials defining $P_{\mathrm{par}}$ and the fiber conditions $0 \in X_1(a), \dots, X_s(a)$.

Assume $m \ge 1$, and write fiber coordinates as $(z,t) \in \R^{m-1} \times \R$.
First partition $P_{\mathrm{par}}$ into $D^{O(1)}$ CAD cells $P_0$ according to which atomic polynomials $f(a,z,t)$ vanish identically on the fiber $\R^m$ (using a CAD of the coefficient space in $a$); on each piece $P_0$, delete identically vanishing polynomials and record their truth values, keeping the original cube $[-1,1]^m$ as an additional marked set.
Increase $D$ if necessary so all retained polynomials have total degree $\le D$ in $(z,t)$.

\paragraph{Step 1: Coordinate shearing.}
Apply the polynomial shear
\[
  z_i = y_i + t^{(D+1)^i} \qquad (1 \le i \le m-1).
\]
For every monomial $z^\alpha t^j$ of total degree $\le D$ ($0 \le \alpha_i, j \le D$), its highest $t$-exponent $j + \sum_{i=1}^{m-1} \alpha_i (D+1)^i$ is uniquely determined by base-$(D+1)$ expansion.
Hence for every retained polynomial $f$ that is non-identically-zero in $(z,t)$ at $a \in P_0$, the sheared polynomial $\tilde f(a,y,t)$ has a $y$-independent nonzero leading $t$-coefficient at every $a \in P_0$.
Similarly, the sheared cube-boundary polynomials $y_i + t^{(D+1)^i} \pm 1$ and $t \pm 1$ have leading $t$-coefficient $1 \neq 0$.
Thus every polynomial in the sheared family $\cF$ is non-identically-zero in $t$ for \emph{all} $(a,y) \in P_0 \times \R^{m-1}$.
The image of $[-1,1]^m$ lies inside $[-2,2]^{m-1} \times [-1,1]$, and the sheared degrees remain $D^{O(1)}$ in fixed dimension $m$.

\paragraph{Step 2: Vertical stacking and inductive base triangulation.}
Compute a Thom-encoded CAD of $P_0 \times [-2,2]^{m-1} \times [-1,1]$ adapted to $\cF$ (with variable order $a$, then $y$, then $t$).
Over each base CAD cell $C$ in $(a,y)$-space, the real roots in $[-1,1]$ of all polynomials in $\cF$ form a finite strictly ordered list of continuous sections (including $t = \pm 1$), on which every polynomial in $\cF$ has constant sign, and between consecutive sections every polynomial in $\cF$ is nonzero of constant sign (ignoring any non-root projection sections).
Rescale $[-2,2]^{m-1}$ to $[-1,1]^{m-1}$, mark the fibers of all base CAD cells $C$, and apply the induction hypothesis in dimension $m-1$.
After refining the parameter pieces by one further CAD (retaining $D^{O(1)}$ complexity), each piece $P$ is a CAD cell (hence path-connected and locally connected) equipped with a finite simplicial complex $L$ of size $D^{O(1)}$ and a joint homeomorphism $\psi : P \times |L| \xrightarrow{\sim} P \times [-2,2]^{m-1}$ over $P$ such that each $P \times \sigma^\circ$ maps into a single base CAD cell $C_\sigma$.

\paragraph{Step 3: Unique continuous extension to closed simplices.}
Pull back the strictly ordered real-root sections over $C_\sigma$ to $P \times \sigma^\circ$.
We claim each pulled-back section $g(a,b)$ extends uniquely and continuously to $P \times \overline{\sigma}$.
Given $(a_0, b_0) \in P \times \partial\sigma$, take nested connected neighborhoods $U_j \times (B(b_0, 1/j) \cap \sigma^\circ)$ shrinking to $(a_0, b_0)$ (using local connectedness of the CAD cell $P$).
The closures of the $g$-images of these connected sets form a nested sequence of nonempty compact connected intervals in $[-1,1]$, so their intersection is a compact connected set $I_0 \subseteq [-1,1]$.
By continuity of coefficients and of $\psi$, every point of $I_0$ is a root of $F(a_0, \psi_{a_0}(b_0), \cdot) = 0$ where $F = \prod_{f \in \cF} f$; because every $f \in \cF$ is non-identically-zero in $t$ everywhere on $P_0 \times \R^{m-1}$, this root set is finite, forcing $I_0$ to be a singleton.
Compactness gives continuity of the extension on $P \times \overline{\sigma}$.
Over any proper open face $\tau^\circ \subset \partial\sigma$, the extended section must coincide at each point with one of the strictly ordered sections over $C_\tau$; by continuity and connectedness of $P \times \tau^\circ$, its index among the sections over $C_\tau$ is independent of $a \in P$.

\paragraph{Step 4: Closed-piece cone models and compatible gluing.}
For each open simplex $\sigma^\circ$ of $L$, define the \emph{pieces} $C_\alpha(a)$ to be the pulled-back root graphs and the open bands between consecutive root graphs over $\sigma^\circ$.
By Step~3, the boundary $\overline{C_\alpha(a)} \setminus C_\alpha(a)$ is a union of strictly lower-dimensional pieces $C_\beta(a)$ (including any extra sections and sub-bands appearing between the boundary limits of a band on a proper face $\tau^\circ$), with an incidence partial order $\beta < \alpha$ independent of $a \in P$.
Let $K$ be the order complex of this poset (chains have length at most $m+1$, so $\#K = D^{O(1)}$ without enumerating over all posets).

For each piece $\alpha$ over $\sigma^\circ$, define its reference model $P_\alpha$ and fiberwise homeomorphism $\theta_{\alpha,a} : P_\alpha \xrightarrow{\sim} \overline{C_\alpha(a)}$:
\begin{itemize}
  \item If $\alpha$ is a graph piece, take $P_\alpha := \overline{\sigma}$ with center $c_\alpha := b_\sigma$ (barycenter of $\sigma$) and $\theta_{\alpha,a}(b) := (b, g(a,b))$.
  \item If $\alpha$ is a band piece bounded by extended sections $l_a \le u_a$ on $\overline{\sigma}$ (with $l_a < u_a$ on $\sigma^\circ$), define a piecewise-linear function $r_\alpha : \overline{\sigma} \to [0,1]$ on the barycentric subdivision $\operatorname{sd}(\overline{\sigma})$ by assigning $r_\alpha(b_\tau) = 0$ if $l_a = u_a$ on $\tau^\circ$ and $r_\alpha(b_\tau) = 1$ if $l_a < u_a$ on $\tau^\circ$ (independent of $a \in P$).
  Because $Z := \{b \in \overline{\sigma} : l_a(b) = u_a(b)\}$ is closed and a union of open faces, for any point $b$ in the open simplex $\operatorname{int}(\operatorname{conv}(b_{\tau_0},\dots,b_{\tau_p}))$ ($\tau_0 \subsetneq \cdots \subsetneq \tau_p$) we have $b \in \tau_p^\circ$, and $\tau_p^\circ \subseteq Z \implies \tau_j^\circ \subseteq \overline{\tau_p} \subseteq Z$ for all $j \le p$; hence $r_\alpha(b) = 0 \iff l_a(b) = u_a(b)$.
  Define the pinched model and center $c_\alpha := (b_\sigma, 0)$ by
  \[
    P_\alpha := \bigl\{(b, w) : b \in \overline{\sigma},\ |w| \le r_\alpha(b)\bigr\}, \qquad
    \theta_{\alpha,a}(b,w) := \biggl(b,\ \frac{l_a(b)+u_a(b)}{2} + \frac{u_a(b)-l_a(b)}{2}\frac{w}{r_\alpha(b)}\biggr)
  \]
  (taking the value $(b, l_a(b))$ when $r_\alpha(b) = 0$).
  Squeezing gives joint continuity of $(a, b, w) \mapsto (a, \theta_{\alpha,a}(b,w))$; since $P_\alpha$ is compact and each $\theta_{\alpha,a}$ is bijective, its inverse is also jointly continuous.
\end{itemize}
Every positive-dimensional model $P_\alpha$ is star-shaped from $c_\alpha$: on each radial segment $[b_\sigma, b_1]$ ($b_1 \in \partial\sigma$), $r_\alpha$ decreases affinely from $1$ to $r_\alpha(b_1) \ge 0$ (as $\operatorname{sd}(\overline{\sigma})$ is a cone from $b_\sigma$), while $|w|$ increases linearly from $0$ along any ray from $c_\alpha$, so every ray from $c_\alpha$ in the affine hull of $P_\alpha$ hits the relative boundary $\partial P_\alpha$ in a unique point.

We construct a joint homeomorphism $\Phi : P \times |K| \xrightarrow{\sim} P \times (|L| \times [-1,1])$ inductively on $\dim\alpha$.
For $\dim\alpha = 0$, the correspondence is immediate.
Assuming $\Phi$ is constructed on $P \times |K_{<\alpha}| \xrightarrow{\sim} \{(a,y) : y \in \overline{C_\alpha(a)} \setminus C_\alpha(a)\}$, write each point of $|K_{\le\alpha}|$ as $(1-\lambda)[\alpha] + \lambda z$ ($z \in |K_{<\alpha}|$, $0 \le \lambda \le 1$) and define
\[
  \Phi_{\alpha,a}\bigl((1-\lambda)[\alpha] + \lambda z\bigr) := \theta_{\alpha,a}\Bigl((1-\lambda)c_\alpha + \lambda\,\theta_{\alpha,a}^{-1}\bigl(\Phi_a(z)\bigr)\Bigr).
\]
Joint continuity at $\lambda = 0$ follows from compactness of $|K_{<\alpha}|$ (making $\mathrm{id}_P \times q$ a quotient map), and the star-shaped cone property makes $\Phi_{\alpha,a}$ a homeomorphism sending $|K_{\le\alpha}| \setminus |K_{<\alpha}|$ onto $C_\alpha(a)$ and matching $\Phi_a$ on $|K_{<\alpha}|$.
Gluing across all $\alpha$, composing with $\psi_a$ and the inverse shear, and restricting to the closed subcomplex corresponding to the sheared image of $[-1,1]^m$ completes the induction.
\end{proof}

\begin{corollary}[Polynomial Semialgebraic Description of the Homology Test]\label{cor:poly-homology}
Let $W \subseteq \R^n \times \R^m$ be a fixed-dimension semialgebraic set with description budget $D \ge 2$, and fix $0 \le r \le m$.
Allowing $x \in \R^n$ and test data $u = (c,\eta,\Lambda,\rho) \in \cU$ to vary, the set of $(x,u)$ for which $K_{u,x}$ in~\eqref{eq:K-Kpartial} is compact and the relative $\F_2$-homology map $(\Lambda/\rho)_*$ in~\eqref{eq:hom-test} is nonzero admits a real-coefficient quantifier-free semialgebraic description of total atom count, formula length, degree, and coefficient slot count $D^{O(1)}$.
\end{corollary}

\begin{proof}
Rescale $w := (v - c)/\eta$ so that $\widetilde K_{u,x}$ and $\widetilde K^\partial_{u,x}$ lie inside $[-1,1]^m$ with joint description budget $O(D)$.
Compactness of $\widetilde K_{u,x}$ is equivalent to closedness (a first-order condition in three fixed quantifier blocks); eliminating it via~\cite[Theorem~2.27]{Basu14} produces a quantifier-free semialgebraic parameter domain $P_{\mathrm{cpt}}$ of complexity $D^{O(1)}$.
Applying \Cref{lem:poly-triv} to $P_{\mathrm{cpt}}$ with the marked subsets $\widetilde K_{u,x}$ and $\widetilde K^\partial_{u,x}$ partitions $P_{\mathrm{cpt}}$ into $D^{O(1)}$ path-connected pieces of complexity $D^{O(1)}$.
Along any path in a piece, pulling back $\Lambda/\rho$ via the joint trivialization yields a continuous pair homotopy, so the truth value of $(\Lambda/\rho)_* \neq 0$ (or $\widetilde K_{u,x} \neq \emptyset$ for $r=0$) is constant on each piece.
Taking the union of those pieces where the test holds yields the desired $D^{O(1)}$-complexity quantifier-free formula.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:approx}}{Theorem 1.2}}\label{subsec:proof-approx}

We now assemble \Cref{cor:Tv-poly,cor:poly-homology} with a piecewise semialgebraic approximation $P_L$ and an ultraproduct uniform-moderate-radius argument to prove \Cref{thm:approx}.

\thmApprox*

\begin{proof}
By Goel's translation (\Cref{ext:goel}(ii)), every fixed formula in $\Rint$ reduces to $\Rchart \subseteq \Rper$.
Absorbing any fixed real constants into the parameter $a$ and applying \Cref{prop:param-transfer}(ii), it suffices to prove the inner approximation $D^- \subseteq S_a$ with $D^- \cap F_N = S_a \cap F_N$ for a fixed parameter-free formula $\varphi(a,x)$ in $\Rper$ and algebraic parameters $a \in \cA_N^\ell$.
Write $\varphi(a,x)$ in the fixed finite-branch normal form~\eqref{eq:normal-form} with branch carriers $W_{\beta,a,v}$ in~\eqref{eq:Wav-def} and comparison residual $\Delta_\beta(y) := \Psi_\beta(y) - I = c_\beta(b)^{-1}\sigma - I$.

\paragraph{Step 1: Piecewise semialgebraic approximation $P_L$ on bounded charts $U_L$.}
Fix an integer $L \ge 2$ and set $\eps := 2^{-L}$.
Inside the extended open chart domain $O_{\beta,\mathrm{ext}}$ of each branch $\beta$ (which retains analytic extension margin past any closed box faces in $C_\beta$), define the semialgebraic domain $U_{\beta,L}$ by requiring all coordinates, inverses of nonzero normal coordinates $\zeta_j$, inverses of chart algebraic denominators, inverses of local \'etale Jacobian minors, and inverse frame coordinates to have modulus at most $2^L$, and requiring every positive real $4$-cover Kummer coordinate $s$ to satisfy $2^{-L} \le s \le 2^L$.

We construct a piecewise semialgebraic matrix function $P_{\beta,L}$ on $U_{\beta,L}$ satisfying
\begin{equation}\label{eq:PL-approx}
  \bigl\|P_{\beta,L}(y) - \Delta_\beta(y)\bigr\| \le \eps \qquad \text{for all } y \in U_{\beta,L},
\end{equation}
whose graph $\Gamma_{\beta,L}(y, M)$ has atom count, degree, and real-coefficient slot count $L^{O(1)}$.
On each branch, $c_\beta^{-1}$ is a fixed algebraic expression in regularized inverse matrices, algebraic transitions, and surviving complex or real Kummer logarithms, while the nilpotent matrix exponential is a polynomial of fixed degree.
For each regularized inverse matrix, Cauchy's estimate on a finite cover by sub-boxes inside the extension margin gives a Taylor polynomial of degree $O(c_1 L)$ achieving accuracy $2^{-c_1 L}$ for any pre-chosen constant $c_1 > 0$.
For each complex logarithm $\log \zeta_j$ (and similarly for $\log s$), partition $|\zeta_j| \in [2^{-L}, 2^L]$ into $2L$ disjoint half-open dyadic shells $[2^k, 2^{k+1})$ ($-L \le k \le L-2$) and $[2^{L-1}, 2^L]$; rescaling by $2^{-k}$ maps each shell into a fixed compact annular sector inside the analyticity margin, which is covered by finitely many boxes admitting degree-$O(c_1 L)$ Taylor approximations, and rescaling back adds only $k\log 2$ plus a fixed branch constant.
Since all denominators and inverses are bounded by $2^L$ and the number of algebraic operations is fixed, error amplification is at most $2^{O(L)}$; taking $c_1$ sufficiently large yields~\eqref{eq:PL-approx}.
Taking the Cartesian product over the fixed number of logarithm slots preserves $L^{O(1)}$ complexity, and algebraic chart transitions enter through a fixed-dimension semialgebraic graph relation.
No continuity of $P_{\beta,L}$ across dyadic shell boundaries is required.

\paragraph{Step 2: A finite soundness test $D_L(a)$ of complexity $L^{O(1)}$.}
Enumerate all branches $\beta$ of~\eqref{eq:normal-form}, all rational tensor lists $v$ of fixed slot count whose coordinate numerator absolute values and positive denominators are at most $L$, and all coordinate projections $R : \R^M \to \R^r$ selecting $r \in \{0,\dots,m_\beta\}$ realified scalar rows of $\Delta_\beta$ (total count $L^{O(1)}$).
Using the Euclidean norm in realified coordinates (extended Hermitianly to complexified coordinates, while $R$ extends $\C$-linearly to $R_\C$), we have $\|R\| = \|R_\C\| \le 1$.

Define $D_L(a) \subseteq \R^n$ to be the set of all $x \in \R^n$ for which there exist $(\beta, v, R)$, an affine map $\Lambda : \R^{m_\beta} \to \R^r$, a center $z \in \R^{m_\beta}$, and radii $\eta > 0$, $\rho > 8\eps$, $\delta > 8\eps$ satisfying:
\begin{enumerate}[label=\textup{(S\arabic*)}]
  \item For every $m \in M_{\beta,v}(\C)$, if $\|m - I\| \le \delta$ and $R_\C(m - I) = 0$, then $m = I$.
  \item Putting
  \[
    K := \bigl\{y \in W_{\beta,a,v}(x) \cap U_{\beta,L} : \|y - z\| \le \eta,\ \|\Lambda(y)\| \le \rho\bigr\}, \qquad
    K^\partial := K \cap \{\|\Lambda(y)\| = \rho\},
  \]
  the set $K$ is compact and the relative $\F_2$-homology map $(\Lambda/\rho)_* : H_r(K, K^\partial; \F_2) \to H_r(\overline{\BB}^r, \Sph^{r-1}; \F_2)$ is nonzero (for $r = 0$, $K$ is nonempty and compact, with $\Lambda \equiv 0$, $\rho = 1$).
  \item Every $y \in K$ satisfies
  \begin{equation}\label{eq:PL-cert}
    \|P_{\beta,L}(y)\| \le \frac{\delta}{2}, \qquad \|R P_{\beta,L}(y) - \Lambda(y)\| \le \frac{\rho}{2}.
  \end{equation}
\end{enumerate}
Let us check the semialgebraic complexity of $D_L(a)$: by \Cref{cor:Tv-poly}, $W_{\beta,a,v} \cap U_{\beta,L}$ has description budget $L^{O(1)}$, so by \Cref{cor:poly-homology}, condition \textup{(S2)} admits a quantifier-free real-coefficient description of complexity $L^{O(1)}$.
Conditions \textup{(S1)} (written over $\R$ via real/imaginary parts of $m \in M_{\beta,v}(\C)$ and an inverse matrix variable $\tilde m$ with $m\tilde m = I$) and \textup{(S3)} (written using the graph $\Gamma_{\beta,L}(y, M)$ and $\forall y, M$) are fixed-dimension first-order real algebraic formulas of complexity $L^{O(1)}$.
Eliminating the universal blocks of \textup{(S1)} and \textup{(S3)} together with the existential block $(z,\eta,\Lambda,\rho,\delta)$ (a two-block $\exists\forall$ elimination) separately for each $(\beta, v, R)$ via~\cite[Theorem~2.27]{Basu14} and taking the union over the $L^{O(1)}$ choices shows that $D_L(a)$ has a quantifier-free real-coefficient description of complexity $L^{O(1)}$.

\paragraph{Step 3: Global soundness ($D_L(a) \subseteq S_a$ for every real $x$).}
Suppose $x \in D_L(a)$ is certified by $(\beta, v, R, z, \eta, \Lambda, \rho, \delta)$.
For every $y \in K$, \eqref{eq:PL-approx}, \eqref{eq:PL-cert}, and $\delta, \rho > 8\eps$ give
\[
  \|\Delta_\beta(y)\| \le \frac{\delta}{2} + \eps < \frac{5}{8}\delta < \delta, \qquad
  \|R\Delta_\beta(y) - \Lambda(y)\| \le \frac{\rho}{2} + \eps < \frac{5}{8}\rho < \rho.
\]
Crucially, both $\Lambda/\rho$ and $R\Delta_\beta/\rho$ are \emph{continuous} on the compact set $K$ (discontinuity of $P_{\beta,L}$ does not affect them).
When $r = 0$, picking any $y \in K \neq \emptyset$ gives $\Psi_\beta(y) \in M_{\beta,v}(\C)$ by~\eqref{eq:psi-in-Mv} and $\|\Psi_\beta(y) - I\| < \delta$, so \textup{(S1)} yields $\Psi_\beta(y) = I$ and hence $x \in S_a$.
When $r \ge 1$, on $K^\partial$ we have $\|\Lambda(y)/\rho\| = 1$ and $\|R\Delta_\beta(y)/\rho - \Lambda(y)/\rho\| < 5/8$, so the straight-line homotopy between $\Lambda/\rho$ and $R\Delta_\beta/\rho$ stays at norm $\ge 3/8 > 0$ on $K^\partial$.
By \textup{(S2)} and the homology argument of \Cref{lem:homology-criterion} Step~2, $R\Delta_\beta$ must vanish at some $y \in K$.
At that point, $\Psi_\beta(y) \in M_{\beta,v}(\C)$, $\|\Psi_\beta(y) - I\| < \delta$, and $R(\Psi_\beta(y) - I) = 0$; hence \textup{(S1)} forces $\Psi_\beta(y) = I$, giving $x \in S_a$ by~\eqref{eq:normal-form}.
Thus $D_L(a) \subseteq S_a$ holds for all $a \in \R^\ell$ and all $L \ge 2$.

\paragraph{Step 4: Completeness ($S_a \cap F_N \subseteq D_{N^c}(a)$) via uniform moderate radii.}
We prove that there exists a constant $c = c(\varphi) \ge 1$ such that $S_a \cap F_N \subseteq D_{N^c}(a)$ for all $N \ge 2$ and $a \in \cA_N^\ell$.
Suppose not: for every $j \ge 1$, choose $N_j \ge 2$, $a_j \in \cA_{N_j}^\ell$, and $x_j \in S_{a_j} \cap F_{N_j}$ such that $x_j \notin D_{N_j^j}(a_j)$.
Pass to the ultrapower $\R^*$ with infinite scale $u := L := [N_j^j]$; then $N = [N_j] \in \sD$, $\eps = 2^{-L} \in \fm$, and every moderate positive quantity $M \in \cO$ satisfies $M \ll 2^L$ and $M^{-1} \gg 2^{-L} = \eps$.

Run the exact construction in the proof of \Cref{lem:short-table} at scale $u$ to obtain a branch $\beta$, a real on-graph gap point $q = (a, x, y_0)$, its conjugation-invariant smooth low locus $Y$, a rational tensor list $v$ with numerators and denominators in $\sD$ (hence $\le L$, so $v$ is included in the enumeration of Step~2), the stabilizer $M_v = M_X$, and a rank-$r$ coordinate projection $R$ ($r = \dim_\C M_v$) such that $F := R\Delta_\beta$ satisfies
\[
  F(y_0) = 0, \qquad dF_{y_0}(T_{y_0} Y_\R) = \R^r, \qquad R_\C : \Lie(M_v)_\C \xrightarrow{\sim} \C^r.
\]
We now verify that every geometric radius needed to pass \textup{(S1)--(S3)} has a moderate inverse:
\begin{enumerate}
  \item \emph{Moderate isolation radius $\delta$ for \textup{(S1)}:}
  Because $R_\C$ is an isomorphism on $\Lie(M_v)_\C$, \textup{(S1)} holds for some internal $\delta_0 > 0$.
  Adjoining an inverse matrix variable $\tilde m$ ($m\tilde m = I$), the group $M_v(\C)$ is cut out by polynomial equations of fixed degree whose coefficients are polynomials in the denominator-cleared integer entries $\vec c$ of $v$.
  Consider the single standard parametric RCF formula $\Theta(\delta; \vec c)$ expressing \textup{(S1)} over $\R$.
  By standard Tarski--Seidenberg quantifier elimination, $\Theta(\delta; \vec c)$ is equivalent to a fixed Boolean combination of sign conditions on finitely many standard integer polynomials $Q_i(\delta; \vec c) \in \Z[\delta, \vec c]$.
  Substituting the low integer parameters $\vec c \in \sD$ yields univariate integer polynomials $Q_i(\delta) \in \Z^*[\delta]$ of standard degree and coefficients in $\sD$.
  By Cauchy's root lower bound, every nonzero real root of every non-identically-zero $Q_i$ has inverse in $\sD \subset \cO$.
  Since $\Theta(\delta; \vec c)$ holds on $(0, \delta_0)$, it holds up to the smallest positive root $\alpha$ of all non-identically-zero $Q_i$ (or on all of $(0,\infty)$ if none exists); setting $\delta := \min(1, \alpha/2)$ (or $\delta := 1$) gives $\delta^{-1} \in \cO$ satisfying \textup{(S1)} without touching any real coefficients of $W_{\beta,a,v}$.

  \item \emph{Moderate transverse disk $h(t)$ inside $W_{\beta,a,v}(x)$:}
  Extend $\Delta_\beta$ and $F = R\Delta_\beta$ holomorphically in local real algebraic implicit coordinates $\xi = \pi_\xi(y)$ around $y_0$ to an ambient ball of moderate inverse radius with uniformly moderate first and second derivatives (\Cref{lem:real-lifting} Step~3); call this ambient extension $\widetilde\Delta_\beta$, and define the ambient affine map $\Lambda(y) := dF_{\xi(y_0)}(\pi_\xi(y) - \xi(y_0))$ on $\R^{m_\beta}$ (so $\|\pi_\xi(y) - \xi(y_0)\| \le \|y - y_0\|$).
  Because $a, x$ are low algebraic numbers ($[\Q(a,x):\Q] \le N^{\ell+n} \in \sD$), substituting $(a,x)$ into the real low defining equations of $Y$ produces low real pivot equations $P_0(y) = 0$ cutting out $Y \cap \{(a,x) \text{ fixed}\}$ smoothly at $y_0$.
  Moreover, $dF_{y_0} = R\Omega(q)$ is a low rational expression evaluated at the gap point $q$, so adjoining the $r$ rows of $\Lambda$ and complementary coordinate rows to $dP_0(y_0)$ yields a nonsingular square matrix whose inverse is moderate.
  By the frozen-derivative quantitative implicit function theorem (exactly as in \Cref{lem:real-lifting} Step~3), we obtain a real-analytic (complex-analytic) section $h(t)$ on a ball around $0 \in \R^r$ of moderate inverse radius, with $h(0) = y_0$, $\Lambda(h(t)) = t$, and moderate Lipschitz constant.
  By the identity theorem on this connected ball, $h(t)$ lies in $Y$ (so all equalities of $C_\beta$ hold along $h$), and both the Hodge condition $c_j(b)v_j \in F^0_j(b)$ (expressed globally on the chart by vanishing of all $(d_0+1)\times(d_0+1)$ minors of $[M_j(b) \mid c_j(b)v_j]$ in the fixed algebraic de Rham frame) and $\sigma_j v_j = c_j(b)v_j$ extend analytically from the real germ $(Y_\R, y_0)$ to the whole disk.
  All strict inequalities of $C_\beta$ and $b \in O_\beta$ hold at $y_0$ with non-negligible margin (by the gap at $q$), hence persist on a smaller moderate-inverse ball; thus the entire disk lies inside $W_{\beta,a,v}(x)$.

  \item \emph{Relative closedness inside $U_{\beta,L}$:}
  Every bounded quantity defining $U_{\beta,L}$ is moderate at $y_0$, so on a moderate-inverse closed ball $\overline{B}(y_0, r_1)$ around $y_0$ all such quantities remain moderate (hence $\ll 2^L$, placing $\overline{B}(y_0, r_1) \subset U_{\beta,L}$), all strict inequalities of $C_\beta$ and $O_\beta$ hold everywhere on $\overline{B}(y_0, r_1)$, and $\widetilde\Delta_\beta(y) = \Delta_\beta(y)$ for every $y \in W_{\beta,a,v}(x) \cap \overline{B}(y_0, r_1)$ (by uniqueness of the local algebraic implicit branch inside $\overline{B}(y_0, r_1)$).
  Because all remaining constraints defining $W_{\beta,a,v}(x)$ on $\overline{B}(y_0, r_1)$ are closed equations, $W_{\beta,a,v}(x) \cap \overline{B}(y_0, r_1)$ is compact.
\end{enumerate}

Choose a single moderate number $B \ge 2$ dominating all inverse radii above (including $r_1^{-1}$), $\delta^{-1}$, the Lipschitz constant of $h$, and the first- and second-derivative bounds of $\widetilde\Delta_\beta$ and $R\widetilde\Delta_\beta$ on $\overline{B}(y_0, r_1)$ (absorbing fixed dimensional constants).
Set
\[
  z := y_0, \qquad \rho := \frac{1}{100 B^5}, \qquad \eta := 2B\rho = \frac{1}{50 B^4}
\]
(keeping $\rho = 1$ with $\eta = \frac{1}{50 B^4}$ when $r = 0$, as stipulated in \textup{(S2)}).
Then $\rho < B^{-1}$, $\eta < B^{-1} \le r_1$, and for all $t \in \overline{\BB}^r$, $\|h(\rho t) - y_0\| \le B\rho < \eta$ and $\Lambda(h(\rho t)) = \rho t$, so $s(t) := h(\rho t)$ maps $(\overline{\BB}^r, \Sph^{r-1})$ continuously into $(K, K^\partial)$ as a right inverse of $\Lambda/\rho$.
For every $y \in K \subseteq \overline{B}(y_0, \eta)$, Taylor's theorem for $\widetilde\Delta_\beta$ on the convex ball $\overline{B}(y_0, \eta)$ gives
\[
  \|\Delta_\beta(y)\| \le B\eta = \frac{1}{50 B^3} \le \frac{1}{200 B} < \frac{\delta}{4}, \qquad
  \|R\Delta_\beta(y) - \Lambda(y)\| \le B\eta^2 = \frac{1}{25 B^2}\rho \le \frac{\rho}{100} < \frac{\rho}{4}.
\]
Since $\delta^{-1}, \rho^{-1} \in \cO$ and $\eps = 2^{-L} \in \fm$, we have $\delta > 8\eps$, $\rho > 8\eps$, and combining with~\eqref{eq:PL-approx} gives $\|P_{\beta,L}(y)\| \le \frac{\delta}{4} + \eps < \frac{\delta}{2}$ and $\|RP_{\beta,L}(y) - \Lambda(y)\| \le \frac{\rho}{4} + \eps < \frac{\rho}{2}$, verifying \textup{(S3)}.
All of these conditions---compactness of $K$, existence of the continuous right inverse $s : (\overline{\BB}^r, \Sph^{r-1}) \to (K, K^\partial)$ of $\Lambda/\rho$ (or $y_0 \in K$ when $r = 0$), \textup{(S1)}, and \textup{(S3)}---are internal first-order statements in the superstructure ultrapower.
Transferring via \L o\'s's theorem yields for $\cU$-almost every $j$ an ordinary witness for $x_j$ satisfying \textup{(S1)}, \textup{(S3)}, compactness of $K_j$, and a continuous right inverse $s_j$ of $\Lambda_j/\rho_j$; applying $H_r(-;\F_2)$ in ordinary $\R$ gives $(\Lambda_j/\rho_j)_* \circ (s_j)_* = \mathrm{id}_{\F_2}$, hence \textup{(S2)}.
Thus $x_j \in D_{N_j^j}(a_j)$, contradicting our counterexample choice.
This completes the proof of~\eqref{eq:sandwich-intro}.

\paragraph{Step 5: Smooth Nash-cell covering.}
Apply the Thom-encoded CAD of \Cref{subsec:poly-triv} to the polynomials defining $D^-$.
As proved in \Cref{subsec:poly-triv}, this partitions $D^-$ into $N^{O_S(1)}$ pairwise disjoint connected smooth Nash cells, each contained entirely in $D^- \subseteq S_a$ and admitting a real-coefficient quantifier-free description of complexity $N^{O_S(1)}$.
Setting $N := \lceil 2 + d(1+\log_2 H)\rceil$ via~\eqref{eq:height-to-AN} yields the stated covering of all real algebraic points of $S_a$ of coordinatewise degree $\le d$ and Weil height $\le H$.
\end{proof}

\section{Mixed Shimura Uniformizations and Arbitrary Fixed-Genus Riemann Theta Functions}\label{sec:shimura-theta}

In this section we extend our counting and semialgebraic approximation theorems to uniformizations of arbitrary connected mixed Shimura varieties (\Cref{subsec:shimura-unif}, completing the proof of \Cref{thm:wilkie}) and then recover the unnormalized Riemann theta function $\Theta(z,\tau)$ of arbitrary fixed genus $g \ge 1$ inside $\Rper$ via a double-path-integral construction (\Cref{subsec:theta-proof}, proving \Cref{thm:theta}).

\subsection{A Definability Criterion for Mixed Shimura Uniformizations}\label{subsec:shimura-unif}

Let $\pi : \cX^+ \to S(\C)$ be the uniformization of a connected component of a mixed Shimura variety, equipped with its canonical semialgebraic realization inside a complex Hodge-flag orbit $\cX^+ \hookrightarrow \check{\cX}$ following~\cite[Propositions~2.6 and~6.8]{OAI26} and~\cite[\S4]{Gao17}, where $S$ is presented via a fixed algebraic atlas or projective embedding over $\Qbar$.
We establish the following proposition, which completes the proof of \Cref{thm:wilkie}.

\begin{proposition}[Definability of Restricted Mixed Shimura Uniformizations in $\Rper$]\label{prop:shimura-unif}
Let $\pi : \cX^+ \to S(\C)$ be as above, and let $p : S' \to S$ be a finite smooth neat congruence cover (so that the induced effective quotient deck group $\overline{\Gamma'}$ acts freely on $\cX^+$ with $\pi' : \cX^+ \to S'(\C) = \overline{\Gamma'}\backslash \cX^+$ and all local monodromies around a strict normal-crossing boundary of a smooth compactification $\overline{S'}$ are unipotent).
\begin{enumerate}
  \item There exist finitely many semialgebraic open patches $O_i \subset S'(\C)$ covering $S'(\C)$ together with continuous local lifts $s_i : O_i \to \cX^+$, each definable in $\Rper$ (with real parameters).
  Their images cover $S'(\C)$, and the restriction of $\pi'$ (hence of $\pi$) to $\bigcup_i s_i(O_i)$ is definable in $\Rper$.
  \item For any subset $F \subseteq \cX^+$ that is semialgebraic (or definable in $\Rper$), if $\pi|_F$ is definable in $\Ranexp$, then $\pi|_F$ is definable in $\Rper$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take the canonical admissible variation of mixed Hodge structure over $S'$ from~\cite[Proposition~2.6]{OAI26} together with its effective path-geometric presentation from~\cite[Proposition~6.8]{OAI26}.
In a flat Betti marking on a simply connected patch, the Hodge filtration together with the fixed weight filtration determines the point of $\check{\cX}$ via Deligne's splitting on the faithful representation (\cite[p.~10]{OAI26}).
The algebraic group action on the flag variety is algebraic, the complex flag orbit $\check{\cX}$ is locally closed~\cite[\S4, Remark~4.2]{Gao17}, and on the connected component $\cX^+$, the stabilizer of a basepoint $x_0$ in $P(\R)^+ U(\C)$ is connected (maximal compact subgroups of connected reductive groups are connected and contain all finite central subgroups, while $W(\R)U(\C) \cap F^0 P(\C) = \{1\}$), so $\cX^+ \hookrightarrow \check{\cX}$ is an open immersion transferring semialgebraic coordinates on $\cX^+$ algebraically to flag coordinates.

Choose a smooth projective compactification $\overline{S'} \supset S'$ with strict normal-crossing boundary (unipotent local monodromies by neatness of $S'$).
Following~\cite[\S6.2]{OAI26} and~\cite[\S5]{Goel26-Int}, cover a neighborhood of the boundary by finitely many algebraic \'etale polydiscs equipped with local algebraic de Rham frames and bounded-argument punctured sectors with extension margins, and cover the interior by finitely many ordinary compact charts; refine if necessary so that every patch $O_i \subset S'(\C)$ is open, semialgebraic, and simply connected.
On each $O_i$, the unregularized comparison matrix $c(b) = C_{\reg}(\zeta)\exp\bigl(\sum_{j} \frac{\log\zeta_j}{2\pi i} N_j\bigr)$ is definable in $\Rper$ (using the regularized chart $C_{\reg}$ on its compact polydisc, the global real logarithm for $\re\log\zeta_j = \log|\zeta_j| \to -\infty$, and restricted $\arctan$ for the bounded argument $\arg\zeta_j$).
Because the algebraic Hodge filtration $F_{\dR}^\bullet(b)$ is algebraic in the local de Rham frame, the map
\[
  b \longmapsto c(b)^{-1} F_{\dR}^\bullet(b)
\]
is definable in $\Rper$ on $O_i$.
Adjusting the flat Betti marking by a constant rational matrix so that it agrees with a single chosen local lift at one point of $O_i$ yields a continuous local lift $s_i : O_i \to \cX^+$ definable in $\Rper$.
Setting $E := \bigcup_i s_i(O_i)$, we have $\operatorname{graph}(\pi'|_E) = \bigcup_i \{(s_i(b), b) : b \in O_i\}$ (since $x = s_i(b')$ forces $b' = \pi'(x)$), proving (i).

For (ii), suppose $F \subseteq \cX^+$ is semialgebraic (or $\Rper$-definable) and $\pi|_F$ is $\Ranexp$-definable.
Because $p : S' \to S$ is a finite algebraic morphism, the pullback $\{(x,b) \in F \times S'(\C) : p(b) = \pi(x)\}$ is a finite-fiber $\Ranexp$-definable family over $F$; applying Hardt trivialization (\cite[Theorem~5.22]{Coste00}) in $\Ranexp$ and refining into finitely many connected pieces shows that the continuous lift $\pi'|_F$ selects a single discrete sheet on each piece and is therefore $\Ranexp$-definable.
For each patch $O_i$, the $\Ranexp$-definable set $F_i := F \cap (\pi')^{-1}(O_i)$ has finitely many connected components $C_{i,1},\dots,C_{i,m_i}$ by o-minimality of $\Ranexp$.
On each $C_{i,j}$, both $x$ and $s_i(\pi'(x))$ are continuous lifts of $\pi'(x) \in O_i$ along the free Galois covering $\pi' : \cX^+ \to \overline{\Gamma'}\backslash \cX^+$, so the unique deck transformation $\gamma(x) \in \overline{\Gamma'}$ satisfying $x = \gamma(x)\cdot s_i(\pi'(x))$ is locally constant, hence equal to a single constant $\gamma_{i,j} \in \overline{\Gamma'}$ on all of $C_{i,j}$.
Collecting this finite set $\mathcal{I} = \{(i, \gamma_{i,j})\}$ of pairs, we claim
\[
  \operatorname{graph}(\pi'|_F) = \bigcup_{(i,\gamma) \in \mathcal{I}} \bigl\{(x,b) \in F \times O_i : x = \gamma \cdot s_i(b)\bigr\}.
\]
The left-to-right inclusion holds by construction; conversely, if $x = \gamma\cdot s_i(b)$ with $b \in O_i$, then $\pi'(x) = \pi'(\gamma\cdot s_i(b)) = \pi'(s_i(b)) = b$.
Since each fixed deck transformation $\gamma \in \overline{\Gamma'}$ acts semialgebraically on $\cX^+$, the right-hand side is definable in $\Rper$ (without needing to define the components $C_{i,j}$ inside $\Rper$).
Composing with the finite algebraic map $p : S' \to S$ shows that $\pi|_F$ is definable in $\Rper$.
\end{proof}

\begin{proof}[Completion of the Proof of \Cref{thm:wilkie}]
By \Cref{prop:shimura-unif}(ii), every restricted mixed Shimura uniformization $\pi_j|_{F_j}$ in the statement of \Cref{thm:wilkie} is definable in $\Rper$ (with real parameters).
Therefore every fixed definable family in the expanded structure is already a fixed definable family in $\Rper$, so both~\eqref{eq:wilkie-intro} and~\eqref{eq:sandwich-intro} follow from \Cref{subsec:wilkie-proof} and \Cref{thm:approx}.
\end{proof}

\begin{remark}[Scope of fundamental sets]\label{rem:shimura-domains}
By~\cite[\S4.1]{Gao20} and~\cite{PS13}, for Kuga-type mixed Shimura varieties (including the universal principally polarized abelian variety over the Siegel upper half-space with bounded real Betti coordinates and finitely many $\Sp_{2g}(\Z)$-translates), the standard fundamental sets $F$ are semialgebraic and $\pi|_F$ is $\Ranexp$-definable, hence directly covered by \Cref{prop:shimura-unif}(ii).
For more general mixed Shimura fundamental sets discussed in~\cite[\S10.1]{Gao17}, if a domain $F$ is known only to be $\Ranexp$-definable (not semialgebraic or $\Rper$-definable), \Cref{prop:shimura-unif}(i) still supplies an $\Rper$-definable covering domain $\bigcup_i s_i(O_i)$, while \Cref{prop:shimura-unif}(ii) requires $F$ itself to be definable in $\Rper$.
\end{remark}

\subsection{Proof of \texorpdfstring{\Cref{thm:theta}}{Theorem 1.5}: Unnormalized Riemann Theta Functions}\label{subsec:theta-proof}

We now prove \Cref{thm:theta} for any fixed genus $g \ge 1$ and $K > 0$.
Write $\cR := \Rper$ (augmented with the parametric semialgebraic integral relations of $\Rint$, all definable in $\Rper$ by \Cref{ext:goel}(ii)) and $\cR^+ := \Ranexp$.
Let $\tau = \tau^t = X + iY \in \fH_g$, and let $\fF_g \subset \fH_g$ be the closed semialgebraic Siegel fundamental set~\cite[Definitions~3.7, 3.10 and Facts~3.11, 3.12]{PS13}.

\thmTheta*

\begin{proof}
We divide the proof into five steps: uniformization and transformation laws, algebraization of the theta divisor, theta constant, and Hessian difference, double-path-integral recovery when $\Theta(0,\tau) \neq 0$, elimination of the theta-null divisor via vertical shifts, and extension to variable bounded real characteristics and fixed-order derivatives.

\paragraph{Step 1: Level-$8$ universal family and symplectic transformations.}
Let $\mathcal{A} \to S$ be the universal principally polarized $g$-dimensional abelian variety over the fine moduli space $S$ of principal level-$8$ structure, corresponding to the normal congruence subgroup $\Gamma(8) \trianglelefteq \Sp_{2g}(\Z)$, with uniformization
\[
  s = s(\tau) \in S(\C), \qquad P = u_\tau(z) \in \cA_s(\C) = \C^g / (\Z^g + \tau\Z^g),
\]
following~\cite[\S\S2.1--2.2, \S4.1]{Gao20} (multiplying the real Betti coordinates by $8$ if the period lattice is normalized as $8\Z^{2g}$).
For any $\gamma = \begin{pmatrix} A & B_0 \\ C & D \end{pmatrix} \in \Sp_{2g}(\Z)$ (so $\gamma^t J \gamma = \gamma J \gamma^t = J$ with $J = \binom{0\ I}{-I\ 0}$), put
\[
  \tau' := \gamma\tau = (A\tau + B_0)(C\tau + D)^{-1}, \qquad T := (C\tau + D)^{-t}, \qquad z' := T z.
\]
From the symplectic identities $AD^t - B_0 C^t = I$ and $C D^t = D C^t$, we have $(A - \tau' C)(C\tau + D)^t = A\tau C^t + AD^t - (A\tau + B_0)C^t = I$, hence $T = A - \tau' C$ and $T\tau = A\tau - \tau' C\tau = \tau' D - B_0$.
Writing $z = u + \tau v$ and $z' = u' + \tau' v'$ in column coordinates gives~\cite[Fact~3.5, Remark~3.6]{PS13}:
\begin{equation}\label{eq:symp-uv}
  \begin{pmatrix} u' \\ v' \end{pmatrix} = \begin{pmatrix} A & -B_0 \\ -C & D \end{pmatrix} \begin{pmatrix} u \\ v \end{pmatrix}.
\end{equation}
Because $\Gamma(8) \trianglelefteq \Sp_{2g}(\Z)$ is normal, every $\gamma \in \Sp_{2g}(\Z)$ induces an algebraic automorphism $\sigma_\gamma : (\cA, S) \xrightarrow{\sim} (\cA, S)$ satisfying $\sigma_\gamma(s(\tau), u_\tau(z)) = (s(\gamma\tau), u_{\gamma\tau}(Tz))$.
Since $(s, u_\tau)$ is $\cR^+$-definable on $D_{K'}$~\cite{PS13,Gao20}, composing with $\sigma_\gamma$ makes $(s, u_\tau)$ $\cR^+$-definable on every $\gamma$-translate $\gamma(D_{K'})$ as well; by \Cref{prop:shimura-unif}(ii), $(s, u_\tau)$ is definable in $\cR$ on $D_{K'}$ and on any fixed finite collection of $\Sp_{2g}(\Z)$-translates $\gamma(D_{K'})$ (for any fixed $K' > K$, which we enlarge slightly whenever differentiating in $z$ on the boundary of $D_K$).

Cover $S$ by finitely many Zariski open subsets $U$ carrying an algebraic frame $\omega$ of relative invariant $1$-forms on $\cA_U \to U$, and define the invertible $g \times g$ matrix $B(\tau)$ by
\[
  u_\tau^* \omega = B(\tau)\,dz.
\]
Differentiating the uniformization map $z \mapsto u_\tau(z)$ at $z = 0$ shows that $B(\tau)$ is definable in $\cR$ on $D_{K'}$ and any fixed finite collection of $\Sp_{2g}(\Z)$-translates.
For $\gamma \in \Gamma(8)$, fine moduli gives $u_{\tau'}(Tz) = u_\tau(z)$, hence $B(\tau')\,T = B(\tau)$ and therefore
\begin{equation}\label{eq:detB-trans}
  \det B(\tau') = \det B(\tau)\cdot \det(C\tau + D).
\end{equation}

Recall the quasi-periodicity of $\Theta$~\cite[\S21.3]{DLMF} (verified by completing the square in $k \mapsto k+n$):
\begin{equation}\label{eq:theta-quasi}
  \Theta(z + m + \tau n, \tau) = e^{-\pi i n^t \tau n - 2\pi i n^t z}\,\Theta(z,\tau) \qquad (m, n \in \Z^g),
\end{equation}
and the integral symplectic transformation law~\cite[(21.5.9)]{DLMF}~\cite[Lemma~2.6]{Benoist22}: for every $\gamma \in \Gamma(8)$, the zero characteristic is preserved modulo $\Z^{2g}$, giving
\begin{equation}\label{eq:theta-gamma8}
  \Theta(Tz, \tau') = \kappa_\gamma\,\det(C\tau + D)^{1/2}\,e^{\pi i z^t (C\tau + D)^{-1} C z}\,\Theta(z,\tau), \qquad \kappa_\gamma^8 = 1.
\end{equation}
For general $\gamma \in \Sp_{2g}(\Z)$, the same formula holds with $\Theta(z,\tau)$ on the right replaced by $\Theta\begin{bmatrix}\alpha_\gamma\\ \beta_\gamma\end{bmatrix}(z,\tau)$ for a fixed half-integer characteristic $(\alpha_\gamma, \beta_\gamma) \in \{0,1/2\}^{2g}$ and a constant $\kappa'_\gamma \neq 0$.
In $\cR^+ = \Ranexp$, $\Theta\begin{bmatrix}\alpha\\ \beta\end{bmatrix}|_{D_{K'}}$ and all its partial derivatives are definable for every fixed characteristic $(\alpha,\beta)$ (\cite[Corollary~7.6]{PS13}; a complete self-contained proof on $D_{K'}$ is supplied in \Cref{app:theta-def}).
Since $\fF_g$ and finitely many $\Sp_{2g}(\Z)$-translates $\gamma_1\fF_g,\dots,\gamma_N\fF_g$ cover $S(\C) = \Gamma(8)\backslash \fH_g$, and $[0,1]^{2g}$ covers every fiber $\cA_s(\C)$ (with linear coordinate change~\eqref{eq:symp-uv} keeping Betti coordinates uniformly bounded), any well-defined analytic object on $\cA$ or $S$ whose pullback to these finitely many representatives is $\cR^+$-definable has an $\cR^+$-definable graph on the quotient, and is therefore algebraic whenever it is closed complex-analytic by Definable Chow~\cite[Theorem~2.2]{MPT19}.

\paragraph{Step 2: Algebraicity of the theta divisor $\cD$, theta constant $q(\tau)$, and Hessian difference $J(P)$.}
By~\eqref{eq:theta-quasi}, the zero locus of $\Theta$ descends to a closed complex-analytic divisor $\cD \subset \cA$.
On each finite coset representative $\gamma_j(D_{K'})$, vanishing of $\Theta(Tz,\gamma_j\tau)$ is equivalent to vanishing of $\Theta\begin{bmatrix}\alpha_j\\ \beta_j\end{bmatrix}(z,\tau)$ (since $\det(C\tau+D)$ and the exponential factor never vanish), which is $\cR^+$-definable.
By Definable Chow, $\cD \subset \cA$ is a closed algebraic subvariety, proper in every fiber $\cA_s$ because the $k=0$ Fourier coefficient of $\Theta(\cdot,\tau)$ is $1$.

Set $q(\tau) := \Theta(0,\tau)$.
Combining~\eqref{eq:detB-trans} and~\eqref{eq:theta-gamma8} at $z = 0$ shows that
\[
  s(\tau) \longmapsto \frac{q(\tau)^8}{\det B(\tau)^4}
\]
descends to a single-valued holomorphic function on each algebraic-frame open $U \subset S$.
On each coset representative $\gamma_j(\fF_g) \cap s^{-1}(U)$, it is expressed in terms of $\Theta\begin{bmatrix}\alpha_j\\ \beta_j\end{bmatrix}(0,\tau)^8$, $\det(C\tau+D)^4$, and $\det B(\gamma_j\tau)^4$ (definable in $\cR \subseteq \cR^+$ by Step~1), hence is $\cR^+$-definable; its graph in $U \times \A^1$ is closed complex-analytic and thus algebraic by Definable Chow.
Pulling back via the $\cR$-definable uniformization $s(\tau)$ shows that $q(\tau)^8$ is definable in $\cR$ on any fixed finite union of $\Sp_{2g}(\Z)$-translates of $\fF_g$.
In particular, let $V := \bigcup\{\gamma\fF_g : \gamma \in \Sp_{2g}(\Z),\ \gamma\fF_g \cap \fF_g \neq \emptyset\}$.
By~\cite[Fact~3.12]{PS13}, this union is finite, and by local finiteness of $\{\gamma\fF_g\}$ covering $\fH_g$, $V$ contains an open neighborhood $V^\circ$ of $\fF_g$ in $\fH_g$.
Because $q^8$ is chart-independent, its algebraic descriptions on $U$ glue globally on $V$, making $q^8|_V$ definable in $\cR$.
Taking eighth roots defines a finite-fiber definable family over $V$; applying Hardt trivialization (\cite[Theorem~5.22]{Coste00}) and refining into connected pieces shows that the continuous branch $q|_V$ is definable in $\cR$ (including where roots coalesce at $q = 0$).
Since $V^\circ \supset \fF_g$ is open, all partial derivatives $\partial_{\tau_{ij}} q$ on $\fF_g$ (including boundary edges of $\fF_g$) are definable in $\cR$.

Where $\Theta(z,\tau) \neq 0$, define the complex Hessian matrix $H(z,\tau) := \nabla_z^2 \log\Theta(z,\tau)$ (independent of local logarithm branch).
Because $\Theta$ is even in $z$, we have $\nabla_z \Theta(0,\tau) = 0$.
Differentiating the Fourier series term-by-term on compact subsets of $\fH_g$ (noting that symmetric variation of $\tau_{ij} = \tau_{ji}$ doubles the off-diagonal derivative of $k^t \tau k$) gives the heat equations
\begin{equation}\label{eq:heat}
  \partial_{z_i}^2 \Theta = 4\pi i\,\partial_{\tau_{ii}}\Theta, \qquad
  \partial_{z_i}\partial_{z_j}\Theta = 2\pi i\,\partial_{\tau_{ij}}\Theta \quad (i < j),
\end{equation}
and hence, wherever $q(\tau) \neq 0$,
\[
  H_{ij}(0,\tau) = \begin{cases}
    4\pi i\,\partial_{\tau_{ii}} q(\tau)/q(\tau), & i = j, \\
    2\pi i\,\partial_{\tau_{ij}} q(\tau)/q(\tau), & i < j.
  \end{cases}
\]
Thus $H(0,\tau)$ is definable in $\cR$ on $\{\tau \in \fF_g : q(\tau) \neq 0\}$.

Next, by~\eqref{eq:theta-quasi}, $H(z,\tau)$ is periodic in $z \in \Z^g + \tau\Z^g$.
Taking $\nabla_z^2 \log$ of~\eqref{eq:theta-gamma8} gives $T^t H(Tz, \tau') T = 2\pi i (C\tau+D)^{-1} C + H(z,\tau)$; subtracting the identity at $z = 0$ cancels the $z$-independent quadratic term $2\pi i (C\tau+D)^{-1} C$ and yields
\[
  T^t\bigl(H(Tz, \tau') - H(0,\tau')\bigr)T = H(z,\tau) - H(0,\tau) \qquad (\gamma \in \Gamma(8)).
\]
Using $B(\tau')T = B(\tau)$, the matrix
\[
  J(P) := B(\tau)^{-t}\bigl(H(z,\tau) - H(0,\tau)\bigr)B(\tau)^{-1}
\]
descends to a single-valued holomorphic matrix function on the Zariski open $\cU' := \cA_U \setminus (\cD \cup \pi^{-1}(Z_0))$, where $Z_0 := \{s \in S : 0_s \in \cD_s\}$ is the algebraic theta-null divisor.
On each general coset representative $\gamma_j(D_{K'})$, the quadratic term cancels identically upon taking the difference of $\nabla_z^2 \log \Theta\begin{bmatrix}\alpha_j\\ \beta_j\end{bmatrix}$ at $z$ and $0$, and $\Theta\begin{bmatrix}\alpha_j\\ \beta_j\end{bmatrix}(0,\tau) \neq 0$ holds on $\cU'$ (since $q(\gamma_j\tau) \neq 0$).
Hence $J$ is $\cR^+$-definable with closed complex-analytic graph in $\cU' \times \A^{g^2}$, so $J$ is algebraic by Definable Chow.
Consequently, for fixed $\tau$ with $q(\tau) \neq 0$, the $1$-form column and matrix function on $\cA_s \setminus \cD_s$,
\[
  \alpha := B(\tau)^{-1}\omega, \qquad \cH(P) := H(0,\tau) + B(\tau)^t J(P) B(\tau),
\]
are \emph{semialgebraic} in $P \in \cA_s \setminus \cD_s$, with coefficients definable in $\cR$ as functions of $\tau$, and satisfy $u_\tau^*\alpha = dz$ and $u_\tau^*\cH = H(z,\tau)$.

\paragraph{Step 3: Double-path-integral recovery when $q(\tau) \neq 0$.}
Assume $q(\tau) \neq 0$.
If $P = u_\tau(z) \in \cD_s$, then $\Theta(z,\tau) = 0$.
Assume $P \notin \cD_s$.
Because $\cA_s$ is a connected complex manifold and $\cD_s$ is a proper closed analytic subvariety, $\cA_s \setminus \cD_s$ is path-connected: inside any local holomorphic coordinate ball around $a \notin \cD_s$, the local defining function of $\cD_s$ cannot vanish identically on the complex line joining $a$ to $b$, so its zeros on the segment are discrete and bypassed by finitely many small detours.
Applying compatible Hardt trivialization (\cite[Theorem~5.22]{Coste00}) inside the pure real closed field to the semialgebraic family of fibers $\cA_s \setminus \cD_s$ marked with $(0_s, P)$ (selecting one fixed semialgebraic path from $0_{s_0}$ to $P_0$ in each reference fiber, constant when $0_s = P$) yields a uniformly chosen continuous piecewise-semialgebraic path $\lambda : [0,1] \to \cA_s \setminus \cD_s$ with $\lambda(0) = 0_s$ and $\lambda(1) = P$.

Let $w : [0,1] \to \C^g$ be the continuous lift of $\lambda$ starting at $w(0) = 0$ (the lift $w$ need not be selected in $\cR$).
On the finitely many $C^1$ monotone subintervals of $[0,1]$ (outside the finitely many breakpoints and chart switches, where we set the integrand to $0$ by semialgebraic conditions so every point has a unique real value matching \Cref{def:languages}(i)), define
\begin{equation}\label{eq:double-int}
  A(t) := \alpha_{\lambda(t)}(\lambda'(t)), \qquad
  W := \int_0^1 A(t)\,dt, \qquad
  I := \int_{0 < s' < t < 1} A(t)^t\,\cH(\lambda(s'))\,A(s')\,ds'\,dt.
\end{equation}
Cover the compact path $\lambda([0,1])$ by finitely many local coordinate charts with margin; on each $C^1$ subinterval, each coordinate of $\lambda$ is monotone and bounded, so $\lambda' \in L^1([0,1])$ (even at semialgebraic vertical tangents), while $\alpha$ and $\cH$ are bounded on the compact path $\lambda([0,1]) \subset \cA_s \setminus \cD_s$.
Thus both integrals in~\eqref{eq:double-int} converge absolutely, and by piecewise fundamental theorem of calculus (monotone/dominated convergence on each subinterval), $\dot w(t) = A(t)$ a.e.\ and $W = w(1) \in \C^g$.
Viewing the $\tau$-dependent coefficients of $\alpha, \cH$ together with $(s, P)$ as independent real parameters, the integrands and domains of the real and imaginary parts of $W$ and $I$ are purely semialgebraic; substituting back their $\cR$-definable values shows that $W$ and $I$ are definable in $\cR$.

Because $u_\tau(W) = \lambda(1) = P = u_\tau(z)$, we have $W = z + m + \tau n$ for unique $m, n \in \Z^g$, recovered linearly without integer quantification via
\[
  n = Y^{-1}\im(W - z), \qquad m = \re(W - z) - Xn.
\]
Along $w(t)$, the holomorphic gradient $L(t) := \nabla_z \log\Theta(w(t),\tau)$ satisfies $L(0) = 0$ (by evenness) and $\dot L(t) = H(w(t),\tau)\dot w(t) = \cH(\lambda(t)) A(t)$ a.e., so $L(t) = \int_0^t \cH(\lambda(s'))A(s')\,ds'$.
Differentiating $f(t) := \Theta(w(t),\tau)\exp\bigl(-\int_0^t A(u)^t L(u)\,du\bigr)$ gives $\dot f(t) = 0$ a.e.\ with $f$ continuous, hence $f(1) = f(0) = q(\tau)$, i.e., $e^I = \Theta(W,\tau)/q(\tau)$.
Substituting~\eqref{eq:theta-quasi} gives
\begin{equation}\label{eq:theta-recovery}
  \frac{\Theta(z,\tau)}{q(\tau)} = \exp(E), \qquad E := I + \pi i n^t \tau n + 2\pi i n^t z.
\end{equation}
Both $\re E$ and $\im E$ are already definable in $\cR$ on $\Omega_0 := \{(z,\tau) \in D_K : q(\tau) \neq 0,\ \Theta(z,\tau) \neq 0\}$.
Inside the larger o-minimal structure $\cR^+ = \Ranexp$, the left-hand side $\Theta(z,\tau)/q(\tau)$ is definable (\Cref{app:theta-def}), and the principal argument $\Arg \in (-\pi, \pi]$ is definable via piecewise $\arctan$.
Therefore the $\cR^+$-definable function
\[
  (z,\tau) \longmapsto \im E(z,\tau) - \Arg\bigl(\Theta(z,\tau)/q(\tau)\bigr)
\]
takes values in $2\pi\Z$ on $\Omega_0$.
By o-minimality of $\cR^+$, its image is a finite subset of $2\pi\Z$, yielding a uniform constant $M > 0$ such that $|\im E(z,\tau)| \le M$ on all of $\Omega_0$ (uniformly up to the cusp and up to the divisors $\cD$ and $q = 0$).
Returning to $\cR$, $\exp(\re E)$ is evaluated by global real $\exp$, while $\cos(\im E)$ and $\sin(\im E)$ on $[-M, M]$ are definable in $\cR$ via $\arctan x = \int_0^x (1+t^2)^{-1}\,dt$, inversion on $[-\pi/4, \pi/4]$, and finitely many double-angle steps.
Hence $\Theta(z,\tau) = q(\tau)\exp(E)$ is definable in $\cR$ on $\{(z,\tau) \in D_K : q(\tau) \neq 0\}$.

\paragraph{Step 4: Handling the theta-null divisor $q(\tau) = 0$ via vertical shifts.}
For any $\tau = X + iY \in \fF_g$ and any real $r \ge 0$, set $\tau_r := \tau + i r I_g = X + i(Y + r I_g)$.
We claim $\tau_r \in \fF_g$.
Indeed, in Minkowski's reduction conditions~\cite[Definition~3.7]{PS13}: for every $a \in \Z^g$ with $\gcd(a_i,\dots,a_g) = 1$, we have $\|a\|^2 \ge 1$ and hence $a^t (Y + rI_g) a - (Y + rI_g)_{ii} = (a^t Y a - Y_{ii}) + r(\|a\|^2 - 1) \ge 0$, while off-diagonal entries $(Y+rI_g)_{i,i+1} = Y_{i,i+1}$ and all real parts $X_{ij}$ are unchanged.
For the determinant inequalities $|\det(C\tau_r + D)| \ge 1$ ($\gamma \in \Sp_{2g}(\Z)$), put $R := (C\tau + D)^{-1} C$.
Because $CD^t = DC^t$, $R$ is symmetric ($R^t = R$, so $R = (\overline{R})^*$).
By the resolvent identity,
\[
  R - \overline{R} = (C\tau+D)^{-1}\bigl((C\overline{\tau}+D) - (C\tau+D)\bigr)(C\overline{\tau}+D)^{-1}C = (C\tau+D)^{-1}(-2i CY)\overline{R} = -2i R Y \overline{R},
\]
so $\im R = -RY\overline{R}$.
For every $v \in \C^g$, $v^*(RY\overline{R})v = (\overline{R}v)^* Y (\overline{R}v) \ge 0$ (as $Y > 0$), so $\im R \le 0$ as a Hermitian matrix.
Now $C\tau_r + D = (C\tau + D)(I_g + i r R)$; writing $R = A_R + i B_R$ ($A_R, B_R$ real symmetric, $B_R \le 0$), the Hermitian part of $M := I_g + i r R$ is $\frac{1}{2}(M + M^*) = I_g - r B_R \ge I_g$.
For every unit vector $v \in \C^g$, $\|Mv\| \ge \re\langle Mv, v\rangle \ge 1$, so every singular value of $M$ is at least $1$, yielding $|\det(I_g + i r R)| \ge 1$ and hence $|\det(C\tau_r + D)| \ge |\det(C\tau + D)| \ge 1$.
Thus $\tau_r \in \fF_g$ for all $r \ge 0$.

For fixed $\tau \in \fF_g$, the function $r \mapsto q(\tau_r)$ is real-analytic on $(-\lambda_{\min}(Y), +\infty) \supset [0,\infty)$ and satisfies $\lim_{r\to+\infty} q(\tau_r) = 1$, so $q(\tau_r) \neq 0$ on $(0,\delta)$ for some $\delta > 0$.
Setting $z_r := u + \tau_r v$ gives $(z_r, \tau_r) \in D_K$ for all $r \ge 0$, and
\[
  \Theta(z,\tau) = \lim_{r \downarrow 0} \Theta(z_r, \tau_r),
\]
which is first-order definable in $\cR$ from Step~3, extending $\cR$-definability to all of $D_K$.

\paragraph{Step 5: Variable bounded real characteristics, derivatives, and counting/approximation.}
For variable real characteristics $a, b \in [-K, K]^g$, the shift identity~\cite[\S21.2]{DLMF} reads
\[
  \Theta\begin{bmatrix}a\\ b\end{bmatrix}(z,\tau)
  = \exp\bigl(\pi i (a^t \tau a + 2a^t(z+b))\bigr)\,\Theta(z + \tau a + b, \tau).
\]
Here $z + \tau a + b = (u+b) + \tau(v+a)$ lies in $D_{2K}$, while on $D_K$ we have $|X_{ij}| \le 1/2$ and $\|\re z\|_\infty = \|u + Xv\|_\infty \le (1 + g/2)K$, so the imaginary part $\pi(a^t X a + 2a^t(\re z + b))$ of the prefactor exponent is uniformly bounded on $[-K,K]^{2g} \times D_K$, while its real part is evaluated by global $\exp$.
Thus $\Theta\begin{bmatrix}a\\ b\end{bmatrix}$ is $\cR$-definable with $a,b$ as free variables.
Partial derivatives in $z$ of any pre-fixed finite order are first-order definable in $\cR$ by enlarging $K$ slightly, and partial derivatives in $\tau$ reduce to $z$-derivatives via the heat equations~\eqref{eq:heat}, which hold term-by-term for arbitrary real characteristics $a,b \in \R^g$.
Finally, since all of these functions are definable in $\Rper$ (with real parameters), expanding $\Rint$ or $\Rper$ by finitely many of them (across finitely many fixed genera) and mixed Shimura uniformizations (\Cref{prop:shimura-unif}) yields a structure whose definable families are all definable in $\Rper$, hence inherit both \Cref{thm:approx} and \Cref{thm:wilkie}.
\end{proof}

\section{Polynomial Bit-Time Decision, Constructive Listing, and Circuits}\label{sec:algorithms}

This section proves \Cref{thm:algo}.
In \Cref{subsec:poly-decision}, we combine the lifting engine of \Cref{sec:lifting} with fixed-center ordinary period approximation and off-boundary Taylor truncation to prove \Cref{thm:algo}(i) directly for both $\Rint$ and $\Rchart$.
In \Cref{subsec:constructive-listing}, we make the finite homology-exception sets $E_{\beta,a,v,r}$ parameter-free definable in $\Rchart$, extract their algebraic coordinates via binary search and Kannan--Lenstra--Lov\'asz reconstruction, and prove \Cref{thm:algo}(ii).
In \Cref{subsec:variable-length}, we establish the single-cell CAD construction for variable-length lists and prove \Cref{thm:algo}(iii).

\subsection{Fixed-Formula Polynomial Bit-Time Decision and Rational Interpolation}\label{subsec:poly-decision}

We prove \Cref{thm:algo}(i) directly for the effective smooth-affine chart language $\Rchart$; the statement for $\Rint$ follows immediately by Goel's effective translation (\Cref{ext:goel}(ii)), which replaces each fixed integral template by a fixed parameter-free formula in $\Rchart$ keeping all numerical inputs as free variables.
Fix a parameter-free first-order formula $\varphi(x_1,\dots,x_m)$ in $\Rchart$.
Any fixed real algebraic constants appearing in the integral templates or \'etale charts are encoded as fixed existential variables (via their integer minimal polynomials and rational isolating intervals), so all polynomial atoms below have exact integer coefficients.

\paragraph{Step 1: Three uniform polynomial scale bounds.}
By \Cref{lem:log-qe}, $\varphi(x)$ is equivalent to a fixed quantifier-free formula in $L_0^* \cup \{\log\}$, where each $L_0^*$-function graph is a fixed existential $\cR_0$-formula invoking only finitely many chart functions and partial derivative orders.
Let $N \in \Z_{\ge 2}$ be a budget parameter covering the degrees and coefficient bit-lengths of a real algebraic input $x = (x_1,\dots,x_m) \in \cA_N^m$.

\begin{claim}[Uniform polynomial logarithm bound]\label{clm:log-bound}
There exists a fixed integer $c = c(\varphi) \ge 1$ such that for every $N \ge 2$ and every $x \in \cA_N^m$, every logarithm node in the fixed term tree of $\varphi(x)$ takes a real value of absolute value at most $N^c$.
\end{claim}

\begin{proof}
Suppose not: for every $j \ge 1$, pick $N_j \ge 2$ and $x^{(j)} \in \cA_{N_j}^m$ for which some logarithm node exceeds $N_j^j$ in absolute value.
In the ultrapower $\R^*$ with infinite scale $u := [N_j^j]$, we have $N = [N_j] \in \sD$ (as $N_j \ge 2$).
The algebraic input $x \in (\cA_N^m)^*$ is fixable by \Cref{rem:fix-constants}(i).
Evaluating the fixed term tree bottom-up by \Cref{lem:fixing}(ii)--(iii), every positive logarithm node output lies in $\sD$, hence has absolute value strictly less than $u = [N_j^j]$, a contradiction.
\end{proof}

Fix $c \ge 1$ from \Cref{clm:log-bound} and set $M := 2 N^c \in \Z_{\ge 1}$.
Replace every $L_0^*$-function graph in the term tree by its fixed existential $\cR_0$-formula (splitting closed-box and outside-box branches), and replace every $\log$ node $y = \log w$ by the two branches: (a) $w \le 0 \land y = 0$, and (b) $w > 0 \land v \in [1/4,4] \land t \in (-1,1) \land \log v = t \land v^M = w \land y = Mt$ (with all non-strict inequalities split into $=$ and $>$).
Putting both $\varphi(x)$ and $\neg\varphi(x)$ into disjunctive normal form produces two fixed finite lists of conjunctive branches (called \emph{$\varphi$-branches} and \emph{$\neg\varphi$-branches}, respectively), each consisting of a fixed number of real variables $v$, closed-box constraints $z \in B_g$, chart evaluations $\eta = g(z)$, polynomial equalities $E_k(x,v,\eta) = 0$, and strict inequalities $S_\ell(x,v,\eta) > 0$, all with integer coefficients of degree and bit-length $\poly_\varphi(N)$ (with $N$-dependent degree $M = 2N^c$).
For every $x \in \cA_N^m$, whichever of $\varphi(x), \neg\varphi(x)$ holds has at least one exact witness on its branch list, and the opposite branch list has none.

\begin{claim}[Feasibility margin and non-feasibility gap]\label{clm:margin-gap}
There exist fixed integers $b \ge 1$ and $d > b + 2$ depending only on $\varphi$ such that for every $N \ge 2$ and every $x \in \cA_N^m$:
\begin{enumerate}
  \item \emph{Feasibility margin:} Some branch of whichever of $\varphi(x), \neg\varphi(x)$ is true admits an exact witness $(v, \eta)$ with $|v_j| \le 2^{N^b}$ for all auxiliary variables and $S_\ell(x, v, \eta) > 2^{-N^b}$ for every strict inequality in that branch.
  \item \emph{Non-feasibility gap:} Putting $\theta := 2^{-N^b - 3}$, no branch of the opposite (false) conclusion admits an approximate witness $(v, \eta)$ with $|v_j| \le 2^{N^b + 1}$, $z \in B_g$ exact, $\eta = g(z)$ evaluated at the true chart functions, $|E_k(x,v,\eta)| \le 2^{-N^d}$ for all equalities, and $S_\ell(x,v,\eta) \ge \theta$ for all strict inequalities.
\end{enumerate}
\end{claim}

\begin{proof}
For (i), suppose for contradiction that for every $j \ge 1$ there exist $N_j \ge 2$ and $x^{(j)} \in \cA_{N_j}^m$ violating $b = j$.
Set $u := [N_j^j]$, so $N = [N_j] \in \sD$ and $M = [2 N_j^c] \in \sD$.
By \Cref{lem:fixing}(ii)--(iii), evaluating the fixed term tree bottom-up from $x$ yields lifted existential $F$-witnesses for all $L_0^*$-nodes (all auxiliary variables in $\cO$, all strict inequalities in $\cO^\times$), and at each positive $\log$-node \Cref{clm:log-bound} guarantees $|\log w| \le N^c = M/2$, so $t = (\log w)/M \in [-1/2, 1/2]$ satisfies $1 - |t| \ge 1/2 \in \cO^\times$ and $v = e^t \in [e^{-1/2}, e^{1/2}] \subset (1/4,4)$ with fixed standard margins from all endpoints, while $w \in \cO^\times$.
By \Cref{lem:fixing}(i)--(ii), all nonzero terminal comparisons lie in $\cO^\times$.
Thus in $\R^*$ one of the finitely many realized branches holds with $|v_j| < 2^u$ and $S_\ell > 2^{-u}$, contradicting \L o\'s's theorem.

For (ii), suppose for contradiction that for every $j \ge 1$ there exist $d_j \ge j$, $N_j \ge 2$, and $x^{(j)} \in \cA_{N_j}^m$ admitting an approximate false-conclusion witness at $(N_j, d_j)$.
Pass to $\R^*$ with infinite scale $u := [N_j^{d_j}]$.
Even if some $N_j$ stay bounded, $N_j \ge 2$ implies $u \ge [2^{d_j}]$ is infinite and $N = [N_j] \in \sD$ (as $N_j \le N_j^{d_j\eps}$ for $d_j \ge 1/\eps$), hence $N^b + 3, M = N^c \in \sD$.
On the branch realized $\cU$-a.e., the approximate witness satisfies $|v_j| \le 2^{N^b+1} \implies v_j \in \cO$, $|E_k| \le 2^{-u} \in \fm$, and $S_\ell \ge 2^{-N^b-3} \implies S_\ell \in \cO^\times$ (non-negligible).
Adjoining the squarefree low integer defining polynomials of $x$ and lifting by \Cref{lem:real-lifting} produces an \emph{exact} real witness $(x', v', \eta')$ for that false-conclusion branch with $x' = x$ (\Cref{rem:fix-constants}(i)), exact closed-box membership $z' \in B_g$, exact equalities $E_k = 0$, and preserved strict inequalities $S_\ell > 0$ (the auxiliary cutoff $|v_j| \le 2^{N^b+1}$ need not be preserved because it is not part of $\varphi$).
This contradicts soundness of the false-conclusion branches.
\end{proof}

\paragraph{Step 2: Deterministic $\poly(p)$-bit uniform polynomial approximation of chart functions.}
We next approximate each fixed chart function $g$ (from $\Rchart$) and any pre-fixed finite order of its partial derivatives on its compact real rational box $B_g$ to uniform error $2^{-p}$ by rational polynomials (allowing a fixed finite subdivision into rational sub-boxes) in deterministic $\poly(p)$ bit time.

\emph{Fixed ordinary period values.}
Every fixed real Kontsevich--Zagier period is computable to absolute error $2^{-p}$ in deterministic $\poly(p)$ bit time: zero is output directly; any nonzero real period equals $\pm \vol_n(K)$ for a fixed compact $(\Qbar \cap \R)$-semialgebraic set $K \subset \R^n$ by Viu-Sos~\cite[Theorem~1.1]{ViuSos15} (\Cref{ext:standard}(iii)).
Replacing each fixed real algebraic coefficient $\alpha_j$ by an existential variable with its integer minimal polynomial and rational isolating interval and applying Tarski--Seidenberg over $\Q$ yields a quantifier-free $\Q[x]$-formula $\Psi(x)$ defining the exact same set $K \subset \R^n$ in the same dimension $n$.
Enclosing $K$ in a fixed rational box $B = [-R,R]^n$ and partitioning by strict sign vectors $\sigma \in \{-1,+1\}^s$ of the non-identically-zero polynomials $f_1,\dots,f_s \in \Q[x]$ appearing in $\Psi$ writes $K$ (up to a subset of $\bigcup_i \{f_i = 0\}$ of Lebesgue measure $0$) as a disjoint union of open pieces $U_\sigma = \{x \in B : \sigma_i f_i(x) > 0\}$.
For each $\sigma$ on which $\Psi$ holds, the compact basic closed rational semialgebraic set $C_\sigma := \{x \in B : \sigma_i f_i(x) \ge 0\}$ satisfies $C_\sigma \setminus U_\sigma \subseteq \bigcup_i \{f_i = 0\}$ (measure $0$, even if $U_\sigma = \emptyset$), so $\vol_n(K) = \sum_\sigma \vol_n(C_\sigma)$.
By Lairez--Mezzarobba--Safey El Din~\cite[Theorem~1]{LMS19} (\Cref{ext:standard}(iii)), each fixed $\vol_n(C_\sigma)$ is unconditionally computable to error $2^{-p}$ in deterministic $\poly(p)$ bit time.
Fixed quotients of periods with fixed nonzero denominators follow by adding $O(1)$ guard bits.

\emph{Off-boundary rational center $a$ and total-degree Taylor truncation.}
For each regularized comparison chart $C_{\reg}(\zeta)$ of Goel~\cite[\S5]{Goel26-Int} (holomorphic on $|\zeta_i| < R_i$ with target box $|\zeta_i| \le r'_i < R_i$), choose a fixed rational complex point $a \in \Q(i)^\ell$ avoiding both the boundary divisor $\zeta_1\cdots\zeta_s = 0$ and any denominator or ramification locus of the chart's algebraic de Rham frame, and sufficiently close to $0$ so that $r'_i + |a_i| < R_i - |a_i|$ (i.e., $|a_i| < (R_i - r'_i)/2$).
Then the polydisc $\Delta(a, \rho)$ of radii $\rho_i := R_i - |a_i|$ lies inside $\Delta(0, R)$ and strictly contains the target box $\{|\zeta_i| \le r'_i\} \subseteq \overline{\Delta(a, \rho')}$ ($\rho'_i := r'_i + |a_i| < \rho_i$) with fixed geometric margin $\rho'_i/\rho_i < 1$.
Because $a$ maps via the \'etale inverse branch to a fixed algebraic point on the smooth affine base and the chart arises from cohomology of a smooth affine family with trivial coefficients (together with Kummer and Tate blocks), all entries of the unregularized comparison $C(a)$, $C(a)^{-1}$, $\log a_j$, $2\pi i$, and their inverses lie in the fraction field of fixed ordinary periods, hence are computable to $2^{-p'}$ in deterministic $\poly(p')$ bit time.

Near the nonsingular point $a$, collect into a fixed finite table $Y = (Y_1,\dots,Y_m)$ the base coordinates (including $\zeta_k$), chart denominator inverses, $\zeta_j^{-1}$ ($1 \le j \le s$), implicit \'etale Jacobian inverse, $C$, $C^{-1}$, Tate period and inverse, $\log\zeta_j$, and a primitive generator of the fixed number field $K_0$ (with zero derivative).
By implicit differentiation, matrix-inverse differentiation, $\partial_{\zeta_j}\log\zeta_j = \zeta_j^{-1}$, and the algebraic Gauss--Manin connection, every partial derivative $\partial_{\zeta_k} Y_r$ is a fixed polynomial $P_{k,r}(Y) \in \Q[Y]$, and $C_{\reg} = C\exp(-\sum \frac{\log\zeta_j}{2\pi i} N_j)$ is likewise a fixed polynomial in $Y$.
Iterating these polynomial derivations up to total degree $|\alpha| \le K = O(p+1)$ expresses each Taylor coefficient $\frac{1}{\alpha!}\partial_\zeta^\alpha C_{\reg}(a)$ as a polynomial $Q_\alpha(Y(a))$ of degree $O(K)$ in fixed dimension $m$ (hence $\poly(K)$ monomials), whose unnormalized numerator $1$-norm grows by at most $C_1 \deg Q$ per step, giving $\|Q_\alpha\|_1 \le A_0(C_2 K)^K = 2^{O(K\log K)}$ and common denominator at most $\alpha!\,d_0^K = 2^{O(K\log K)}$---all of bit-length $O(K\log K) = \poly(p)$.
Evaluating $Q_\alpha$ on $2^{-p'}$-approximations of $Y(a)$ with $p' = O(p\log p) = \poly(p)$ keeps every coefficient error below $2^{-p-1}/((K+1)^\ell B^K)$ (where $B \ge 1$ bounds $|\zeta_i - a_i|$ on the box), so the total truncation error over $|\alpha| \le K$ (using Cauchy's bound on $\Delta(a, \rho)$ for the tail $|\alpha| > K$) is at most $2^{-p}$.
Taking real and imaginary parts and substituting the real-slice affine map $\zeta(x)$ (approximating fixed real algebraic coefficients to $O(p)$ bits if needed) yields the desired rational polynomial approximation of degree, bit-length, and construction time $\poly(p)$.
The same argument handles fixed-order partial derivatives on a slightly smaller margin polydisc, as well as restricted Kummer $\log$ and $\arctan$ on finitely many sub-boxes.

\paragraph{Step 3: Decision and construction of $\psi_N$.}
Set $\eps := 2^{-N^d - 4}$; since $N \ge 2$ and $d > b + 2$, we have $N^d \ge 8 N^b$ and hence $\eps < 2^{-N^b - 3} = \theta$.
On the domain $|x_i| \le 2^{N+2}$ (which contains $\cA_N$ by Cauchy's root bound $|\alpha| \le 1 + 2^N$) and $|v_j| \le 2^{N^b+1}$, all branch polynomials have degree and coefficient bit-length $\poly(N)$ (and flattening chart evaluations as $\eta = g(z)$ ensures $g(z)$ enters linearly with derivative $1$), so choosing chart precision $p = \poly(N)$ in Step~2 yields rational polynomials $\tilde g$ satisfying $|E_k(x,v,\tilde g(z)) - E_k(x,v,g(z))| \le \eps$ and $|S_\ell(x,v,\tilde g(z)) - S_\ell(x,v,g(z))| \le \eps$ uniformly on the domain.

Form the rational-coefficient first-order RCF formula $\widetilde\Psi_N(x)$ asking whether some $\varphi$-branch admits $v$ with $|v_j| \le 2^{N^b+1}$, exact closed-box constraints $z \in B_g$, $|E_k(x,v,\tilde g(z))| \le 2\eps$, and $S_\ell(x,v,\tilde g(z)) \ge 2\theta$.
If $x \in \cA_N^m$ satisfies $\varphi(x)$, then the exact witness from \Cref{clm:margin-gap}(i) satisfies $|E_k(\tilde g)| \le \eps < 2\eps$ and $S_\ell(\tilde g) > 2^{-N^b} - \eps > 2\theta$, so $\widetilde\Psi_N(x)$ holds.
Conversely, if $x \in \cA_N^m$ satisfies $\neg\varphi(x)$ yet $\widetilde\Psi_N(x)$ held at some $v$, replacing $\tilde g(z)$ by the true values $g(z)$ (valid because $z \in B_g$ is exact) would give $|E_k(g)| \le 3\eps = \frac{3}{16}2^{-N^d} < 2^{-N^d}$ and $S_\ell(g) \ge 2\theta - \eps > \theta$, contradicting \Cref{clm:margin-gap}(ii).
Finally, $\widetilde\Psi_N(x)$ has fixed total dimension, a single existential block $\exists v$, and polynomial degree and bit-length in $N$; applying Basu~\cite[Theorem~2.27]{Basu14} (\Cref{ext:standard}(ii)) eliminates $\exists v$ in deterministic $\poly_\varphi(N)$ bit time to produce the rational quantifier-free formula $\psi_N(x)$.
To decide $\varphi(a)$ for a given real algebraic input $a$, set $N$ to cover the dense description of $a$ and evaluate $\psi_N(a)$ via fixed-dimension RCF decision on the dense encodings of $a$.
This proves \Cref{thm:algo}(i).

\subsection{Constructive Bounded-Height Point Listing}\label{subsec:constructive-listing}

We now prove \Cref{thm:algo}(ii) by combining \Cref{thm:algo}(i) with the finite homology-exception sets $E_{\beta,a,v,r}$ from \Cref{sec:hodge-homology}.

\begin{proof}[Proof of \Cref{thm:algo}(ii)]
Fix a parameter-free formula $\varphi(a,x)$ in $\cL_{\mathrm{eff}}$ ($\Rint$ or $\Rchart$, translating $\Rint$ to $\Rchart$ by \Cref{ext:goel}(ii)).
Given densely encoded real algebraic input $a$ and integer bounds $d \ge 1, H \ge 1$ (if $H < 1$, output $L = \emptyset$), choose $N \in \Z_{\ge 2}$ exceeding the dense description size of $a$, $d$, and $\lceil\log_2(2H)\rceil + 2$, so that $a \in \cA_N^\ell$, $\cB(d,H) \subseteq \cA_N$, and every $\alpha \in \cB(d,H)$ satisfies $|\alpha| \le 1 + H$.

Put $\varphi(a,x)$ into the fixed finite-branch normal form~\eqref{eq:normal-form}, where all punctured sectors around surviving boundary coordinates $\zeta_j$ and around the full-axis Kummer $4$-cover $s^4 = w, s > 0$ are chosen of angular width $< \pi/2$ (so after fixed rotations $\arg$ uses only restricted $\arctan$ on $[-1,1]$ together with $\pi = 4\arctan 1$, while $\log|\cdot|$ uses global $\log$).
Consider the family $W_{\beta,a,v}$ in~\eqref{eq:Wav-def} with $v$ treated as real variables.
We verify two claims:

\begin{enumerate}
  \item \emph{$W_{\beta,a,v}$ is parameter-free definable in $\Rchart$.}
  In~\eqref{eq:Tv-def}, $W_0$ is a fixed rational subspace, $F^0_j(b)$ is algebraic over $\Qbar$, the tensor/dual/Tate actions are fixed algebraic maps, and the unregularized comparison $c_J(\zeta') = C_{\reg}|_{\zeta_J=0}\,\exp\bigl(+\sum_{j\notin J}\frac{\log\zeta_j}{2\pi i} N_j\bigr)$ is expressed directly using the smooth-affine regularized chart $C_{\reg}$ on its compact polydisc (with its paired conjugate system), global $\log$, and restricted $\arctan$---all belonging to $\Rchart$ with no arbitrary real parameters.
  \item \emph{The exceptional set $E_{\beta,a,v,r}$ from \Cref{lem:homology-criterion} is parameter-free definable in $\Rchart$.}
  Over the parameter domain $P_0 := \{\mu = (a,v,u,x) : K_{\beta,\mu} \text{ compact}\}$, Hardt's trivialization (\cite[Theorem~5.22]{Coste00}) refined by CAD (\cite[Theorem~2.10]{Coste00}) in $\Rchart$ yields a finite partition of $P_0$ into cells $C_1(c_0),\dots,C_s(c_0)$ with reference points $\mu_j^0 \in C_j(c_0)$ and fiberwise pair-homeomorphisms $h_j : (K, K^\partial)|_{C_j(c_0)} \xrightarrow{\sim} C_j(c_0) \times (K_{\mu_j^0}, K^\partial_{\mu_j^0})$, defined with some auxiliary real parameter tuple $c_0$.
  Inductive cell validity (totality, single-valuedness, relative continuity, and strict ordering of cell-bounding functions, which guarantees path-connectedness of each $C_j(c_0)$), partitioning of $P_0$, and bijectivity and continuity of $h_j$ and $h_j^{-1}$ are all first-order properties of $(c_0, \mu_1^0,\dots,\mu_s^0)$ in $\Rchart$.
  Applying parameter-free definable choice in the o-minimal structure $\Rchart$ selects a unique parameter-free definable tuple $(c_0^*, \mu^{0*})$.
  Recording the fixed finite subset $J_{\mathrm{true}} \subseteq \{1,\dots,s\}$ of cells on which $(\Lambda/\rho)_* \neq 0$ yields a completely parameter-free $\Rchart$-formula defining $B_{\beta,a,v,u}$, and hence parameter-free $\Rchart$-formulas defining $D_{\beta,a,v}$ and $E_{\beta,a,v,r}$.
\end{enumerate}

Now enumerate all branches $\beta$, all ranks $0 \le r \le m_\beta$, and all rational tensor lists $v \in \mathcal{V}_N$ with $|p_i| \le \lfloor N^{C_0}\rfloor$ and $1 \le q_i \le \lfloor N^{C_0}\rfloor$ (total count $\poly_\varphi(N)$).
By \Cref{lem:homology-criterion}, $\#E_{\beta,a,v,r} \le C_{\beta,r}$ for a fixed constant $C_{\beta,r}$.
For each $1 \le i \le C_{\beta,r}$, the formula $\eta_{\beta,r,i}(a,v,y)$ stating ``$y$ is the $i$-th element of $E_{\beta,a,v,r}$ in lexicographic order'' is a fixed parameter-free formula in $\Rchart$.
Using \Cref{thm:algo}(i) (for $\Rchart$), test whether $\exists y\,\eta_{\beta,r,i}(a,v,y)$ holds; if so, test for each coordinate $1 \le k \le n$ whether $|y_k| \le 1+H$ (passing $1+H$ as a rational free-variable input to a fixed parameter-free $\Rchart$-formula, and discarding the point if any coordinate exceeds $1+H$).

For each surviving coordinate $y_k$:
\begin{itemize}
  \item First test $y_k = 0$ via \Cref{thm:algo}(i).
  \item Next, for $d = 1$: run binary search over $[-(1+H), 1+H]$ using dyadic midpoint comparisons (passing each dyadic midpoint $m$ as a rational free-variable input to \Cref{thm:algo}(i)) to locate $y_k$ within an interval of length $< 1/(4H^2)$ (taking $O(\log(2H))$ calls). Let $m \in \Q$ be the interval midpoint; any reduced rational $p/q$ with $\max(|p|, q) \le H$ inside the interval satisfies $|m - p/q| < 1/(8H^2) < 1/(2q^2)$, hence by Legendre's theorem appears among the $O(\log(2H))$ continued-fraction convergents of $m$.
  \item For general $d \ge 2$: test $|y_k| \le 1$ via \Cref{thm:algo}(i); let $\tilde y_k := y_k$ if $|y_k| \le 1$ and $\tilde y_k := y_k^{-1} \in (-1,1)$ if $|y_k| > 1$ (noting that $y_k \in \cB(d,H) \iff y_k^{-1} \in \cB(d,H)$ via the reciprocal minimal polynomial, and performing binary search on $y_k^{-1}$ via the division-free tests $y_k \cdot m \lessgtr 1$). Binary search gives a rational approximation to $\tilde y_k$ of bit precision $b = \poly(d, \log(2H))$ required by Kannan--Lenstra--Lov\'asz~\cite[Theorem~1.19]{KLL88} (\Cref{ext:standard}(iii)). Run KLL with its polynomial time bound; if it outputs a candidate polynomial $Q \in \Z[T]$, factor $Q$ over $\Q[T]$ (via LLL), isolate all real roots of irreducible factors of degree $\le d$ and naive height $\le H$, and reciprocate if $|y_k| > 1$.
  \item \emph{Exact equality certification:} For each candidate real algebraic number $\alpha \in \cB(d,H)$ (whose dense encoding has bit-length $\poly(d,\log(2H))$), test whether $y_k = \alpha$ using \Cref{thm:algo}(i) on the \emph{fixed-variable} formula $\chi_{\beta,r,i,k}(a,v,z) \equiv \exists y\,(\eta_{\beta,r,i}(a,v,y) \land y_k = z)$ at input $(a, v, \alpha)$ (valid because \Cref{thm:algo}(i) accepts arbitrary-degree algebraic inputs in $\cA_N$). This strictly prevents a transcendental coordinate lying close to a low-height algebraic number from passing.
\end{itemize}
Whenever all $n$ coordinates are certified as elements of $\cB(d,H)$, test membership $y \in S_a$ via \Cref{thm:algo}(i), collect $y$ into $L$, and deduplicate.
By \Cref{lem:short-table,lem:homology-criterion}, every point of $S_a^{\tr} \cap \cB(d,H)^n$ appears in some $E_{\beta,a,v,r}$ with $v \in \mathcal{V}_N$ and is therefore certified and output in $L$, while every element of $L$ is verified to lie in $S_a \cap \cB(d,H)^n$.
Total running time is $\poly_\varphi(\mathrm{size}(a), d, \log(2H))$.
\end{proof}

\subsection{Variable-Length Boolean Combinations and Bounded Quantifier Prefixes}\label{subsec:variable-length}

We prove \Cref{thm:algo}(iii) via a polynomial-size single-cell cylindrical decomposition for variable-length lists of instances from fixed atomic families.

\begin{lemma}[Single-Cell CAD for Variable-Length Lists]\label{lem:var-cad}
Fix an ambient dimension $D_0 \ge 1$ and a finite collection $\mathcal{A} = (A_j(p; z))_{j \in J}$ of parameter-free definable families in an o-minimal expansion $\cR$ of $(\R,<,+,-,\cdot)$ ($z \in \R^{D_0}$).
Given any $m \ge 1$ instances $S_i = \{z \in \R^{D_0} : A_{j_i}(p_i; z)\}$ ($1 \le i \le m$), there exists a cylindrical cell decomposition of $\R^{D_0}$ compatible with $S_1,\dots,S_m$ having at most $(m+1)^{O_{D_0,\mathcal{A}}(1)}$ cells, such that every cell $C$ and a chosen representative point $z_C \in C$ are described by one of finitely many fixed parameter-free $\cR$-formulas instantiated with at most $2(2^{D_0} - 1)$ original parameter tuples from $\{p_1,\dots,p_m\}$.
Moreover, if $\cR = \cL_{\mathrm{eff}}$ and $p_1,\dots,p_m$ are densely encoded real algebraic tuples, the full cell tree, representative formulas, and truth vector $(S_1(C),\dots,S_m(C)) \in \{0,1\}^m$ on every cell are computable in deterministic bit time $\poly_{D_0,\mathcal{A}}(m, \max_i \mathrm{size}(p_i))$.
\end{lemma}

\begin{proof}
We induct on $D_0 \ge 0$.
For $D_0 = 0$, $\R^0$ is a single cell whose truth vector is decided in $m$ calls to \Cref{thm:algo}(i) in the effective case.
For $D_0 \ge 1$, write $z = (z', t) \in \R^{D_0 - 1} \times \R$.
For each fixed family $A_j(p; z', t)$, precompute (once, independent of $m$) via o-minimal CAD (\cite[Theorem~2.10]{Coste00}) and parameter-free definable choice a finite partition of $(p, z')$-space into parameter-free definable domains $D_{j,\alpha}(p, z')$ equipped with relatively continuous ordered section functions $f_{j,\alpha,1}(p,z') < \cdots < f_{j,\alpha,b_{j,\alpha}}(p,z')$ on whose sections and open bands the truth value of $A_j$ is constant.
Form the $O((m+1)^2)$ level-$(D_0 - 1)$ predicates on $z' \in \R^{D_0 - 1}$ consisting of all domain conditions $D_{j_i,\alpha}(p_i, z')$ and all total pairwise section-comparison predicates
\[
  D_{j_i,\alpha}(p_i, z') \;\land\; D_{j_{i'},\alpha'}(p_{i'}, z') \;\land\; f_{j_i,\alpha,r}(p_i, z') \mathrel{\square} f_{j_{i'},\alpha',r'}(p_{i'}, z') \qquad (\square \in \{<, =\}),
\]
each drawn from a fixed finite list of parameter-free families using at most $2$ original parameter tuples.

Apply the induction hypothesis in dimension $D_0 - 1$.
On each resulting base cell $B \subseteq \R^{D_0 - 1}$, every instance $S_i$ lies in a single active domain $D_{j_i,\alpha(i)}(p_i, \cdot)$ (so its active sections restrict to continuous functions on $B$), and all pairwise orderings and equalities among active sections are constant on $B$.
Deduplicating equal sections and sorting them strictly on $B$ (tested at the fixed-format representative point $z_B \in B$ via \Cref{thm:algo}(i) in the effective case) stacks at most $O(m+1)$ genuine cells (sections and open bands) above $B$.
Each lifted cell is defined by $B$ together with at most two bounding sections, and its representative point extends $z_B$ by the section value, midpoint, endpoint $\pm 1$, or $0$; since level $r$ ($1 \le r \le D_0$) has $M_r = O\bigl((m+1)^{2^{D_0 - r}}\bigr)$ predicates, by induction the number of original parameter tuples referenced in any level-$k$ cell or representative is at most $\sum_{r=1}^k 2 \cdot 2^{D_0 - r} \le 2(2^{D_0}-1)$, and the total number of cells at level $k$ is $\prod_{r=1}^k O(M_r + 1) = O\bigl((m+1)^{\sum_{r=1}^k 2^{D_0 - r}}\bigr) = O\bigl((m+1)^{2^{D_0} - 2^{D_0 - k}}\bigr) = (m+1)^{O_{D_0,\mathcal{A}}(1)}$.
In the effective case, every fixed-format test at a representative point runs in polynomial bit time by \Cref{thm:algo}(i).
\end{proof}

\begin{proof}[Proof of \Cref{thm:algo}(iii)]
Order the $D_0 := n + q$ variables ($q \le q_{\max}$) with the $n$ free variables $x = (x_1,\dots,x_n)$ first and the $q$ quantified variables $y = (y_1,\dots,y_q)$ last, and apply \Cref{lem:var-cad} to the $m$ atomic instances $S_1,\dots,S_m \subseteq \R^{n+q}$.
On each leaf cell $C \subseteq \R^{n+q}$, the truth vector $(S_1(C),\dots,S_m(C)) \in \{0,1\}^m$ is constant, so evaluating the Boolean formula or circuit $\Phi$ on $C$ takes time $O(|\Phi|)$ (no DNF expansion).
Propagating truth values back from level $n+q$ to level $n$---taking $\bigvee$ over child cells for $\exists y_k$ and $\bigwedge$ over child cells for $\forall y_k$---is exact because every child cell projects surjectively onto its parent cell.
This yields a set $\cC_{\mathrm{sel}}$ of at most $(m+1)^{O_{n,q_{\max},\mathcal{A}}(1)}$ pairwise disjoint level-$n$ cells whose union equals $S \subseteq \R^n$, each belonging to a fixed finite list of parameter-free families instantiated with at most $2^{q+1}(2^n - 1) = O_{n,q_{\max}}(1)$ original parameter tuples.

Because $C \subseteq S$ implies $C^{\alg} \subseteq S^{\alg}$ for every $C \in \cC_{\mathrm{sel}}$, we have $S^{\tr} \subseteq \bigcup_{C \in \cC_{\mathrm{sel}}} C^{\tr}$.
In $\Rper$ with arbitrary real parameters, summing \Cref{thm:wilkie} over all $C \in \cC_{\mathrm{sel}}$ (noting that $\log \HW$ and $\log H_{\mathrm{naive}}$ are polynomially equivalent up to a factor of $d$ via~\eqref{eq:height-to-AN}) yields $\#(S^{\tr} \cap \Qbar^n(d,H)) \le \poly(m, d, 1+\log H)$.
Over $\cL_{\mathrm{eff}}$ with densely encoded real algebraic parameters, \Cref{lem:var-cad} constructs $\cC_{\mathrm{sel}}$ and evaluates $\Phi$ in polynomial bit time, and taking the union (deduplicated) of the outputs of \Cref{thm:algo}(ii) on each $C \in \cC_{\mathrm{sel}}$ computes $L$ with $S^{\tr} \cap \cB(d,H)^n \subseteq L \subseteq S \cap \cB(d,H)^n$ in deterministic bit time polynomial in $m$, $d$, $\log(2H)$, the parameter bit-lengths, and $|\Phi|$.
\end{proof}

\begin{remark}[Semialgebraic approximation for variable-length Boolean combinations]\label{rem:var-approx}
The exact same cell decomposition $\cC_{\mathrm{sel}}$ shows that any variable-length Boolean combination/circuit of $m$ instances from fixed atomic families in $\Rper$ (with arbitrary real parameters and bounded quantifier prefix) also inherits the semialgebraic inner/outer approximation of \Cref{thm:approx}, with total atom count, degree, and real-coefficient slot count polynomial in $m$ and $N$ (taking inner approximation on each selected cell $C \in \cC_{\mathrm{sel}}$ and uniting, and applying the same to the complement for $D^+$).
\end{remark}

\section{Unconditional Undecidability of Exact Transcendental Counting}\label{sec:undecidability}

In contrast to \Cref{sec:lifting,sec:hodge-homology,sec:mixed-hodge-approx,sec:shimura-theta,sec:algorithms}, the results of this section are \emph{completely unconditional}: they do not invoke~\cite{OAI26}, \cite{Goel26-Int}, or any o-minimal counting theorem.
We prove \Cref{thm:undec}, showing that the finite upper-cover output $S_a^{\tr} \cap \cB(d,H)^n \subseteq L \subseteq S_a \cap \cB(d,H)^n$ of \Cref{thm:algo}(ii) cannot in general be filtered down to $S_a^{\tr}$ algorithmically---even for a single fixed compact contractible restricted-exponential set whose full rational point set $X(\Q)$ is explicitly listable in polynomial time.

\subsection{Detecting Reciprocals of Positive Integers via Restricted Exponentiation}\label{subsec:F-props}

Let $e_0 : \R \to \R$ denote the restricted exponential function equal to $\exp(x)$ on $(-1,1)$ and $0$ outside $(-1,1)$.
Define $F : [0,1] \to \R$ by
\[
  F(u) := (1+u)^{1/u} \quad (0 < u \le 1), \qquad F(0) := e.
\]
Because $\frac{\log(1+u)}{u} = \sum_{j=0}^\infty \frac{(-1)^j}{j+1} u^j$ is real-analytic on $(-1, \infty)$ with values in $[\log 2, 1]$ on $[0,1]$, the function $F$ is real-analytic on an open neighborhood of $[0,1]$.
Its graph on $[0,1]$ is existentially definable without parameters in $(\R, <, +, -, \cdot, e_0)$: for $u \in [0,1]$, introducing $v \in [0,1]$ subject to $e_0(uv/2)^2 = 1 + u$ (with $v = 1$ when $u = 0$) uniquely determines $v = \frac{\log(1+u)}{u}$, and $F(u) = e_0(v/2)^2$, with every argument of $e_0$ lying strictly inside $[0, 1/2] \subset (-1,1)$ away from the discontinuity endpoints $\pm 1$.

\begin{lemma}[Arithmetic and Geometric Properties of $F$]\label{lem:F-props}
The function $F$ satisfies the following properties:
\begin{enumerate}
  \item For $u \in [0,1]$, both $u$ and $F(u)$ are rational if and only if $u = 1/a$ for some positive integer $a \in \Z_{\ge 1}$, in which case $F(1/a) = (a+1)^a / a^a$ in lowest terms.
  \item The graph of $F|_{[0,1]}$ contains no infinite semialgebraic subset.
  \item For any real $\gamma \in \R$, if the graph of $t \mapsto (1+t)^\gamma$ on some nonempty open subinterval of $(0, \infty)$ is semialgebraic, then $\gamma \in \Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), $u = 0$ is excluded because $F(0) = e \notin \Q$.
If $u = 1/a$ ($a \in \Z_{\ge 1}$), then $F(1/a) = ((a+1)/a)^a = (a+1)^a/a^a \in \Q$, which is reduced because $\gcd(a+1, a) = 1$.
Conversely, write $u = b/a$ in lowest terms with $1 \le b \le a$ and suppose $F(b/a) = ((a+b)/a)^{a/b} = r/s \in \Q$ in lowest terms ($r,s \ge 1$).
Raising to the $b$-th power yields $r^b a^a = s^b (a+b)^a$.
Since $\gcd(a,b) = 1$ implies $\gcd(a+b, a) = 1$, for every prime $p$ we have $b \mid a\,v_p(a)$ and $b \mid a\,v_p(a+b)$, hence $b \mid v_p(a)$ and $b \mid v_p(a+b)$.
Thus $a = x^b$ and $a + b = y^b$ for integers $y > x \ge 1$.
If $b \ge 2$, then $b = y^b - x^b \ge (x+1)^b - x^b \ge 2^b - 1 > b$, a contradiction; hence $b = 1$ and $u = 1/a$.

For (ii), suppose $Z \subseteq \operatorname{graph}(F|_{[0,1]})$ is an infinite semialgebraic subset.
Since $\operatorname{graph}(F|_{[0,1]})$ has empty interior in $\R^2$, putting a quantifier-free description of $Z$ into disjunctive normal form forces every nonempty disjunct to contain a nonzero polynomial equation; multiplying them yields a nonzero polynomial $P \in \R[U, V]$ vanishing on $Z$.
Because $Z$ is infinite and semialgebraic, its projection onto the $u$-axis contains a nonempty open subinterval of $(0,1)$, so $P(u, F(u)) = 0$ on that subinterval and hence on all of $(0, \infty)$ by real-analytic continuation.
As $u \to +\infty$, $w(u) := F(u) - 1 = \exp(\frac{\log(1+u)}{u}) - 1 \sim \frac{\log u}{u}$.
Expand $P(u, 1 + w) = \sum c_{ij} u^i w^j$ over distinct pairs $(i,j)$ with $c_{ij} \neq 0$.
The map $(i,j) \mapsto (i-j, j)$ is injective, and $u^i w(u)^j \sim u^{i-j} (\log u)^j$ as $u \to +\infty$, so the unique term maximizing $(i-j, j)$ lexicographically strictly dominates all remaining terms as $u \to +\infty$, contradicting $P(u, F(u)) \equiv 0$.

For (iii), if $\operatorname{graph}((1+t)^\gamma)$ on a positive open interval $I$ is semialgebraic, then as in (ii) there exists a nonzero polynomial $\sum c_{ij} (1+t)^i ((1+t)^\gamma)^j = 0$ on $I$.
If $\gamma \notin \Q$, the exponents $i + j\gamma$ are pairwise distinct real numbers; substituting $s = \log(1+t)$ gives a nontrivial linear relation $\sum c_{ij} e^{(i+j\gamma)s} = 0$ on an open interval, contradicting the nonvanishing Vandermonde determinant of its derivatives.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:undec}}{Theorem 1.7}}\label{subsec:proof-undec}

\thmUndec*

\begin{proof}
Fix a computably enumerable complete set $K \subseteq \N$ (such as the diagonal halting set).
By the Davis--Putnam--Robinson--Matiyasevich (DPRM) theorem~\cite{Davis73} (see also~\cite[Theorem~8.3]{LWF22}), there exists a fixed integer polynomial $P \in \Z[X, Y_1,\dots,Y_{k_0}]$ such that for every $n \in \N$,
\[
  n \in K \iff \exists a_1,\dots,a_{k_0} \in \N\quad P(n, a_1,\dots,a_{k_0}) = 0.
\]
Clear denominators in $P(w^{-1} - 1, u_1^{-1} - 1, \dots, u_{k_0}^{-1} - 1)$ by multiplying by $w^{d_0}\prod_{i=1}^{k_0} u_i^{d_i}$ to obtain a fixed integer polynomial $G(w, u_1, \dots, u_{k_0}) \in \Z[w, u]$ such that whenever $w, u_1, \dots, u_{k_0} > 0$, we have $G(w, u) = 0 \iff P(w^{-1} - 1, u_1^{-1} - 1, \dots, u_{k_0}^{-1} - 1) = 0$.

Put $k := k_0 + 2$ and $m := 4k_0 + 5$.
For $(w, s, u_1, \dots, u_{k_0}) \in [0,1]^k$, set
\[
  t := \frac{s}{4}\, w \prod_{i=1}^{k_0} u_i \in [0, 1/4], \qquad
  A_c(t) := (1+t)^c - 1, \qquad
  \kappa := \sqrt{2},
\]
and define the map $\Phi : [0,1]^k \to \R^m$ by
\begin{equation}\label{eq:undec-map}
  \Phi(w, s, u) := \Bigl(w,\ F(w),\ t,\ \kappa t,\ \bigl(t u_i,\ t F(u_i),\ A_{u_i}(t),\ A_{F(u_i)}(t)\bigr)_{i=1}^{k_0},\ A_{\kappa G(w,u)}(t)\Bigr).
\end{equation}
Set $X := \Phi([0,1]^k) \subset \R^m$.
On a small open neighborhood of $[0,1]^k$, $|t| < 1/2$, so $\Phi$ is real-analytic there and $X$ is compact.
Moreover, $X$ is existentially definable without parameters in $(\R, <, +, -, \cdot, e_0)$: $\kappa = \sqrt{2}$ is cut out by $\kappa > 0 \land \kappa^2 = 2$; $\lambda := \log(1+t) \in [0, \log(5/4)] \subset [0, 1/4]$ is uniquely cut out by $e_0(\lambda/2)^2 = 1 + t$; and because $|u_i|, |F(u_i)|, |\kappa G(w,u)|$ are bounded on $[0,1]^k$ by a fixed integer $K_0 \ge 3$ (e.g., $K_0 > \max(3, 2\|G\|_1)$), every power $(1+t)^c = \exp(c\lambda)$ is written as $e_0(c\lambda / K_0)^{K_0}$ with $|c\lambda/K_0| < 1/4 < 1$, strictly avoiding the endpoints $\pm 1$ of $e_0$.

\paragraph{Contractibility of $X$.}
Write $b(w) := (w, F(w), 0, \dots, 0) \in \R^m$.
Whenever $t = 0$, all coordinates of $\Phi(w,s,u)$ after the first two vanish, so $X \cap \{t = 0\} = b([0,1])$.
Whenever $t > 0$, we necessarily have $w, s, u_1, \dots, u_{k_0} > 0$, and the coordinates of $\Phi(w,s,u)$ uniquely recover $w$, every $u_i = (tu_i)/t$, and $s = 4t/(w\prod_i u_i)$, so $\Phi$ is injective on $\{t > 0\}$.
Consider the linear homotopy $\widetilde H((w,s,u), \tau) := (w, (1-\tau)s, u)$ on $[0,1]^k \times [0,1]$.
For every $\tau \in [0,1]$, $\Phi \circ \widetilde H(\cdot, \tau)$ is constant on each fiber of $\Phi$ (fibers with $t > 0$ are singletons; fibers with $t = 0$ have fixed $w$ and stay in $\{t = 0\}$ under scaling $s$ by $1-\tau$).
Because $\Phi \times \mathrm{id}_{[0,1]} : [0,1]^k \times [0,1] \to X \times [0,1]$ is a continuous surjection from a compact space to a Hausdorff space, it is a quotient map; hence $\widetilde H$ descends to a continuous strong deformation retraction of $X$ onto the arc $b([0,1]) \cong [0,1]$, proving $X$ is contractible.

\paragraph{Proof of (i): Exact rational points and heights.}
If $t > 0$, then $t$ and $\kappa t = \sqrt{2}\,t$ cannot both be rational.
Hence every rational point of $X$ has $t = 0$ and lies on $b([0,1])$.
By \Cref{lem:F-props}(i), $b(w) \in \Q^m$ if and only if $w = 1/(n+1)$ for some $n \in \N$, so $X(\Q) = \{p_n : n \in \N\}$ where
\[
  p_n := b\Bigl(\frac{1}{n+1}\Bigr) = \biggl(\frac{1}{n+1},\ \frac{(n+2)^{n+1}}{(n+1)^{n+1}},\ 0,\ \dots,\ 0\biggr).
\]
Because $\gcd(n+2, n+1) = 1$ and $(n+2)^{n+1} > n+1 \ge 1$ for all $n \ge 0$, the rational height is $H(p_n) = (n+2)^{n+1} \ge 2^{n+1}$, strictly increasing in $n$.
Thus all $p_n$ with $H(p_n) \le H$ have $n \le \log_2 H$ and can be enumerated explicitly in deterministic bit time $\poly(\log(2H))$.

\paragraph{Proof of (ii) and (iii): Bidirectional characterization $p_n \in X^{\alg} \iff n \in K$.}
Suppose first that $n \in K$, and choose $a_1,\dots,a_{k_0} \in \N$ with $P(n, a_1,\dots,a_{k_0}) = 0$.
Set $w := 1/(n+1)$ and $u_i := 1/(a_i+1)$ ($1 \le i \le k_0$).
Then $G(w,u) = 0$, while $u_i$ and $F(u_i)$ are all positive rational numbers by \Cref{lem:F-props}(i).
As $s$ varies over $[0,1]$, $t$ sweeps out the non-degenerate interval $[0, t_{\max}]$ ($t_{\max} > 0$).
Along this curve, $A_{\kappa G(w,u)}(t) \equiv 0$, every $A_{u_i}(t)$ and $A_{F(u_i)}(t)$ is a rational power of $1+t$ (hence semialgebraic over $\Q$), $\kappa t$ is defined by $v \ge 0 \land v^2 = 2t^2$, and all remaining coordinates are constant or linear in $t$.
Thus $\Phi(w, [0,1], u)$ is a connected positive-dimensional semialgebraic arc (even $\Q$-semialgebraic) inside $X$ passing through $p_n$, showing $p_n \in X^{\alg}$.

Conversely, suppose $Y \subseteq X$ is a connected positive-dimensional semialgebraic subset containing $p_n$.
Projecting $Y$ to the first two coordinates $(w, F(w))$ yields a connected semialgebraic subset of $\operatorname{graph}(F|_{[0,1]})$ containing $(1/(n+1), F(1/(n+1)))$; by \Cref{lem:F-props}(ii), this projection must be a single point, so $w = 1/(n+1)$ is constant on $Y$.
Inside the fiber $w = 1/(n+1)$, the slice $\{t = 0\}$ consists of the single point $p_n$; since $Y$ is infinite, $Y_+ := Y \cap \{t > 0\}$ is an infinite semialgebraic set.
For each $1 \le i \le k_0$, the semialgebraic map $(x_1,\dots,x_m) \mapsto (tu_i/t, tF(u_i)/t) = (u_i, F(u_i))$ sends $Y_+$ into $\operatorname{graph}(F|_{[0,1]})$, so by \Cref{lem:F-props}(ii) its image is finite.
Partitioning $Y_+$ by the finitely many tuples $(u_1,\dots,u_{k_0})$ occurring on $Y_+$ yields an infinite semialgebraic piece $Y' \subseteq Y_+$ on which all $u_1,\dots,u_{k_0}$ are constant; since $t = \frac{s}{4} w \prod_i u_i > 0$ on $Y'$, we have $u_i > 0$ for all $i$.
With $(w, u_1,\dots,u_{k_0})$ fixed, $t$ determines every coordinate of $\Phi(w,s,u)$, so the projection of $Y'$ onto the third coordinate $t$ is injective and hence an infinite one-dimensional semialgebraic subset of $(0, 1/4]$, which therefore contains a nonempty open interval $I \subset (0, 1/4)$.
Projecting $Y' \cap \{t \in I\}$ onto $(t, 1 + A_c(t))$ yields the exact graph of $(1+t)^c$ on $I$ for every exponent $c \in \{u_1,\dots,u_{k_0}, F(u_1),\dots,F(u_{k_0}), \kappa G(w,u)\}$.
By \Cref{lem:F-props}(iii), we obtain
\[
  u_i,\ F(u_i),\ \kappa G(w,u) \in \Q \qquad (1 \le i \le k_0).
\]
By \Cref{lem:F-props}(i), $u_i = 1/(a_i+1)$ for integers $a_i \in \N$.
Hence $w, u_1,\dots,u_{k_0} \in \Q$ imply $G(w,u) \in \Q$; since $\kappa = \sqrt{2} \notin \Q$ and $\kappa G(w,u) \in \Q$, we must have $G(w,u) = 0$.
Because $w, u_1,\dots,u_{k_0} > 0$, this implies $P(n, a_1,\dots,a_{k_0}) = 0$, i.e., $n \in K$.

Thus $p_n \in X^{\alg} \iff n \in K$, proving (ii).
For $H_n := (n+2)^{n+1}$, we have $\#\{p \in X^{\tr}(\Q) : H(p) \le H_n\} = \#\{0 \le j \le n : j \notin K\}$; taking first differences recovers the indicator function of $\N \setminus K$, proving (iii).

\paragraph{Single-rational-point family $X_n$.}
For each $n \in \N$, define $X_n \subset \R^{4k_0+3}$ by fixing $w := 1/(n+1)$ in~\eqref{eq:undec-map} and omitting the first two constant coordinates $(w, F(w))$ (so $X_n$ is defined directly using the rational parameter $1/(n+1)$ without computing $F(1/(n+1))$).
Each $X_n$ is compact and contractible with $X_n \cap \{t = 0\} = \{0\}$, and $t > 0$ excludes rational points via $(t, \kappa t)$, so $X_n(\Q) = \{0\}$.
The reverse argument above uses only that $X_n \cap \{t = 0\}$ is a singleton (never that $0 \in Y$), so every connected positive-dimensional semialgebraic subset $Y \subseteq X_n$ forces $n \in K$; conversely, $n \in K$ produces a semialgebraic arc in $X_n$ through $0$.
Hence $n \in K \iff 0 \in X_n^{\alg} \iff X_n^{\alg} \neq \emptyset$, so deciding either $0 \in X_n^{\tr}$ or $X_n^{\alg} = \emptyset$ is undecidable.
\end{proof}

\begin{remark}[Semi-decidability of membership in $X^{\alg}$]\label{rem:semidecidable}
In contrast to the co-c.e.-completeness of $p \in X^{\tr}$, for any fixed parameter-free formula defining $X$ in a decidable o-minimal structure (such as $\Rexp$ under Schanuel's conjecture~\cite{BG26}, or $\Rint$ via~\cite{Goel26-Int}), membership of a given rational point $p$ in $X^{\alg}$ is \emph{semi-decidable}: by semialgebraic path-connectedness (\cite[Theorem~3.9, Corollary~3.10]{Coste00}), $p \in X^{\alg}$ if and only if there exists a continuous real-coefficient semialgebraic path $\gamma : [0,1] \to X$ with $\gamma(0) = p \neq \gamma(1)$.
Enumerating semialgebraic path templates of increasing degree and testing existence of real coefficients via the theory's decision procedure halts whenever $p \in X^{\alg}$.
This semi-decidability remark is logically separate from the completely unconditional \Cref{thm:undec}.
\end{remark}

\section{Concluding Remarks and Open Problems}\label{sec:conclusion}

We have established polynomial-complexity semialgebraic inner and outer approximation (\Cref{thm:approx}), uniform Wilkie counting across period-integral structures, elliptic and modular functions on standard fundamental domains, mixed Shimura uniformizations, and arbitrary fixed-genus unnormalized Riemann theta functions (\Cref{thm:wilkie,cor:bianconi,thm:theta}), deterministic polynomial bit-time decision and constructive bounded-height point listing (\Cref{thm:algo}), and an unconditional recursion-theoretic boundary showing that exact transcendental-part counting is uncomputable even for fixed compact restricted-exponential sets (\Cref{thm:undec}).

The proofs delineate clear structural boundaries that naturally frame several open problems.

\begin{openproblem}[Rational-coefficient semialgebraic sandwiches for period structures]\label{op:rational-sandwich}
In \Cref{thm:approx}, the inner and outer semialgebraic approximations $D^- \subseteq S_a \subseteq D^+$ allow arbitrary real coefficients (counted by slot count $N^C$), whereas \Cref{thm:algo}(i) produces computable rational-coefficient formulas $\psi_N$ that match $S_a$ on $F_N = \cA_N^n$ without global inclusion over $\R^n$.
For parameter-free formulas in $\Rint$ and algebraic parameters $a \in \cA_N^\ell$, do there exist \emph{computable} quantifier-free \emph{rational}-coefficient semialgebraic sets $D^- \subseteq S_a \subseteq D^+$ agreeing with $S_a$ on $F_N$ with polynomial degree and bit-length in $N$?
\end{openproblem}

A major obstacle to \Cref{op:rational-sandwich} is that our construction of $W_{\beta,a,v}$ in \Cref{cor:Tv-poly} passes through Definable Chow and complex algebraic equations of the marked integral Hodge graph $Z_H$ without controlling the bit-lengths (or number fields of definition) of the coefficients defining individual Betti-marked sheets over $O$.

\begin{openproblem}[Effective and uniform exponents in formula complexity and genus]\label{op:effective-exp}
All counting, approximation, and bit-time exponents in \Cref{thm:approx,thm:wilkie,thm:theta,thm:algo} are obtained by nonstandard ultraproduct contradictions (and o-minimal definable choice) for each fixed definable family and fixed genus $g$.
Can one make the exponents effective in the syntactic complexity of the defining formula and obtain explicit dependence on the genus $g$ in \Cref{thm:theta}, or establish primitive-recursive decision bounds for the full language $\Rint$ (cf.\ Goel~\cite[Problem~8.1]{Goel26-Int})?
\end{openproblem}

\begin{openproblem}[Beyond period-integral structures: confluent systems and general Log-Noetherian functions]\label{op:confluent}
Our methods apply to regular-singular Gauss--Manin systems arising from admissible variations of mixed Hodge structure and parametric Kontsevich--Zagier integrals (including non-confluent rational hypergeometric functions and unnormalized Riemann theta functions on Siegel fundamental sets), but do not cover arbitrary confluent irregular-singular systems, the unrestricted Gamma function, or arbitrary Log-Noetherian functions~\cite{Binyamini24-LN}.
Does the semialgebraic inner/outer approximation of \Cref{thm:approx} hold in sharp o-minimal structures~\cite{BNZ24,BCN26} or in expansions by restricted confluent hypergeometric functions?
\end{openproblem}

\begin{openproblem}[Unconditional routes without finite-precision mixed Shimura comparison]\label{op:unconditional}
While \Cref{thm:undec} is completely unconditional, \Cref{thm:approx,thm:wilkie,cor:bianconi,thm:theta,thm:algo} depend critically on the December 2026 preprints~\cite{OAI26,Goel26-Int}.
Can Bianconi's Problem~7 (\Cref{cor:bianconi}) or Wilkie's conjecture for fixed-genus Riemann theta functions (\Cref{thm:theta}) be proved purely by analytic-geometric methods (such as sharp o-minimality for Log-Noetherian functions~\cite{Binyamini24-LN}) without invoking arithmetic finite-precision comparison theorems?
\end{openproblem}

\section*{Acknowledgments and Disclosure}

We thank the authors of~\cite{OAI26,Goel26-Int} for making their December 2026 preprints publicly available; our arithmetic, geometric, and algorithmic theorems rely directly on their cited statements and hypotheses as documented in \Cref{subsec:externals}, without claiming independent re-proofs of those external preprints.

AI-assisted mathematical reasoning systems (including OpenAI Codex and independent fresh-context LLM referees) were used during proof development, verification of external references, line-by-line adversarial auditing, manuscript drafting, and separate section-by-section and full-manuscript reviews under human mathematical supervision and responsibility.
All cited literature statements and hypotheses were checked against primary sources; this manuscript has not undergone external journal peer review or end-to-end formal verification.

\bibliographystyle{alpha}
\bibliography{refs}

\begin{thebibliography}{BBKT24}

\bibitem[Bas14]{Basu14}
Saugata Basu.
\newblock Algorithms in real algebraic geometry: a survey.
\newblock Preprint, \href{https://arxiv.org/abs/1409.1534}{arXiv:1409.1534v1},
  2014.

\bibitem[BBKT24]{BBKT24}
Benjamin Bakker, Yohan Brunebarbe, Bruno Klingler, and Jacob Tsimerman.
\newblock Definability of mixed period maps.
\newblock {\em Journal of the European Mathematical Society (JEMS)},
  26(6):2191--2209, 2024.
\newblock \href{https://arxiv.org/abs/2006.12403}{arXiv:2006.12403v1}.

\bibitem[BCN26]{BCN26}
Gal Binyamini, Oded Carmon, and Dmitry Novikov.
\newblock Logarithmic--exponential preparation in sharply o-minimal structures.
\newblock Preprint,
  \href{https://arxiv.org/abs/2609.20668}{arXiv:2609.20668v1}, 2026.

\bibitem[Ben22]{Benoist22}
Yves Benoist.
\newblock Convolution and square in abelian groups {II}.
\newblock Preprint,
  \url{https://www.imo.universite-paris-saclay.fr/~yves.benoist/prepubli/22theta2v2.pdf},
  2022.

\bibitem[BG26]{BG26}
Alessandro Berarducci and Francesco Gallinaro.
\newblock On the elementary theory of the real exponential field.
\newblock Preprint,
  \href{https://arxiv.org/abs/2603.08365}{arXiv:2603.08365v3}, 2026.

\bibitem[BGST23]{BGST23}
Benjamin Bakker, Thomas~W. Grimm, Christian Schnell, and Jacob Tsimerman.
\newblock Finiteness for self-dual classes in integral variations of {Hodge}
  structure.
\newblock {\em {\'E}pijournal de G{\'e}om{\'e}trie Alg{\'e}brique}, Special
  Volume in Honour of Claire Voisin:Art. 1, 25 pp., 2023.
\newblock \href{https://arxiv.org/abs/2112.06995}{arXiv:2112.06995v3}.

\bibitem[Bia16]{Bianconi16}
Ricardo Bianconi.
\newblock Some model theory of hypergeometric and {Pfaffian} functions.
\newblock {\em South American Journal of Logic}, 2(2):297--318, 2016.

\bibitem[Bin24]{Binyamini24-LN}
Gal Binyamini.
\newblock {Log-Noetherian} functions.
\newblock Preprint, \href{https://arxiv.org/abs/2405.16963}{arXiv:2405.16963},
  2024.

\bibitem[BKT20]{BKT20}
Benjamin Bakker, Bruno Klingler, and Jacob Tsimerman.
\newblock Tame topology of arithmetic quotients and algebraicity of {Hodge}
  loci.
\newblock {\em Journal of the American Mathematical Society}, 33(4):917--939,
  2020.
\newblock \href{https://arxiv.org/abs/1810.04801}{arXiv:1810.04801v2}; see also
  authors' Erratum at \url{https://benjamin-bakker.github.io/DefArithErr.pdf}.

\bibitem[BNZ24]{BNZ24}
Gal Binyamini, Dmitry Novikov, and Benny Zak.
\newblock {Wilkie}'s conjecture for {Pfaffian} structures.
\newblock {\em Annals of Mathematics}, 199(2):795--821, 2024.
\newblock Preprint version (with third author spelled Zack):
  \href{https://arxiv.org/abs/2202.05305}{arXiv:2202.05305v1}.

\bibitem[BPS10]{BPS10}
Patrick Brosnan, Gregory Pearlstein, and Christian Schnell.
\newblock The locus of {Hodge} classes in an admissible variation of mixed
  {Hodge} structure.
\newblock {\em Comptes Rendus Math{\'e}matique. Acad{\'e}mie des Sciences.
  Paris}, 348(11--12):657--660, 2010.
\newblock \href{https://arxiv.org/abs/1002.4422}{arXiv:1002.4422}.

\bibitem[CDK95]{CDK95}
Eduardo Cattani, Pierre Deligne, and Aroldo Kaplan.
\newblock On the locus of {Hodge} classes.
\newblock {\em Journal of the American Mathematical Society}, 8(2):483--506,
  1995.

\bibitem[Cos00]{Coste00}
Michel Coste.
\newblock An introduction to o-minimal geometry.
\newblock Dip. Mat. Univ. Pisa, Dottorato di Ricerca in Matematica; also
  \href{https://arxiv.org/abs/2611.32426}{arXiv:2611.32426v1}, 2000.

\bibitem[Dav73]{Davis73}
Martin Davis.
\newblock {Hilbert}'s tenth problem is unsolvable.
\newblock {\em The American Mathematical Monthly}, 80(3):233--269, 1973.

\bibitem[Del70]{Deligne70}
Pierre Deligne.
\newblock {\em {\'E}quations diff{\'e}rentielles {\`a} points singuliers
  r{\'e}guliers}, volume 163 of {\em Lecture Notes in Mathematics}.
\newblock Springer-Verlag, 1970.

\bibitem[Gao17]{Gao17}
Ziyang Gao.
\newblock Towards the {Andr\'e--Oort} conjecture for mixed {Shimura} varieties:
  the {Ax--Lindemann} theorem and lower bounds for {Galois} orbits of special
  points.
\newblock {\em Journal f{\"u}r die reine und angewandte Mathematik},
  732:85--146, 2017.
\newblock \href{https://arxiv.org/abs/1310.1302}{arXiv:1310.1302v6}.

\bibitem[Gao20]{Gao20}
Ziyang Gao.
\newblock Mixed {Ax--Schanuel} for the universal abelian varieties and some
  applications.
\newblock {\em Compositio Mathematica}, 156(11):2263--2297, 2020.
\newblock \href{https://arxiv.org/abs/1806.01408}{arXiv:1806.01408v2}.

\bibitem[Goe26a]{Goel26-Per}
Dave Goel.
\newblock {Kontsevich} and {Zagier}'s (2001) problem 1 solved: All algebraic
  relations among periods are decidable.
\newblock Hexagon Mathematics preprint \texttt{hexagon:2612.01785v1}, December
  13, 2026.
\newblock \url{https://hexagonmath.org/pdf/2612.01785v1}.

\bibitem[Goe26b]{Goel26-Int}
Dave Goel.
\newblock The real exponential field expanded by semialgebraic integrals and
  restricted periods is decidable.
\newblock Hexagon Mathematics preprint \texttt{hexagon:2612.01788v1}, December
  13, 2026.
\newblock \url{https://hexagonmath.org/pdf/2612.01788v1}.

\bibitem[HJ26a]{HJ26-QEG3}
Kun He and Wenjie Jian.
\newblock Quantitative exponential geometry on semiabelian varieties: Exact
  lifting, logarithmic equidistribution and integral torsion points.
\newblock Preprint (QEG~III), December, 2026.
\newblock \url{https://github.com/yyxxddjj/math-preprints}.

\bibitem[HJ26b]{HJ26-QEG1}
Kun He and Wenjie Jian.
\newblock A quantitative strengthening of {Schanuel}'s conjecture.
\newblock Preprint (QEG~I), December, 2026.
\newblock \url{https://github.com/yyxxddjj/math-preprints}.

\bibitem[JS21]{JS21}
Gareth Jones and Harry Schmidt.
\newblock {Pfaffian} definitions of {Weierstrass} elliptic functions.
\newblock {\em Mathematische Annalen}, 379:825--864, 2021.
\newblock \href{https://arxiv.org/abs/1709.05224}{arXiv:1709.05224}.

\bibitem[KLL88]{KLL88}
Ravindran Kannan, Arjen~K. Lenstra, and L{\'a}szl{\'o} Lov{\'a}sz.
\newblock Polynomial factorization and nonrandomness of bits of algebraic and
  some transcendental numbers.
\newblock {\em Mathematics of Computation}, 50(181):235--250, 1988.

\bibitem[KZ01]{KZ01}
Maxim Kontsevich and Don Zagier.
\newblock Periods.
\newblock In Bj{\"o}rn Engquist and Wilfried Schmid, editors, {\em Mathematics
  Unlimited---2001 and Beyond}, pages 771--808. Springer, Berlin, 2001.

\bibitem[LMS19]{LMS19}
Pierre Lairez, Marc Mezzarobba, and Mohab {Safey El Din}.
\newblock Computing the volume of compact semi-algebraic sets.
\newblock In {\em Proceedings of the 2019 International Symposium on Symbolic
  and Algebraic Computation (ISSAC '19)}, pages 259--266. ACM, 2019.
\newblock \href{https://arxiv.org/abs/1904.11705}{arXiv:1904.11705}.

\bibitem[LWF22]{LWF22}
Dominique Larchey-Wendling and Yannick Forster.
\newblock {Hilbert}'s tenth problem in {Coq} (extended version).
\newblock {\em Logical Methods in Computer Science}, 18(1):35:1--35:58, 2022.
\newblock \href{https://arxiv.org/abs/2003.04604}{arXiv:2003.04604}.

\bibitem[Mil94]{Miller94}
Chris Miller.
\newblock Exponentiation is hard to avoid.
\newblock {\em Proceedings of the American Mathematical Society},
  122(1):257--259, 1994.

\bibitem[Mil10]{Miller10}
Daniel~J. Miller.
\newblock Characterizing decidability in a quasianalytic setting.
\newblock Preprint, \href{https://arxiv.org/abs/1008.2789}{arXiv:1008.2789v1},
  2010.

\bibitem[Mil17]{MilneMF}
J.~S. Milne.
\newblock Modular functions and modular forms.
\newblock Course notes, \url{https://www.jmilne.org/math/CourseNotes/MF.pdf},
  2017.

\bibitem[MPT19]{MPT19}
Ngaiming Mok, Jonathan Pila, and Jacob Tsimerman.
\newblock {Ax--Schanuel} for {Shimura} varieties.
\newblock {\em Annals of Mathematics}, 189(3):945--978, 2019.

\bibitem[{NIS}24]{DLMF}
{NIST}.
\newblock {NIST} digital library of mathematical functions, {Chapter 21}:
  Multidimensional theta functions.
\newblock \url{https://dlmf.nist.gov/21}, 2024.

\bibitem[{Ope}26]{OAI26}
{OpenAI}.
\newblock Effective {Zilber--Pink} for mixed {Shimura} varieties.
\newblock Preprint, December 11, OpenAI mathematics repository
  (\texttt{openai/math}), commit \texttt{0a7d702}, 2026.
\newblock
  \url{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Effective-Zilber-Pink-for-mixed-Shimura-varieties-December-11-2026/paper.pdf}.

\bibitem[Pil11]{Pila11}
Jonathan Pila.
\newblock O-minimality and the {Andr\'e--Oort} conjecture for {$\mathbb{C}^n$}.
\newblock {\em Annals of Mathematics}, 173(3):1779--1840, 2011.

\bibitem[PS13]{PS13}
Ya'acov Peterzil and Sergei Starchenko.
\newblock Definability of restricted theta functions and families of abelian
  varieties.
\newblock {\em Duke Mathematical Journal}, 162(4):731--765, 2013.
\newblock Preprint version:
  \href{https://arxiv.org/abs/1103.3110}{arXiv:1103.3110v1}.

\bibitem[PW06]{PW06}
Jonathan Pila and A.~J. Wilkie.
\newblock The rational points of a definable set.
\newblock {\em Duke Mathematical Journal}, 133(3):591--616, 2006.

\bibitem[Sca12]{Scanlon12}
Thomas Scanlon.
\newblock Counting special points: logic, {Diophantine} geometry, and
  transcendence theory.
\newblock {\em Bulletin of the American Mathematical Society}, 49(1):51--71,
  2012.

\bibitem[Urb24]{Urbanik24}
David Urbanik.
\newblock Degrees of {Hodge} loci.
\newblock Preprint,
  \href{https://arxiv.org/abs/2412.08924}{arXiv:2412.08924v1}, 2024.

\bibitem[Urb25]{Urbanik25}
David Urbanik.
\newblock On the complexity of atypical special points.
\newblock Preprint,
  \href{https://arxiv.org/abs/2512.04491}{arXiv:2512.04491v1}, 2025.

\bibitem[vL95]{vdDL95}
Lou {van den Dries} and Adam~H. Lewenberg.
\newblock {$T$}-convexity and tame extensions.
\newblock {\em The Journal of Symbolic Logic}, 60(1):74--102, 1995.

\bibitem[vMM94]{DMM94}
Lou {van den Dries}, Angus Macintyre, and David Marker.
\newblock The elementary theory of restricted analytic fields with
  exponentiation.
\newblock {\em Annals of Mathematics}, 140(1):183--205, 1994.

\bibitem[VS15]{ViuSos15}
Juan Viu-Sos.
\newblock A semi-canonical reduction for periods of {Kontsevich--Zagier}.
\newblock Preprint,
  \href{https://arxiv.org/abs/1509.01097}{arXiv:1509.01097v4}, 2015.

\bibitem[Wil96]{Wilkie96}
A.~J. Wilkie.
\newblock Model completeness results for expansions of the ordered field of
  real numbers by restricted {Pfaffian} functions and the exponential function.
\newblock {\em Journal of the American Mathematical Society}, 9(4):1051--1094,
  1996.

\bibitem[Wil04]{Wilkie04}
A.~J. Wilkie.
\newblock Diophantine properties of sets definable in o-minimal structures.
\newblock {\em The Journal of Symbolic Logic}, 69(3):851--861, 2004.

\end{thebibliography}

\clearpage
\appendix
\section{Self-Contained \texorpdfstring{$\Ranexp$}{Ran,exp}-Definability of Riemann Theta Functions on \texorpdfstring{$D_K$}{DK}}\label[appendix]{app:theta-def}

In \Cref{subsec:theta-proof}, we used the fact that for any fixed genus $g \ge 1$, any fixed real constant $K > 0$, and any fixed characteristic $(\alpha,\beta) \in \R^{2g}$, the restriction of $\Theta\begin{bmatrix}\alpha\\ \beta\end{bmatrix}(z,\tau)$ and its $z$-partial derivatives to $D_K$ is definable in $\Ranexp$ (originally due to Peterzil--Starchenko~\cite[Corollary~7.6]{PS13}).
For completeness---and to avoid relying on boundary estimates for translated cones---we give a self-contained proof directly on $D_K$, including a complete proof that the closure of the Minkowski reduction cone is rational polyhedral.

\begin{proposition}[$\Ranexp$-Definability on $D_K$]\label{prop:theta-Ranexp}
Fix an integer $g \ge 1$, a real constant $K > 0$, and fixed real characteristics $(\alpha,\beta) \in \R^{2g}$.
Then the real and imaginary parts of $\Theta\begin{bmatrix}\alpha\\ \beta\end{bmatrix}(z,\tau)$ and all its $z$-partial derivatives of any fixed finite order are definable in $\Ranexp$ on $D_K$.
\end{proposition}

\begin{proof}
By the shift identity $\Theta\begin{bmatrix}\alpha\\ \beta\end{bmatrix}(z,\tau) = \exp(\pi i(\alpha^t\tau\alpha + 2\alpha^t(z+\beta)))\,\Theta(z + \tau\alpha + \beta, \tau)$ (which shifts $D_K$ into $D_{K'}$ for $K' := K + \max(\|\alpha\|_\infty, \|\beta\|_\infty)$ with a bounded imaginary part in the prefactor exponent) and by enlarging $K$ slightly for $z$-derivatives, it suffices to prove $\Ranexp$-definability of $\Theta|_{D_K}$ for arbitrary fixed $K > 0$.

\paragraph{Step 1: Polyhedrality of the closed Minkowski cone.}
Let $\cP_g \subset \mathrm{Sym}_g(\R)$ be the open cone of real symmetric positive-definite $g \times g$ matrices, and let $\cM_g \subset \cP_g$ be the cone of Minkowski-reduced matrices~\cite[Definition~3.7]{PS13}.
By Minkowski's finiteness theorem, $\cM_g = \cP_g \cap Q_0$, where $Q_0 \subset \mathrm{Sym}_g(\R)$ is defined by finitely many homogeneous integer linear inequalities of the form $a^t Y a \ge Y_{ii}$ (for a finite set of vectors $a \in \Z^g$ with $\gcd(a_i,\dots,a_g) = 1$, hence $\|a\|^2 \ge 1$) and $Y_{i,i+1} \ge 0$ ($1 \le i \le g-1$).
Furthermore, every $Y \in \cM_g$ satisfies~\cite[Fact~3.9]{PS13}:
\begin{equation}\label{eq:mink-props}
  0 < Y_{11} \le Y_{22} \le \cdots \le Y_{gg}, \quad
  |Y_{ij}| \le \tfrac{1}{2}\min(Y_{ii}, Y_{jj})\ (i \neq j), \quad
  Y \ge c\,\diag(Y_{11},\dots,Y_{gg})
\end{equation}
for a fixed constant $c = c(g) > 0$.

Put $Q := Q_0 \cap \{Y \in \mathrm{Sym}_g(\R) : Y_{11} \ge 0\}$.
We claim that the closure $\overline{\cM_g}$ in $\mathrm{Sym}_g(\R)$ equals the rational polyhedral cone $Q$ (with no residual non-polyhedral positive-semidefiniteness constraint).
The inclusion $\overline{\cM_g} \subseteq Q$ is immediate since $Q$ is closed and contains $\cM_g$.
Conversely, let $Y_0 \in Q$ be any symmetric matrix, and consider $T := \{t > 0 : Y_0 + t I_g > 0\}$.
Clearly $T$ is open in $(0,\infty)$ and nonempty (containing all $t > -\lambda_{\min}(Y_0)$).
Note that $I_g \in Q_0$ because $a^t I_g a = \|a\|^2 \ge 1 = (I_g)_{ii}$ and $(I_g)_{i,i+1} = 0$.
Since $Q_0$ is a convex cone, for every $t \in T$ we have $Y_0 + t I_g \in \cP_g \cap Q_0 = \cM_g$, and~\eqref{eq:mink-props} yields
\[
  Y_0 + t I_g \ge c\,\diag\bigl((Y_0)_{ii} + t\bigr) \ge c\bigl((Y_0)_{11} + t\bigr) I_g \ge c t I_g.
\]
Hence $T$ is also closed in $(0,\infty)$: if $t_n \in T$ converges to $t^* > 0$, then $Y_0 + t^* I_g = \lim_{n\to\infty}(Y_0 + t_n I_g) \ge c t^* I_g > 0$, so $t^* \in T$.
By connectedness of $(0,\infty)$, $T = (0,\infty)$, so $Y_0 + \eps I_g \in \cM_g$ for every $\eps > 0$; letting $\eps \downarrow 0$ yields $Y_0 \in \overline{\cM_g}$, proving $\overline{\cM_g} = Q$.

\paragraph{Step 2: Rational polyhedral cone for $(y, Y)$ and integer generators.}
For $(z, \tau) \in D_K$, write $\tau = X + iY$ and $z = x + iy$ ($x = u + Xv$, $y = Yv$).
Fix an integer $M > K(1 + (g-1)/2)$.
By~\eqref{eq:mink-props}, for every $1 \le i \le g$ we have
\[
  |y_i| = \Biggl|\sum_{j=1}^g Y_{ij} v_j\Biggr| \le K\biggl(Y_{ii} + \sum_{j \neq i} \tfrac{1}{2} Y_{ii}\biggr) = K\Bigl(1 + \frac{g-1}{2}\Bigr) Y_{ii} \le M Y_{ii}.
\]
Therefore $(y, Y)$ lies in the pointed rational polyhedral cone
\[
  \mathcal{C} := \bigl\{(y, Y) \in \R^g \times Q : |y_i| \le M Y_{ii} \text{ for all } 1 \le i \le g\bigr\}.
\]
By Weyl--Minkowski, $\mathcal{C}$ is generated over $\R_{\ge 0}$ by a finite set of nonzero \emph{integer} generators $(y^{(1)}, Y^{(1)}), \dots, (y^{(L)}, Y^{(L)}) \in \Z^g \times \mathrm{Sym}_g(\Z)$, each belonging to $\mathcal{C}$ and therefore satisfying $Y^{(l)} \ge c\,\diag(Y^{(l)}_{ii})$ (by continuity of~\eqref{eq:mink-props} on $\overline{\cM_g} = Q$), $0 \le Y^{(l)}_{11} \le \cdots \le Y^{(l)}_{gg}$, and $|y^{(l)}_i| \le M Y^{(l)}_{ii}$ for every $l, i$.

Write any $(y, Y) \in \mathcal{C}$ with $\tau = X + iY \in \fF_g$ as $(y, Y) = \sum_{l=1}^L t_l (y^{(l)}, Y^{(l)})$ with $t_l \ge 0$.
Because $\tau \in \fF_g$ satisfies $Y_{11} \ge \sqrt{3}/2$~\cite[Fact~3.11]{PS13} and $Y_{11} = \sum_{l=1}^L t_l Y^{(l)}_{11}$, there exists at least one index $j \in \{1,\dots,L\}$ with $Y^{(j)}_{11} \ge 1$ such that
\[
  t_j \ge \delta := \frac{\sqrt{3}}{2 \sum_{l : Y^{(l)}_{11} > 0} Y^{(l)}_{11}} > 0.
\]

\paragraph{Step 3: Factorization into restricted analytic functions and global $\exp$.}
For each $1 \le l \le L$ and every $k \in \Z^g$, completing the square coordinatewise using $|y^{(l)}_i| \le M Y^{(l)}_{ii}$ (valid even for coordinates with $Y^{(l)}_{ii} = 0$, where $y^{(l)}_i = 0$) gives
\[
  k^t Y^{(l)} k + 2 k^t y^{(l)} \ge c\sum_{i=1}^g Y^{(l)}_{ii} k_i^2 - 2M\sum_{i=1}^g Y^{(l)}_{ii} |k_i|
  \ge \frac{c}{2}\sum_{i=1}^g Y^{(l)}_{ii} k_i^2 - \frac{2M^2}{c}\sum_{i=1}^g Y^{(l)}_{ii}.
\]
Choose a fixed integer $N_l \ge \frac{2M^2}{c}\sum_{i=1}^g Y^{(l)}_{ii}$ and define the integer exponent
\[
  e_l(k) := N_l + k^t Y^{(l)} k + 2 k^t y^{(l)} \in \Z_{\ge 0}.
\]
Then $e_l(k) \ge \frac{c}{2}\sum_{i=1}^g Y^{(l)}_{ii} k_i^2 \ge 0$ for all $l, k$, and for any index $j$ with $Y^{(j)}_{11} \ge 1$, monotonicity $Y^{(j)}_{ii} \ge Y^{(j)}_{11} \ge 1$ yields a strict Gaussian lower bound $e_j(k) \ge c' \|k\|^2$ with $c' := c/2 > 0$.

Set $p_l := e^{-\pi t_l} \in (0, 1]$ ($1 \le l \le L$).
On $D_K$, the real coordinates $(X, x)$ range over the fixed compact box $|X_{ab}| \le 1/2$, $\|x\|_\infty \le (1 + g/2)K$, while for the index $j$ selected above we have $p_j \le e^{-\pi\delta} < 1$ and $0 \le p_l \le 1$ ($l \neq j$).
On this compact box $B_j$, consider the series
\[
  G_j(X, x, p_1, \dots, p_L) := \sum_{k \in \Z^g} \exp\bigl(\pi i(k^t X k + 2 k^t x)\bigr)\,\prod_{l=1}^L p_l^{e_l(k)}.
\]
Because $e_l(k) \in \Z_{\ge 0}$, every term is holomorphic on a complex $\eta$-thickening of $B_j$ (even at $p_l = 0$).
On this $\eta$-thickening, $|\exp(\pi i(k^t X k + 2k^t x))| \le e^{C_1\eta(1+\|k\|^2)}$, $|p_l|^{e_l(k)} \le (1+\eta)^{C_2(1+\|k\|^2)}$ for $l \neq j$, and $|p_j|^{e_j(k)} \le (e^{-\pi\delta} + \eta)^{c'\|k\|^2}$; choosing $\eta > 0$ sufficiently small makes the Gaussian decay in $p_j$ dominate all other factors, so $G_j$ converges normally to a holomorphic function on a complex neighborhood of $B_j$.
Hence $\re G_j$ and $\im G_j$ are restricted analytic functions (definable in $\Ran$).
For $(z, \tau) \in D_K$ decomposing with index $j$, we recover
\[
  \Theta(z, \tau) = \Biggl(\prod_{l=1}^L e^{\pi N_l t_l}\Biggr) G_j\bigl(X, x, e^{-\pi t_1}, \dots, e^{-\pi t_L}\bigr),
\]
where the existence of $(t_1,\dots,t_L) \in \R_{\ge 0}^L$ with $(y, Y) = \sum_l t_l (y^{(l)}, Y^{(l)})$ and $t_j \ge \delta$ is first-order semialgebraic, and taking the finite disjunction over the indices $j$ with $Y^{(j)}_{11} \ge 1$ shows that $\re\Theta$ and $\im\Theta$ are definable in $\Ranexp$ on $D_K$.
\end{proof}

\end{document}